\documentclass[11pt]{article}
\usepackage{amssymb,amsmath,amsthm,color}
\usepackage{longtable,array}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[sort]{natbib}
\definecolor{webblue}{rgb}{0, 0, 0.5}
\usepackage[colorlinks=true,linkcolor=webblue,urlcolor=webblue,
citecolor=webblue,pdfauthor={John F. Rudge}]{hyperref}

\makeatletter
\newcommand*{\doi}{\begingroup\catcode`\_=12 \catcode`\%=12 \catcode`\&=12 \doi@link}
\newcommand*{\doi@link}[1]{\href{https://doi.org/#1}{doi:~\nolinkurl{#1}}\endgroup}
\makeatother

\usepackage{aliascnt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newcommand{\sharedthm}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}%
  \expandafter\def\csname #1autorefname\endcsname{#2}}
\sharedthm{lemma}{Lemma}
\sharedthm{proposition}{Proposition}
\sharedthm{corollary}{Corollary}
\theoremstyle{definition}
\sharedthm{definition}{Definition}
\sharedthm{example}{Example}
\theoremstyle{remark}
\sharedthm{remark}{Remark}

\numberwithin{equation}{section}

\newcommand{\e}{\mathrm{e}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\Ralg}{\R_{\mathrm{alg}}}
\newcommand{\kk}{\mathbb{K}}
\newcommand{\Per}{\mathcal{P}}
\newcommand{\Sa}{\mathcal{S}}
\newcommand{\RR}{\mathcal{R}}
\newcommand{\I}{\mathcal{I}}
\newcommand{\V}{\mathcal{V}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\F}{\mathsf{F}}
\newcommand{\Fmom}{\mathcal{F}_{\mathrm{mom}}}
\newcommand{\Fdiag}{\mathcal{F}_{\mathrm{diag}}}
\newcommand{\Fdiagbar}{\overline{\mathcal{F}}_{\mathrm{diag}}}
\newcommand{\Amom}{\mathcal{A}_{\mathrm{mom}}}
\newcommand{\Adiag}{\mathcal{A}_{\mathrm{diag}}}
\newcommand{\Mel}{\operatorname{Mel}}
\newcommand{\Diag}{\operatorname{Diag}}
\newcommand{\res}{\operatorname{Res}}
\newcommand{\mdim}{\operatorname{mdim}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Wr}{\operatorname{Wr}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\hdeg}{\operatorname{hdeg}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\MT}{\mathrm{MT}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\lean}[1]{\texttt{\hyphenchar\font=`\_ #1}}
\renewcommand{\Re}{\operatorname{Re}}

\title{How many variables does a moment integral need?}
\author{John F. Rudge\thanks{Bullard Laboratories, Department of Earth
Sciences, University of Cambridge, UK.\\e-mail: jfr23@cam.ac.uk}}
\date{31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Many classical sequences are moments $M_m=\int f(x)^m b(x)\,\dd x$ of
functions and densities described by polynomial equations and inequalities
with algebraic coefficients, and many classical power series are diagonals
of rational functions. I study how many integration variables a moment
sequence needs, and what this says about its generating function
$G(t)=\sum_mM_mt^m$. The mechanism is simple to state. If the data use
$n$ variables, then the difference of two branches of $G$ is $2\pi\ii$
times an integral in $n-1$ variables, and in this difference the
coefficient of $t^\beta(\log t)^j$ is $\pi$ times an integral in $n-1-j$
variables. So a non-zero difference of two branches costs one variable and
carries a factor $\pi$, and each power of the logarithm in it costs one
more variable. Together with two
strong transcendence results obtained from the OpenAI mathematics
repository, that $1/\pi$ is not a period and a degree
bound for periods, this has three kinds of consequences. First, the moment 
series of polynomials on
cubes and bounded polytopes, with arbitrary complex coefficients, generate a field
which is linearly disjoint over $\C(t)$ from the algebraic closure of the
field generated by all diagonals of rational functions. So each such
moment series is either a rational function or transcendental over the
diagonals; and, if Christol's conjecture holds, a globally bounded moment
series of polynomial data with algebraic coefficients on a cube, or on a
bounded polytope with algebraic vertices, is rational. Second, if the moments are
algebraic numbers, not all zero, the branch differences of $G$ span the
unique maximal monodromy invariant proper subspace of the span of its
branches; in particular completely reducible monodromy forces $G$ to be
rational. Third, the least number of variables can be computed exactly in
many cases: for rational $a>0$ and integers $d\ge1$, $j\ge0$,
$\pi^j/(m+a)^d$ needs exactly $d+j$ variables; for integers $k\ge1$,
$r\ge0$, $\pi^r\binom{2m}{m}^k$ is such a moment sequence exactly when
$r\ge k$ and then needs $r$ variables; and $\zeta(3)/(m+1)^2$ needs five.
The results have been checked in the \textsc{Lean} proof assistant.
\end{abstract}

\noindent
\textbf{Disclaimer:} This manuscript, and the accompanying \textsc{Lean}
formalisation of the proofs, have been generated by AI. The validity of the
results has been extensively machine-checked, but the proofs are not fully
understood by the human author.

{\setcounter{tocdepth}{1}\tableofcontents}

\section{Introduction}
\label{sec:intro}

\subsection{Two sequences with the same recurrence}
\label{sec:example}

Consider the sequences
\[
              M_m=\frac{1}{(m+1)^2},\qquad
              N_m=\frac{\pi}{(m+1)^2},\qquad m=0,1,2,\ldots .
\]
Both satisfy $(m+2)^2u_{m+1}=(m+1)^2u_m$. Their generating functions are
\[
 \sum_{m\ge0}M_mt^m=\frac{\mathrm{Li}_2(t)}{t},\qquad
 \sum_{m\ge0}N_mt^m=\frac{\pi\,\mathrm{Li}_2(t)}{t},
\]
where $\mathrm{Li}_2(t)=\sum_{k\ge1}t^k/k^2$ is the dilogarithm. They
satisfy the same linear differential equations, and their analytic
continuations span the same complex vector space of functions. Both
sequences are moment sequences:
\[
 M_m=\int_{[0,1]^2}(xy)^m\,\dd x\,\dd y,\qquad
 N_m=\int_{[0,1]^3}(xy)^m\,\frac{4\,\dd x\,\dd y\,\dd z}{1+z^2}.
\]
The first formula uses two integration variables and the second uses three.
Can either of them be shortened?

If the functions in the integrals are required to be described by
polynomial equations and inequalities with algebraic coefficients, neither
can. The reason becomes visible after one positive circuit of the
generating functions about $t=1$. The two generating functions change by
\[
              -2\pi\ii\,t^{-1}\log t\qquad\text{and}\qquad
              -2\pi^2\ii\,t^{-1}\log t .
\]
One integration variable is needed to produce a non-zero change at all,
and a second one to produce the logarithm. With only two variables, the
coefficient of $t^{-1}\log t$ in such a change has to be an algebraic
multiple of $\pi$. Since $\pi$ is transcendental, $-2\pi^2\ii$ is not of this form, and
the second sequence needs a third variable. This paper develops this
argument for arbitrary semialgebraic data and finite sums, for arbitrary
paths of continuation, and for the coefficients at every algebraic point,
and draws the consequences.

\subsection{The mechanism}
\label{sec:mechanism}

Call a function \emph{semialgebraic} if its graph is described by finitely
many polynomial equations and inequalities with real algebraic
coefficients, combined by ``and'', ``or'' and ``not''; a complex function is
semialgebraic if its real and imaginary parts are. Polynomials,
$\sqrt{1-x^2}$ and $|x|$ are semialgebraic, and so is the indicator function
of a polytope with algebraic vertices. A \emph{presentation} of a sequence
$(M_m)_{m\ge0}$ in $n$ variables is a finite sum of moment integrals
\[
 M_m=\sum_\nu\int_{[0,1]^{p_\nu}}f_\nu(x)^m\,b_\nu(x)\,\dd x,\qquad p_\nu\le n,
\]
with complex semialgebraic observables $f_\nu$ and densities $b_\nu$
(\autoref{def:presentation}). The least such $n$ is written $\mdim(M)$.

The generating function $G(t)=\sum_mM_mt^m$ of a presentation converges
near $t=0$, and it continues analytically along every path which avoids a
finite set of algebraic points. Continuation along two different paths
gives two branches, and their difference is a \emph{variation}. Variations
are considered near $t=0$ on the positive real axis, that is, for small
$t>0$. \autoref{thm:A} identifies them exactly:
\begin{quote}
\emph{the variations of generating functions of presentations in $n$
variables are exactly the functions $2\pi\ii\,P(t)$, where $P(t)$ is an
integral $\int_{[0,1]^{n-1}}k(t,x)\,\dd x$ of a semialgebraic function of
$t$ and $x$ in $n-1$ variables.}
\end{quote}
Such a parameter integral has a convergent expansion in powers $t^\beta$
and powers of $\log t$, and \autoref{thm:B}
counts the variables in its coefficients:
\begin{quote}
\emph{in a variation of a presentation in $n$ variables, the coefficient
of $t^\beta(\log t)^j$ is $\pi$ times an absolutely convergent integral of
a semialgebraic function in $n-1-j$ variables.}
\end{quote}
In short: \emph{a non-zero difference of two branches costs one
integration variable and contributes a factor $\pi$, and each power of
$\log t$ in it costs one more variable.} Conversely, every finite expansion
whose coefficients satisfy these conditions does occur.

There is no iteration principle. The sequence
$\pi\,4^{-m}\binom{2m}{m}=\int_0^1x^m(x(1-x))^{-1/2}\,\dd x$ has a
presentation in one variable, with $G=\pi(1-t)^{-1/2}$. If $T$ denotes
continuation along a positive circuit about $t=1$, then $TG=-G$ and
$(T-1)^kG=(-2)^kG$ for every $k\ge1$. So the iterated differences do not
vanish, although a presentation in no variables has no non-zero
variation, and their coefficients remain algebraic
multiples of $\pi$. The statements above concern single differences of
two branches.

These statements involve no arithmetic. Arithmetic enters through the
numbers which an integral in a given number of variables can produce. The
integrals of semialgebraic functions are the \emph{periods} of
\citet{KontsevichZagier2001}. They form a ring $\Per$, which contains the
algebraic numbers, $\pi$, $\log 2$ and $\zeta(3)$. I use two facts about
them (\autoref{sec:inputs}). The first is the recent theorem that
$1/\pi$ is not a period. Since $\Per$ is a ring containing the algebraic
numbers, it says that
\[
 \text{no non-zero algebraic number is $\pi$ times a period.}
\]
The second is a degree bound: an integral of a rational function in $q$
variables is never $\pi^{q+1}$ times a non-zero period. Both come from a degree function on periods, constructed in the
\textsc{Lean} library of the OpenAI mathematics repository, which is
additive on products and takes the value $1$ at $\pi$. The mechanism
produces three kinds of numbers: the coefficients of a variation are $\pi$
times periods; the coefficients of a series with algebraic coefficients are
algebraic; and the coefficients of a branch of a diagonal of a rational
function in $d$ variables \emph{with algebraic coefficients} are
$\pi^{-d}$ times integrals in $d$ variables. (For a rational function with
arbitrary complex coefficients the last statement fails, since there are
only countably many periods.)
The two arithmetic facts say that the first kind meets each of the other
two only in zero. This is the source of the separation results
below.

\subsection{Main results in brief}
\label{sec:brief}

I state the results first in their most readable forms. Precise
statements follow in \autoref{sec:statements}.

\paragraph{Moment series and diagonals.}
The \emph{diagonal} of a rational function $R(x_1,\ldots,x_d)$ which is
regular at the origin, with Taylor expansion $\sum a_\alpha x^\alpha$, is
the power series $\Diag_R(t)=\sum_ma_{(m,\ldots,m)}t^m$. Diagonals form a
large and much studied class of power series, which contains all algebraic
power series, the generating functions of the Ap\'ery numbers and of many
other sequences from combinatorics, and the series
$\sum_m\binom{2m}{m}^2t^m=\frac2\pi K(16t)$, where
$K(t)=\int_0^{\pi/2}(1-t\sin^2\theta)^{-1/2}\,\dd\theta$ is the complete
elliptic integral of the first kind in the parameter normalisation. For polynomials $f,h$ in $n$ variables
put
\[
 G_{f,h}(t)=\sum_{m\ge0}t^m\int_{[0,1]^n}f(x)^mh(x)\,\dd x
           =\int_{[0,1]^n}\frac{h(x)\,\dd x}{1-tf(x)} .
\]
Let $\Fmom$ be the field generated over $\C(t)$ by all these series and
their derivatives, and let $\Fdiag$ be the field generated over $\C(t)$
by all diagonals and their derivatives. The coefficients of $f$, $h$ and
$R$ are arbitrary complex numbers. Moment series of polynomial data on
bounded polytopes lie in $\Fmom$ (\autoref{rem:polytopes}).

\begin{quote}
\emph{Every element of $\Fmom$ is either a rational function or
transcendental over $\Fdiag$ (\autoref{cor:transc}). Elements of $\Fmom$
which are algebraically independent over $\C(t)$ remain algebraically
independent over the algebraic closure of $\Fdiag$. A diagonal which is not a
rational function is not in $\Fmom$.}
\end{quote}

For example, for every complex $a\ne0$ the dilogarithm
$\mathrm{Li}_2(at)=\sum_m(at)^{m+1}/(m+1)^2=atG_{x_1x_2,1}(at)$ is
transcendental over the algebraic closure of $\Fdiag$, and the functions
$\mathrm{Li}_2(at)$, $a>0$, are algebraically independent over it
(\autoref{thm:shifts}). For a single series with algebraic coefficients
and unbounded denominators, such as $\mathrm{Li}_2(t)$, the fact that it is
not itself a diagonal follows already from integrality
(\autoref{sec:context}); the statements over the algebraic closure of
$\Fdiag$, for transcendental $a$, and on algebraic independence do not.
The precise form of the
statement is the linear disjointness of $\Fmom$ and the algebraic closure
of $\Fdiag$ (\autoref{thm:E}). These statements concern the polynomial
moment series $G_{f,h}$, not the generating functions of arbitrary
presentations: $\pi(1-t)^{-1/2}$ is the generating function of a
presentation in one variable (\autoref{sec:mechanism}), and it is algebraic
and not rational.

There is a direct connection with a well-known conjecture. A power series
with algebraic coefficients is \emph{globally bounded} if it has positive
radius of convergence and all its coefficients become algebraic integers
after multiplication by $cN^m$ for fixed non-zero integers $c,N$. Diagonals
with algebraic coefficients are globally bounded $G$-functions
\citep[Proposition~5 and p.~54]{Christol1990}, and
\citet[Conjecture~4]{Christol1990} conjectured the converse: every globally bounded
$G$-function is a diagonal (\autoref{rem:christol} states the version
used). The series $G_{f,h}$ with algebraic data are
$G$-functions, and by the statement above a diagonal in $\Fmom$ is
rational. So, \emph{if Christol's conjecture holds, every globally bounded
moment series $G_{f,h}$ with algebraic data is a rational function}, and
any globally bounded and non-rational $G_{f,h}$ would be a counterexample
to the conjecture (\autoref{rem:christol}). Informally: integration of a
polynomial over a cube should always produce unbounded denominators in the
moments, unless the moment series is rational.

\paragraph{Algebraic moments.}
Suppose now that the moments $M_m$ are algebraic numbers.

\begin{quote}
\emph{If a sequence of algebraic numbers has a presentation and its
generating function is algebraic over $\C(t)$, or more generally has
completely reducible monodromy, then the generating function is rational
(\autoref{cor:reducible}).}
\end{quote}

For algebraic generating functions a sharper conclusion, that $M_m$ is a
finite exponential sum $\sum c_\alpha\alpha^m$, is proved by a different method in the companion paper
\citep{Rudge2026mass}; the point here is the monodromy. The corollary
follows from a structure theorem (\autoref{thm:D}): \emph{for a
presentation of a sequence of algebraic numbers, not all zero, the branch
differences span the unique maximal monodromy invariant proper subspace
of the span of all branches.} The reason is again the mechanism. The
series $G$ has algebraic coefficients, branch differences have
coefficients in $\pi\Per$, and the two kinds of numbers cannot be mixed.
Both hypotheses matter: without algebraic moments, or with data over
$\R$ instead of the algebraic numbers, the conclusion fails
(\autoref{rem:guards}). The proof uses algebraicity only through the
condition that the moments generate a field which contains no non-zero
element of $\pi\Per$ (\autoref{thm:Dprime}). This condition also holds for
some transcendental moments, for example for all sequences in the field
$\Qbar(\log2)$ (\autoref{prop:logfield}).

\paragraph{Exact numbers of variables.}
The mechanism also gives lower bounds which match the obvious upper
bounds in many cases. For a complex number $A\ne0$ let its \emph{level}
$\ell(A)$ be the least number of variables in which it is an absolutely
convergent integral of a semialgebraic function. Then:
\begin{itemize}
\item $\mdim\bigl(\sum_{(a,d)}A_{a,d}(m+a)^{-d}\bigr)=\max(d+\ell(A_{a,d}))$
for rational $a>0$, finitely many pairs $(a,d)$ and arbitrary non-zero
complex $A_{a,d}$ (\autoref{cor:recip});
\item $\mdim\bigl(\pi^j/(m+a)^d\bigr)=d+j$ for integers $j\ge0$, $d\ge1$
and rational $a>0$ (see \eqref{eq:exactrecip});
\item $\pi^r\binom{2m}{m}^k$ and $\pi^r\bigl(\frac1{m+1}\binom{2m}{m}\bigr)^k$
have a presentation exactly when $r\ge k$, and then $\mdim=r$
(\autoref{cor:binom}), for integers $k\ge1$ and $r\ge0$;
\item $\mdim\bigl(\pi^j\zeta(3)^k/(m+a)^d\bigr)=d+j+3k$ for integers
$j,k\ge0$, $d\ge1$ and rational $a>0$; for example
$1/(m+1)^2$, $\pi/(m+1)^2$ and $\zeta(3)/(m+1)^2$ need two, three and
five variables (see \eqref{eq:exactzeta}).
\end{itemize}
The first statement needs no arithmetic at all; it reduces the
question to the levels of the numbers $A_{a,d}$. It comes from a theorem
on Mellin transforms (\autoref{thm:C}): if a sequence is both the moment
sequence of a measure on an interval and has a presentation in $n$
variables, then the coefficient of a pole of order $h$ of the Mellin
transform of the measure is an integral in at most $n-h$ variables.

\subsection{Why count variables}
\label{sec:whycount}

The number of integration variables is a natural measure of the
complexity of a period, and of a sequence. \citet{Wan2011} introduced the
\emph{degree} of a period, the least dimension of a semialgebraic set
whose volume it is. The level $\ell$ used here allows a varying integrand,
and it is one less than Wan's degree for $\pi^j$, $j\ge1$: a set of volume $\pi^j$
needs $j+1$ dimensions, while $\ell(\pi^j)=j$ (\autoref{prop:pilevel}).
The equality $\ell(\pi^j)=j$ is a consequence of the degree bound, and the
corresponding statement for Wan's degree answers the first problem in
\citet{Wan2011}; this is due to \citet[Theorem~1.2(1)]{Goel2026} and to
\citet[Theorem~1.1]{Twinheterodox2026}. By
\citet[Proposition~2.1]{Twinheterodox2026} the space $\Sa_d$ coincides with
the $\Qbar$-span $B_d$ of the periods of relative cohomology of pairs of
dimension at most $d$ considered there (they prove $\Sa_d\subseteq B_d$; the
reverse inclusion is immediate), and the lower bound
$\pi^n\notin B_{n-1}$ in the proof of their Theorem~1.1 is the equality
$\ell(\pi^n)=n$. So the dimension count for powers of $\pi$ is not new
here; the level is used in this paper for numbers and, through the spaces
$\I_q$, for parameter integrals.

On the periods which are best understood, the level is governed by the
weight. For products of powers of $\pi$, of logarithms of positive real
algebraic numbers different from $1$ and of multiple zeta values, the level equals the weight
in the usual normalisation, in which $\pi$ and $\log2$ have weight one and
$\zeta(n_1,\ldots,n_r)$ has weight $n_1+\dots+n_r$; this is half of the
motivic weight (\autoref{cor:zetalevel}). So $\ell(\zeta(3))=3$, and
$\zeta(3)\notin\Sa_2$. The lower bound comes from a \emph{Hodge degree},
defined through the same library, which is additive on products and
bounds the level from below (\autoref{prop:hodgelevel}). For periods of
elliptic curves the level and the Hodge degree differ
(\autoref{rem:elliptic}). Which invariant of a period determines its level
in general is an open question (\autoref{sec:questions}).

For sequences, $\mdim$ is the analogue for moment integrals of the minimal
number of variables of a diagonal, studied (conjecturally) by
\citet{HassaniMaillardZenine2025}. \citet[Theorem~2.5]{HarderKramerMiller2025}
obtain lower bounds for that number from the nilpotence index (largest
Jordan block) of the local monodromy at~$0$. The sequences in
\autoref{sec:example} have the same monodromy, and the difference lies in
the coefficients. The present results show what the coefficients of the
monodromy carry beyond its Jordan structure; the Jordan structure itself
gives the bounds of \autoref{cor:mono}.

\subsection{Context}
\label{sec:context}

\paragraph{Periods.}
\citet{KontsevichZagier2001} defined periods as absolutely convergent
integrals of rational functions with algebraic coefficients over
semialgebraic domains, and asked for a proof that $1/\pi$ is not a period.
This has recently been obtained, as a formal proof in the \textsc{Lean}
library of the OpenAI mathematics repository \citep{OAIrepo}, and as
deductions \citep{Stander2026,ZhangYang2026,Goel2026} from a theorem on
the Galois orbits of period matrices \citep{OAIMonodromy}; the sources are
described in \citet[Appendix~B]{Rudge2026}. A relative version of the period
conjecture of Kontsevich and Zagier, for periods over a field of power
series, was proved by \citet{Ayoub2015}, and the periods of $1$-motives, which include the
level-one periods $\pi$, $\log\alpha$ and elliptic periods appearing
below, are treated in detail by \citet{HuberWustholz2022}. Wan's degree and
the reduction of periods to volumes \citep{Wan2011,ViuSos2015} measure
complexity by dimension, as the level does here.

\paragraph{Motives.}
The results have a motivic heuristic in the language of
\citet{HuberMuellerStach2017}. The basic dichotomy is between
\emph{relative} periods, integrals over chains with boundary such as the
cube, and \emph{absolute} periods, integrals over closed cycles such as a
torus. A coefficient of a moment generating
function is a relative period of a mixed motive. A variation is the
integral over a tube around a cycle in the fibre, a period of a Tate twist
of the cohomology of the fibre: it carries a factor $2\pi\ii$, and its
Hodge degree is one higher. A diagonal in $d$ variables is $(2\pi\ii)^{-d}$
times an integral over a $d$-dimensional torus \eqref{eq:diagformula}, so
the coefficients of its branches should have Hodge degree at most
$d-d=0$. (This is only a heuristic: these coefficients may involve
negative powers of $\pi$, and the Hodge degree of \autoref{sec:profiles}
is defined only for numbers exhibited by polynomial profiles.) In the framework of motivic periods of
\citet{Brown2012,Brown2017} this difference would be visible on the
motivic periods themselves, through the weight and the coaction. To
transfer it to complex numbers and power series one would need the period
conjecture of \citet{KontsevichZagier2001}. The arguments here use
instead the theorems of \autoref{sec:inputs}, which rest on a comparison
theorem of the same nature for the systems considered there.

\paragraph{$G$-functions and diagonals.}
The series $G_{f,h}$ with algebraic data, and the diagonals with algebraic
coefficients, are $G$-functions in the sense of Siegel; see
\citet{Andre1989} for the theory of $G$-functions and of the differential
operators which they satisfy, the $G$-operators, which are Fuchsian with
rational exponents, and \citet{Andre2000} for its later development.
\citet{FischlerRivoal2014} study the ring $\mathbf G$ of values at
algebraic points of analytic continuations of $G$-functions. It contains
$\pi$, $1/\pi$ and $\ii$, and the connection constants of $G$-operators
\citep[Theorems~1 and~4]{FischlerRivoal2014}, and, as they note, it might
be equal to the ring $\Per[1/\pi]$ \citep[p.~32]{FischlerRivoal2016}. So being a value of a $G$-function does not by itself keep a number
out of $\pi\Per$. The separation used
here comes from the specific shape of the two classes of series: the
coefficients of branches of a diagonal in $d$ variables lie in
$\pi^{-d}\Sa_d$, and those of variations of moment series in $\pi\Per$.
That diagonals are periods over tori, $(2\pi\ii)^{-d}$ times integrals of
$R(x)(x_1\cdots x_d)^{-m}\,\dd x/x$, goes back to
\citet{Deligne1984} \citep[see also][pp.~49--50]{Christol1990}; \citet{Lipshitz1988} proved
that diagonals of $D$-finite series are $D$-finite, and many classical
generating functions, such as those of multiple binomial sums
\citep[Theorem~3.5]{BostanLairezSalvy2017} and the Ising $n$-fold integrals
$\tilde\chi^{(n)}$ \citep{BostanEtAl2013}, are known to be diagonals. \autoref{thm:E} is a statement about relative periods over cubes
against absolute periods over tori.

\paragraph{Integrality.}
A diagonal of a rational function with algebraic coefficients is globally
bounded (\autoref{rem:christol}), and so, by Eisenstein's theorem, is an
algebraic power series with algebraic coefficients
\citep[Propositions~4(b) and~5(b), p.~49]{Christol1990}. So a series with
algebraic coefficients and unbounded denominators, such as
$-\log(1-t)$ or $\mathrm{Li}_k(t)=\sum_mt^m/m^k$, is neither algebraic nor
a diagonal with algebraic coefficients. \autoref{thm:E} does not
use denominators. What it adds is the following: linear disjointness from
the algebraic closure of the whole field $\Fdiag$, with derivatives;
arbitrary complex coefficients, for which integrality has no meaning; the
algebraic independence statements of \autoref{cor:transc}(2) and
\autoref{thm:shifts}, which are not properties of denominators; the
statement that $\C(t)$ is algebraically closed in $\Fmom$, which
integrality cannot give, since algebraic series are globally bounded; and
all elements of $\Fmom$ whose coefficients happen to have bounded
denominators. By \autoref{rem:christol}, a non-rational globally bounded
$G_{f,h}$ with algebraic data would contradict Christol's conjecture.

\paragraph{Moment integrals.}
The expansions of parameter integrals come from the integration theory of
globally subanalytic functions of \citet{CluckersMiller2011}.
\citet[Theorem~2.8]{BelkaleBrosnan2003} proved that, for a regular function
$f$ on a smooth variety, an algebraic differential form $\omega$ and a compact
semialgebraic set $C$ on which $f\ge0$, all defined over a subfield of
$\Ralg$, the Laurent coefficients of the Igusa local zeta function
$\int_Cf^s\omega$ at every integer $s_0$ are periods. Here I use the arithmetic
rectilinearisation theorem of \citet{Rudge2026} and keep track of the
number of variables in each coefficient. The geometric part starts from an
algebraic lift of the analytic data, which is also used in
\citet{Rudge2026mass}, and from the relative residue sequence in the form
of \citet{BerghoffPanzer2025}. The local behaviour of the generating
function at its singular points, a finite sum of powers and logarithms
with convergent coefficients, is that of a solution of a linear
differential equation with regular singular points \citep{Deligne1970}; I
prove what is needed directly.

\paragraph{Companion papers.}
\citet{Rudge2026} proves that no non-zero complex polynomial has vanishing
moments on the unit cube, by showing that a counterexample would make
$1/\pi$ a period. \citet{Rudge2026mass} extends this to semialgebraic
functions: if all large moments vanish, the volume of the support is
$\pi$ times a period. Both papers compare a single continuation with the
integral itself. The present paper studies the whole monodromy and the
number of variables, and it uses the cube paper for $1/\pi\notin\Per$ and
for the rectilinearisation theorem.

\subsection{Which results use which arithmetic input}
\label{sec:inputtable}

The arithmetic inputs are stated precisely in \autoref{sec:inputs}. They
are: $1/\pi\notin\Per$, written \eqref{eq:invpi}; the degree bound
\eqref{eq:level}; three statements (H1)--(H3) on a Hodge degree; and, for
the examples of \autoref{sec:hodge}, the Hodge profiles of logarithms and
of multiple zeta values, which need further geometric systems. All are
theorems of the formal development: \eqref{eq:invpi}, (H1) and (H2) are
theorems of the \textsc{Lean} library of \citet{OAIrepo}, and
\eqref{eq:level}, (H3) and the two families of profiles are derived in this
project from theorems of that library.
{\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.62\textwidth}>{\raggedright\arraybackslash}p{0.32\textwidth}@{}}
\hline
Result & Arithmetic input\\
\hline
\endhead
Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:C}, \ref{thm:rays}; Corollaries~\ref{cor:raycoeff}, \ref{cor:recip}, \ref{cor:mono}; Proposition~\ref{prop:gap};
all upper bounds for $\mdim$ & none\\
$\ell(\pi)=\ell(\log2)=1$ (\autoref{prop:pilevel}(2)) & transcendence of
$\pi$ and $\log 2$\\
Theorem~\ref{thm:D}, Corollary~\ref{cor:reducible}, \autoref{cor:binom}(1),
\autoref{lem:kronecker}, \autoref{prop:algcase}(1); the statement that
$\C(t)$ is algebraically closed in $\Fmom$ (in \autoref{thm:E}) &
\eqref{eq:invpi}\\
\autoref{thm:Dprime} & none: its hypothesis \eqref{eq:Kpi} takes the place
of \eqref{eq:invpi}\\
\autoref{prop:pilevel}(3), \eqref{eq:exactrecip}, \autoref{cor:binom}(2),
\autoref{lem:twocoeff}(1), \autoref{prop:algcase}(2),(3), Theorem~\ref{thm:E},
Corollary~\ref{cor:transc}, \autoref{thm:shifts} & \eqref{eq:level}\\
\autoref{prop:hodgelevel}, \autoref{cor:zetalevel}, \eqref{eq:exactzeta} &
(H1)--(H3)\\
\autoref{rem:elliptic} & (H1), (H2), and a profile for every non-zero
period\\
\autoref{ex:profiles}(2); \autoref{cor:zetalevel}(1) for $\log z$, and (3)
if $s\ge1$ & Kummer profiles (\autoref{sec:profiles})\\
\autoref{cor:zetalevel}(2), and (3) if $k\ge1$; \eqref{eq:exactzeta} for
$k\ge1$ & MZV profiles (\autoref{sec:profiles})\\
\hline
\end{longtable}}

\noindent
These inputs are strong transcendence results, and so are some of their
consequences in this paper. For instance, $\ell(\pi^2)=2$ says that
$\pi^2\notin\Sa_1$: $\pi^2$ is not a $\Qbar$-linear combination of
absolutely convergent integrals of semialgebraic functions of one variable.
And $\ell(\zeta(3))=3$ gives $\zeta(3)\notin\Sa_2$; since
$\pi^2\in\Sa_2$, the number $\zeta(3)/\pi^2$ is not algebraic. More
generally, \autoref{cor:zetalevel} gives the levels of all products of
powers of $\pi$, of logarithms of positive real algebraic numbers different
from $1$ and of multiple zeta values. The equalities $\ell(\pi^j\zeta(3)^k)=j+3k$ are
checked formally with \textsc{Mathlib}'s $\zeta(3)$ and the plain
definition of $\Sa_q$ (\autoref{app:lean}); the statement on
$\zeta(3)/\pi^2$ follows from them in one line. All of this comes from the comparison
theorem of the library, which, for the systems of geometric origin
considered there, is a form of Grothendieck's period conjecture with the
Mumford--Tate group in place of the motivic Galois group
(\autoref{sec:profiles}). The paper uses it only through
Theorems~\ref{thm:invpi} and~\ref{thm:level} and the properties
(H1)--(H3) of the Hodge degree.

\subsection{Formalisation}

Every theorem, proposition, lemma and corollary of this paper has a
counterpart in a formalisation in the \textsc{Lean}~4 proof assistant with
the \textsc{Mathlib} library, with no axioms beyond the three standard ones;
the arithmetic inputs are theorems of the formal development, taken from
the library of \citet{OAIrepo} or derived from it. The headline statements
are collected in a file which imports only \textsc{Mathlib} and contains
all the definitions needed to state them, so their meaning does not depend
on the definitions of the library. For most results the
formal statement is the written one, an equivalent formulation or a
stronger statement; the formal definitions use integrals over $\R^q$ in
place of the cube $[0,1]^q$, and singular homology modelled by continuous
cubical chains. At two places the formal proofs use a different geometric
input from the written ones, so that the written argument is not literally
checked there. For
\autoref{prop:continuation}, the existence of the transport by vector
fields of \autoref{sec:trivial} is not formalised; the formal proof uses a
transport in a weaker sense. For \autoref{thm:rect}, the formal version
takes the units from a class of functions continuous and without zeros on
the closed cube and analytic on the open cube, and the formal proofs of
the results which use it work with this class; analyticity of the units
on a neighbourhood of the closed cube, used in \autoref{lem:mellin} and
\autoref{sec:geometry}, is not formalised. Besides these, only the
comparison of cubical and simplicial homology and some elementary
identifications are not formalised. Some other formal proofs reach the
same conclusion by another route than the written ones.
\autoref{app:lean} gives the details.

\subsection{Organisation}

\autoref{sec:statements} gives the definitions and the precise statements
of the main theorems, and \autoref{sec:inputs} the arithmetic inputs.
\emph{Part~I} (Sections~\ref{sec:param}--\ref{sec:hodge}) proves
Theorems~\ref{thm:A}--\ref{thm:C} and the exact counts, using
\autoref{thm:rays} on the branches along a ray as a black box.
\emph{Part~II} (Sections~\ref{sec:geometry} and \ref{sec:transport} and
\autoref{app:chains}) proves \autoref{thm:rays}: an algebraic lift of the
data, trivialisations of the fibres of the observable, the relative
residue, and the transport of a relative period along a ray. \emph{Part~III}
(Sections~\ref{sec:branch}--\ref{sec:global}) studies the monodromy:
Theorems~\ref{thm:D} and~\ref{thm:E}, dilations and shifts, and the local
monodromy. A reader mainly interested in diagonals can read
Sections~\ref{sec:statements} and~\ref{sec:inputs}, the statements of
Part~I and then Part~III. \autoref{sec:questions} lists open questions.

\section{Definitions and main theorems}
\label{sec:statements}

\subsection{Presentations}

Write $\Ralg=\R\cap\Qbar$ for the field of real algebraic numbers. All
semialgebraic sets and functions are defined over $\Ralg$ unless something
else is said. A complex function is semialgebraic if its real and imaginary
parts are. The cube $[0,1]^0$ is a point of mass one.

\begin{definition}
\label{def:presentation}
A \emph{presentation of dimension at most $n$} of a complex sequence
$(M_m)_{m\ge0}$ is a finite sum
\begin{equation}
 M_m=\sum_\nu\int_{[0,1]^{p_\nu}} f_\nu(x)^m\, b_\nu(x)\,\dd x,
 \qquad p_\nu\le n,\qquad m\ge0 ,
\label{eq:mom}
\end{equation}
where the \emph{observables} $f_\nu$ and the \emph{densities} $b_\nu$ are
complex semialgebraic functions on $[0,1]^{p_\nu}$, $f_\nu^0=1$, and each
integral converges absolutely for every $m$. The least such $n$ is
$\mdim(M)$, with $\mdim(M)=\infty$ if there is no presentation. The
\emph{generating function} of the presentation is $G(t)=\sum_mM_mt^m$.
\end{definition}

Indicator functions can be absorbed into the densities. Integrals over
$\R^p$ give the same class of sequences, by the coordinatewise
semialgebraic change of variables $x\mapsto(1-x)^{-1}-x^{-1}$ from $(0,1)$
onto $\R$.

\subsection{Integrals with and without a parameter}

Two families of spaces count integration variables.
\begin{itemize}
\item $\Sa_q$ is the set of numbers $\int_{[0,1]^q}b(x)\,\dd x$, where $b$
is complex semialgebraic and absolutely integrable.
\item $\I_q$ is the set of germs at $0^+$ of functions
\begin{equation}
                   P(r)=\int_{[0,1]^q} k(r,x)\,\dd x ,
\label{eq:parameter}
\end{equation}
where $k$ is complex semialgebraic on $(0,\epsilon)\times[0,1]^q$ for some
$\epsilon>0$ and $k(r,\cdot)$ is absolutely integrable for every
$r\in(0,\epsilon)$. Two such functions define the same germ if they agree
on some interval $(0,\epsilon')$. I call $k$ a \emph{kernel} for $P$.
\end{itemize}
Both are increasing families of $\Qbar$-vector spaces. One can pad with
unused unit intervals, and a sum of two integrals over $[0,1]^q$ is the
integral of the sum of the integrands; in the case of $\I_q$ one restricts
to the smaller of the two intervals. By Fubini's theorem
$\Sa_a\Sa_b\subseteq\Sa_{a+b}$ and $\I_a\I_b\subseteq\I_{a+b}$. Put
$\Sa_q=\I_q=\{0\}$ for $q<0$. Then $\Sa_0=\Qbar$, and $\I_0$ consists of the
germs of semialgebraic functions.

\begin{definition}
The \emph{level} of a complex number $A\ne0$ is
\[
 \ell(A)=\min\{q\ge0:A\in\Sa_q\},\qquad\min\varnothing=\infty.
\]
\end{definition}

So $\ell(A)=0$ exactly when $A$ is algebraic. Multiplying $A$ by a non-zero
algebraic number does not change $\ell(A)$. The union $\Per=\bigcup_q\Sa_q$
is the ring of periods of \citet{KontsevichZagier2001}; see
\citet[Section~2.3]{Rudge2026}. More precisely, let $\RR_q$ be the
$\Qbar$-span of the absolutely convergent integrals of rational functions
with algebraic coefficients over semialgebraic sets in $\R^q$. Then
\begin{equation}
 \RR_q\subseteq\Sa_q\subseteq\RR_{q+1}.
\label{eq:RS}
\end{equation}
The first inclusion holds by the change of variables above. The second
holds because the integral of a non-negative semialgebraic function is the
volume of the set under its graph; a complex integrand is split into the
positive and negative parts of its real and imaginary parts.

\subsection{Variation}

Let $G$ be the generating function of a presentation. It converges near
zero and continues analytically along every path which avoids a certain
finite set of algebraic points (\autoref{prop:continuation}). A
\emph{branch of $G$ on the positive ray} is a germ at $0^+$ obtained as
follows: continue $G$ along a path from $0$ to a point $t_1>0$, and then
along the segment from $t_1$ towards $0$; both continuations are assumed
to exist. Let $\V_n$ be the set of all differences of two branches on the
positive ray of the same $G$, where $G$ runs over the generating functions
of all presentations of dimension at most $n$. These are actual
differences; no linear span is taken. I call the elements of $\V_n$
\emph{variations}.

\begin{maintheorem}[variation as a parameter integral]
\label{thm:A}
For every $n\ge1$,
\begin{equation}
                    \V_n=2\pi\ii\,\I_{n-1}.
\label{eq:A}
\end{equation}
Also $\V_0=\{0\}$. Every element of $2\pi\ii\,\I_{n-1}$ is the change of
some $G$ along one positive circuit about a point $1/c$, where the
presentation has a single term on $[0,1]^n$ with observable $c\,x_1$ and
$c\in\Q_{>0}$.
\end{maintheorem}

So the least dimension of a presentation with a given non-zero variation
$\Delta$ is one more than the least number of variables in which
$\Delta/(2\pi\ii)$ is a parameter integral. At the other algebraic points
only inclusions are proved: on every ray \eqref{eq:raydef}, with
algebraic $a$ and $\xi$, a branch of $H(s)=s^{-1}G(1/s)$ for a presentation of
dimension at most $n$ lies in $\I_n$, and a difference of two branches lies
in $2\pi\ii\,\I_{n-1}$ (\autoref{thm:rays}).

\subsection{Coefficients}

\begin{maintheorem}[coefficients of a variation]
\label{thm:B}
Every $\Delta\in\V_n$ has a unique convergent expansion
\begin{equation}
 \Delta(t)=\sum_{\substack{\beta\in e^{-1}\Z\\ \beta\ge \beta_0}}
          \sum_{j=0}^J c_{\beta,j}\,t^\beta(\log t)^j,\qquad
              c_{\beta,j}\in\pi\,\Sa_{n-1-j}.
\label{eq:B}
\end{equation}
Here $e\ge1$ is an integer, $\beta_0$ is a real number, $\log t$ is real
on the positive ray, and the coefficient of each $(\log t)^j$ is a
convergent Laurent series in $t^{1/e}$. Uniqueness means that the
coefficient $c_{\beta,j}$ of each $t^\beta(\log t)^j$, $\beta\in\Q$, is
determined by $\Delta$, independently of the choice of $e$ and $\beta_0$
(coefficients outside $e^{-1}\Z$ being zero). In particular
$c_{\beta,j}=0$ for $j\ge n$, and, if $n\ge1$, $c_{\beta,n-1}\in\pi\Qbar$. The same holds for the
coefficients of $L\Delta$, for every differential operator
$L\in\Qbar(t)[\partial_t]$.

Conversely, let $n\ge1$. Every finite sum as in \eqref{eq:B} with
$c_{\beta,j}\in\pi\Sa_{n-1-j}$ belongs to $\V_n$. It is the change along
one positive circuit about $1$ for a single term on $[0,1]^n$ with
observable $x_1$. Hence a non-zero finite sum belongs to $\V_n$ exactly
when
\begin{equation}
          n\ \ge\ \max_{c_{\beta,j}\ne0}\bigl(1+j+\ell(c_{\beta,j}/\pi)\bigr).
\label{eq:minjump}
\end{equation}
\end{maintheorem}

For an infinite expansion the coefficient condition is necessary but far
from sufficient (\autoref{prop:gap}).

\subsection{Mellin transforms and exact dimensions}

Suppose now that the sequence is also the moment sequence of a measure on
a real interval. The measure need not be related to the presentation.

\begin{maintheorem}[principal parts of the Mellin transform]
\label{thm:C}
Let $\nu$ be a finite complex Borel measure on $[0,c]$, $c>0$, and suppose
that the sequence $M_m=\int u^m\,\dd\nu(u)$ has a presentation of dimension
at most $n$. Then the Mellin transform
\[
              \Mel_\nu(w)=\int_{(0,c]}u^w\,\dd\nu(u),\qquad \Re w\ge 0,
\]
continues to a meromorphic function on $\C$. Its poles are negative
rational numbers with bounded denominators. At every point $w_0$ and for
every $h\ge1$ the coefficient of $(w-w_0)^{-h}$ in its Laurent expansion
belongs to $\Sa_{n-h}$. In particular the poles have order at most $n$.
\end{maintheorem}

\begin{corollary}[shifted reciprocal powers]
\label{cor:recip}
Let $\Theta$ be a non-empty finite set of pairs $(a,d)$ with
$a\in\Q_{>0}$ and $d\in\Z_{\ge1}$. For arbitrary non-zero complex numbers
$A_{a,d}$,
\begin{equation}
 M_m=\sum_{(a,d)\in\Theta}\frac{A_{a,d}}{(m+a)^d}
 \quad\Longrightarrow\quad
 \mdim(M)=\max_{(a,d)\in\Theta}\bigl(d+\ell(A_{a,d})\bigr).
\label{eq:recip}
\end{equation}
\end{corollary}

The formula includes the value infinity. For algebraic $A\ne0$ the sequence
$A/(m+a)^d$ needs exactly $d$ variables. For transcendental $A\in\Sa_1$,
such as $\pi$ or $\log2$, it needs exactly $d+1$. This proves the claims
about the two sequences in \autoref{sec:example}. By the degree bound,
$\ell(\pi^j)=j$ (\autoref{prop:pilevel}). Hence, for all integers $j\ge0$,
$d\ge1$ and rational $a>0$,
\begin{equation}
        \mdim\Bigl(\frac{\pi^j}{(m+a)^d}\Bigr)=d+j .
\label{eq:exactrecip}
\end{equation}

\begin{corollary}[powers of central binomial coefficients]
\label{cor:binom}
Let $k\ge1$ and $r\ge0$ be integers, and let $X_m$ be either the central
binomial coefficient $\binom{2m}{m}$ or the Catalan number
$\frac{1}{m+1}\binom{2m}{m}$.
\begin{enumerate}
\item If $r<k$, the sequence $\pi^rX_m^k$ has no presentation, in any
number of variables.
\item If $r\ge k$, then $\mdim(\pi^rX_m^k)=r$.
\end{enumerate}
\end{corollary}

Part (1) uses \eqref{eq:invpi}. For $k=1$ and $r=0$ it also follows from
\autoref{cor:reducible} below, or from \citet{Rudge2026mass}, because the
generating functions $(1-4t)^{-1/2}$ and $(1-\sqrt{1-4t})/(2t)$ are
algebraic and not rational. Part (2) uses \eqref{eq:level}, through the
equality $\ell(\pi^j)=j$. The upper bounds in \eqref{eq:exactrecip} and in
(2) are elementary.

\subsection{The branch representation}
\label{sec:branchrep}

Let $G$ be the generating function of a presentation. Let $\Sigma$ be a
finite subset of the Riemann sphere, containing $0$ and $\infty$, such
that $G$ continues along every path in $\C\setminus\Sigma$ that starts in
the disc of convergence. Fix a base point $t_0>0$ in that disc with
$(0,t_0]\cap\Sigma=\varnothing$. For a loop $\gamma$ in $\C\setminus\Sigma$
based at $t_0$ write $G_\gamma$ for the germ at $t_0$ obtained by continuing
$G$ along $\gamma$. Put
\[
     V=\operatorname{span}_\C\{G_\gamma\},\qquad
     W=\operatorname{span}_\C\{G_\gamma-G\}.
\]
The fundamental group $\Gamma=\pi_1(\C\setminus\Sigma,t_0)$ acts on $V$ by
continuation, $W$ is an invariant subspace, and $V=\C G+W$. These spaces,
and the image of $\Gamma$ in the group of linear automorphisms of $V$, do
not depend on the choice of $\Sigma$ and $t_0$ (\autoref{sec:branch}). The
space $V$ has finite dimension (\autoref{lem:lattice}).

\begin{maintheorem}[branch representation]
\label{thm:D}
Suppose that a sequence of algebraic numbers $M_m$, not all zero, has a
presentation. Then $W\ne V$, and every $\Gamma$-invariant proper subspace
of $V$ is contained in $W$.
\end{maintheorem}

Thus $W$ is the unique maximal invariant proper subspace of $V$, the
quotient $V/W$ is a line with trivial action, and $V$ has no other simple
quotient. If $W\ne0$, the extension $0\to W\to V\to\C\to0$ does not split,
and it remains non-split modulo every invariant proper subspace of $W$.

\begin{corollary}
\label{cor:reducible}
Suppose that a sequence of algebraic numbers has a presentation. If the
monodromy representation on $V$ is completely reducible, then $G$ is a
rational function. In particular, if $G$ is an algebraic function, then it
is rational.
\end{corollary}

Both hypotheses of \autoref{thm:D} are needed (\autoref{rem:guards}).

\subsection{Diagonals of rational functions}
\label{sec:diagstatement}

For polynomials $f,h\in\C[x_1,\ldots,x_n]$ let
\begin{equation}
 G_{f,h}(t)=\sum_{m\ge0}t^m\int_{[0,1]^n}f(x)^mh(x)\,\dd x
           =\int_{[0,1]^n}\frac{h(x)}{1-tf(x)}\,\dd x .
\label{eq:polymoment}
\end{equation}
For a rational function $R\in\C(x_1,\ldots,x_d)$ which is regular at the
origin, with Taylor expansion $\sum_\alpha a_\alpha x^\alpha$, the
\emph{diagonal} of $R$ is $\Diag_R(t)=\sum_{m\ge0}a_{(m,\ldots,m)}\,t^m$.
Let $\Fmom$ be the subfield of $\C((t))$ generated over $\C(t)$ by the series
$G_{f,h}$ and all their derivatives, for all $n$, $f$ and $h$. Let $\Fdiag$
be the subfield generated over $\C(t)$ by the diagonals $\Diag_R$ and all
their derivatives, for all $d$ and $R$. The coefficients of $f$, $h$ and $R$
are arbitrary complex numbers. Let $\Fdiagbar$ be the algebraic closure of
$\Fdiag$ in an algebraic closure of $\C((t))$.

\begin{maintheorem}[separation from diagonals]
\label{thm:E}
The field $\Fmom$ is linearly disjoint over $\C(t)$ from $\Fdiagbar$. In
particular $\C(t)$ is algebraically closed in $\Fmom$.
\end{maintheorem}

\begin{corollary}
\label{cor:transc}
\begin{enumerate}
\item Every element of $\Fmom$ is either a rational function or
transcendental over $\Fdiag$.
\item Elements of $\Fmom$ which are algebraically independent over $\C(t)$ are
algebraically independent over $\Fdiagbar$.
\item A diagonal $\Diag_R$ which is not a rational function does not belong to
$\Fmom$.
\end{enumerate}
\end{corollary}

For example, for $n\ge1$ the series $\sum_mt^m/(m+1)^n=G_{x_1\cdots x_n,1}$ is not rational, by
\eqref{eq:jump} below, and neither are its dilates by complex numbers
$a\ne0$. So these are transcendental over the algebraic closure of
$\Fdiag$, which contains the complete elliptic integral
$\sum_m\binom{2m}{m}^2t^m=\frac2\pi K(16t)$ (\autoref{sec:brief}) and its
derivative; for $a=1$ the weaker statement that the series is not a
diagonal with algebraic coefficients also follows from integrality
(\autoref{sec:context}). The proof of
\autoref{thm:E} compares coefficients as in the proof of \autoref{thm:D}:
for algebraic data, branch differences on the moment side have
coefficients in $\pi\Per$, branches of diagonals in $d$ variables have
coefficients in $\pi^{-d}\Sa_d$, and these meet only in zero by
\eqref{eq:level}. Arbitrary complex coefficients are then
reached by specialisation. The statement that $\C(t)$ is algebraically
closed in $\Fmom$ uses only \eqref{eq:invpi}. \autoref{thm:shifts} shows
in addition that the dilates $Y(at)$ of an element $Y\in\Fmom\setminus\C(t)$,
for $a$ in a torsion-free subgroup of $\C^\times$, are algebraically
independent over $\Fdiagbar$.

\section{Arithmetic inputs}
\label{sec:inputs}

This section states the arithmetic facts which are used.
Theorems~\ref{thm:A}, \ref{thm:B} and \ref{thm:C} do not use them, and the
table in \autoref{sec:inputtable} lists the results which do. They are
strong transcendence statements (see the end of \autoref{sec:inputtable}).
All of them are theorems of the formal development: \autoref{thm:invpi},
(H1), (H2) and the existence of Hodge profiles are theorems of the
\textsc{Lean} library of \citet{OAIrepo}, used as they stand, and
\autoref{thm:level} and (H3) are derived from theorems of that library in
this project. \autoref{app:inputs} describes the systems and profiles of
the library in more detail, gives the proof of \autoref{thm:level}, and
names the formal declarations.

\subsection{The number \texorpdfstring{$1/\pi$}{1/pi}}

\begin{theorem}[\citealp{OAIrepo}; see {\citealp[Theorem~1.2 and Appendix~B]{Rudge2026}}]
\label{thm:invpi}
\begin{equation}
                   1/\pi\notin\Per,\qquad\text{equivalently}\qquad
                   \Qbar\cap\pi\Per=\{0\}.
\label{eq:invpi}
\end{equation}
\end{theorem}

For the equivalence: if $0\ne a=\pi p$ with $a\in\Qbar$ and $p\in\Per$,
then $1/\pi=p/a\in\Per$; conversely, $1/\pi\in\Per$ gives
$1=\pi\cdot\pi^{-1}\in\Qbar\cap\pi\Per$. The statement was expected by
\citet{KontsevichZagier2001}. A formal proof is contained in the
\textsc{Lean} library of the OpenAI mathematics repository \citep{OAIrepo},
and three preprints \citep{Stander2026,ZhangYang2026,Goel2026} deduce it
from a theorem on Galois orbits of period matrices \citep{OAIMonodromy}.
\citet[Appendix~B]{Rudge2026} describes both sources; only the first is
used here. The library's proof uses (H1), (H2) and the existence of a
profile for every non-zero period (\autoref{ex:profiles}(1)).

\subsection{The degree bound}

Recall that $\RR_q$ is the $\Qbar$-span of the absolutely convergent
integrals of rational functions with algebraic coefficients over
semialgebraic sets in $\R^q$ (\autoref{sec:statements}).

\begin{theorem}
\label{thm:level}
For every $q\ge0$,
\begin{equation}
        \RR_q\cap\pi^{q+1}\Per=\{0\}.
\label{eq:level}
\end{equation}
\end{theorem}

Its case $q=0$ is \eqref{eq:invpi}, since $\RR_0=\Qbar$. The theorem is
not stated in the library, nor in \citet{Rudge2026}. It is derived in this
project from theorems of the library, by the argument of
\autoref{sec:levelproof}: a non-zero element of $\RR_q$ has a Hodge profile
of degree at most $q$, while a non-zero element of $\pi^{q+1}\Per$ has one
of degree at least $q+1$.

\subsection{Hodge profiles}
\label{sec:profiles}

The definitions follow the library of \citet{OAIrepo}; I state them in
standard terms, and \autoref{app:inputs} gives the library's names and
details.

\paragraph{Systems.} A \emph{system} of rank $n$ consists of a matrix
$c\in\mathrm{GL}_n(\C)$, the \emph{comparison matrix}, and a homomorphism
$T\colon\C^\times\times\C^\times\to\mathrm{GL}_n(\C)$. The basic examples
come from finite complexes of schemes of finite type over $\Q$: $c$ is the
matrix of the comparison isomorphism between Betti and algebraic de Rham
cohomology in some degree, in rational bases of both, and $T(t_1,t_2)$
acts by $t_1^pt_2^{p'}$ on the piece $I^{p,p'}$ of the Deligne splitting of
the mixed Hodge structure. The systems \emph{of geometric origin} form the
smallest class which contains these and the trivial system of rank one, and
which is closed under direct sums, tensor products, duals and subquotients
(\autoref{app:inputs}). For a system $(c,T)$ put $\mu(t)=T(t,1)$, so that
$\mu(t)$ acts by $t^p$ on $I^{p,p'}$, and let $\MT$ be its Mumford--Tate
group, the smallest algebraic subgroup of $\mathrm{GL}_n$ defined over $\Q$
whose complex points contain the image of $T$.

\paragraph{The comparison theorem.} The library proves: for every system
$(c,T)$ of geometric origin, $T$ is the Deligne torus action of a rational
mixed Hodge structure, and the smallest subvariety of $\mathrm{GL}_n$
defined over $\Qbar$ which contains $c$ is the coset $c\,\MT$. In other words,
every polynomial relation with algebraic coefficients among the entries of
$c^{-1}$ and $c$ persists when $c^{-1}$ is replaced by $gc^{-1}$ for any
$g\in\MT(\C)$; in particular the entries of $c$ generate a field of
transcendence degree $\dim\MT$ over $\Qbar$. For these systems this is
Grothendieck's period conjecture, in the form in which the motivic Galois
group is replaced by the Mumford--Tate group. It is a strong statement. For
instance, the Kummer system of \autoref{ex:profiles}(2) for $z=2$ has a
Mumford--Tate group of dimension two, and the theorem then gives the
algebraic independence of $\pi$ and $\log2$; this consequence is not used
below, and it is not formalised in this project. The paper uses the
comparison theorem only through Theorems~\ref{thm:invpi}
and~\ref{thm:level} and the properties (H1)--(H3) below. The orbit theorem
on algebraic monodromy of \citet{OAIMonodromy} is a different statement,
and it is not used.

\paragraph{Profiles.} Let $A$ be a complex number and $P\in\C[t]$. Then
$A$ is \emph{exhibited by} $P$, and $P$ is a \emph{Hodge profile} of $A$,
if there are a system $(c,T)$ of geometric origin, of rank $n$ say, and a
polynomial $p(X,Y)$ with algebraic coefficients in the entries of two
$n\times n$ matrices, such that
\[
  p(c^{-1},c)=A\qquad\text{and}\qquad
  p\bigl(\mu(t)c^{-1},(\mu(t)c^{-1})^{-1}\bigr)=P(t)\quad
  \text{for all } t\in\C^\times .
\]
So $P$ is the evaluation of $p$ along the curve $t\mapsto\mu(t)c^{-1}$
in the torsor of periods; the condition is that this evaluation is a
polynomial in $t$, and not only a Laurent polynomial. Since $\mu(1)=1$,
$P(1)=A$; in particular $P\ne0$ if $A\ne0$. The following hold.
\begin{enumerate}
\item[(H1)] If $A$ is exhibited by $P$ and by $P'$, then $P=P'$.
\item[(H2)] If $A$ is exhibited by $P$ and $B$ by $Q$, then $AB$ is
exhibited by $PQ$.
\item[(H3)] If $A\in\RR_q$ is exhibited by $P$, then $\deg P\le q$.
\end{enumerate}
Statements (H1) and (H2) are theorems of the library. Both apply the
definitions to the direct sum of the two systems involved, which is again
of geometric origin; for (H1), the comparison theorem applied to the direct
sum shows that the two evaluations agree at every $t$, since
$\mu(t)\in\MT(\C)$. Statement (H3) is derived in this project
(\autoref{sec:levelproof}). The library also proves that every non-zero
period has a Hodge profile.

If $A$ is exhibited by $P$, the \emph{Hodge degree} of $A$ is
$\hdeg(A)=\deg P$, which is well defined by (H1). By (H2),
$\hdeg(AB)=\hdeg(A)+\hdeg(B)$ for non-zero $A$ and $B$ which are exhibited
by profiles. The existence of a profile for every non-zero period enters
the proofs of Theorems~\ref{thm:invpi} and~\ref{thm:level}, and otherwise
only \autoref{rem:elliptic}; the lower bounds of \autoref{sec:hodge} use
explicit profiles.

\begin{example}
\label{ex:profiles}
The two systems behind the profiles of $\pi$ and $\log z$ used in
\autoref{sec:hodge}, in the normalisation of the library.

(1) The Tate object $\Q(1)$ has rank one, comparison matrix $c=(2\pi\ii)$
and cocharacter $\mu(t)=t^{-1}$. For $p(X,Y)=Y/(2\ii)$ one has
$p(c^{-1},c)=\pi$, and $(\mu(t)c^{-1})^{-1}=2\pi\ii\,t$ gives $P(t)=\pi t$.
So $\hdeg(\pi)=1$. Reading the other entry, $p(X,Y)=2\ii X$ gives
$p(c^{-1},c)=1/\pi$ and the Laurent monomial $t^{-1}/\pi$, which is not a
profile. If $1/\pi$ were a period, it would have a profile $Q$; then $1$,
which is exhibited by the constant $1$, would by (H2) also be exhibited by
$\pi tQ$, against (H1). This is, in substance, the proof of
\autoref{thm:invpi} in the library.

(2) For algebraic $z\ne0$ the formal development uses a system of rank two
for the Kummer motive of $z$, with rows and columns indexed by a path
direction and the Tate direction, in which
\[
  c^{-1}=\begin{pmatrix}1&\log z\\0&2\pi\ii\end{pmatrix},\qquad
  \mu(t)=\begin{pmatrix}1&\kappa(1-t)\\0&t\end{pmatrix},\qquad
  \kappa=-\frac{\log z}{2\pi\ii}.
\]
Then $\mu(t)c^{-1}$ has the entries $1$, $t\log z$, $0$ and $2\pi\ii\,t$.
For $p(X,Y)=X_{12}$ this gives $p(c^{-1},c)=\log z$ and $P(t)=t\log z$, so
$\hdeg(\log z)=1$ for $z\ne1$.
\end{example}

Properties (H1)--(H3) do not by themselves produce the profiles of
particular numbers; each needs a system of geometric origin and a
computation. Besides the Tate system, which is in the library, the
\emph{Kummer profiles} of \autoref{ex:profiles}(2) and the \emph{MZV
profiles} of multiple zeta values (\autoref{sec:hodge}) are used; their
sources are given in \autoref{app:inputs}, and the table of
\autoref{sec:inputtable} lists the results which use them.

\part{Variations, coefficients and exact dimensions}
\label{part:one}

\section{Parameter integrals}
\label{sec:param}

This section proves the coefficient bound for the spaces $\I_q$
(\autoref{prop:moving}): in the expansion of a parameter integral in $q$
variables, the coefficient of $r^\beta(\log r)^j$ is an integral in
$q-j$ variables. The idea is to compute the coefficient as a Laurent
coefficient of a Mellin transform $\int_0^\epsilon r^{w-\beta-1}P(r)\,\dd r$,
which is an integral in $q+1$ variables depending on the complex parameter
$w$. After rectilinearisation, a pole of order $h$ of such an integral at
$w=0$ is produced by $h$ of the variables, and its coefficient is an
integral over the remaining ones (\autoref{lem:mellin}).

\subsection{Expansions}

Let $\NN$ be the set of functions on an interval $(0,\rho)$ of the form
\begin{equation}
     P(r)=\sum_{j=0}^{J}(\log r)^j\,\phi_j(r^{1/e}),
\label{eq:nilsson}
\end{equation}
where $e\ge1$ is an integer and each $\phi_j$ is a Laurent series with
finite principal part, convergent on a punctured disc. Collecting terms,
\eqref{eq:nilsson} is a convergent series $\sum p_{\beta,j}r^\beta(\log r)^j$
with $\beta\in e^{-1}\Z$ bounded below; I call it the \emph{expansion} of
$P$ and the $p_{\beta,j}$ its coefficients. The right side of
\eqref{eq:nilsson} is holomorphic on the universal cover of a punctured disc
$0<|r|<\rho'$, and on every sector of bounded argument it is
$O(|r|^{-L})$ for some $L$. The set $\NN$ is a ring, and it is stable
under $\dd/\dd r$.

Call $r_0\in\R$ \emph{generic} if every condition on $r$ which is
semialgebraic over $\Ralg$ and holds at $r_0$ holds on a neighbourhood
of $r_0$. A semialgebraic subset of $\R$ is a finite union of points of
$\Ralg$ and intervals with end points in $\Ralg\cup\{\pm\infty\}$, so every
$r_0\notin\Ralg$ is generic. In particular every non-empty open interval
contains generic points.

The main tool is the arithmetic rectilinearisation theorem of
\citet[Definition~2.5 and Theorem~2.6]{Rudge2026}, in the following form.
Let $\kk\subseteq\R$ be a real closed field.

\begin{theorem}[rectilinearisation; \citealp{Rudge2026}]
\label{thm:rect}
Given finitely many real functions on $(0,1)^N$ which are semialgebraic over
$\kk$, there are finitely many injective analytic maps $\tau$
(\emph{charts}) from $(0,1)^N$ into itself, semialgebraic over $\kk$, with
non-vanishing Jacobian determinant, with disjoint images and with union of
images of full measure, such that the following holds. On each chart, each
pulled-back function and the Jacobian determinant is either identically zero
or of the form $y^\lambda v(y)$ with $\lambda\in\Z^N$, where $v$ is
analytic on a neighbourhood of the closed cube and has no zero on the closed
cube. The restrictions of the units $v$ to the closed cube are
semialgebraic over $\kk$.
\end{theorem}

The partial derivatives of the units, and their restrictions to faces of
the cube, are then semialgebraic over $\kk$ as well, since they are limits
of difference quotients. The proof in \citet[Appendix~A]{Rudge2026} is given
for $\kk=\Ralg$, and it uses only that $\kk$ is a real closed subfield of
$\R$ which contains the coefficients of the data. So it applies to every
such field.

\begin{lemma}[generic fibres]
\label{lem:genericfibre}
Let $g\ge0$ be semialgebraic on $\R\times[0,1]^q$, and let $r_0$ be generic
with $\int_{[0,1]^q}g(r_0,x)\,\dd x<\infty$. Then
$r\mapsto\int_{[0,1]^q}g(r,x)\,\dd x$ is finite and continuous on a
neighbourhood of $r_0$.
\end{lemma}

\begin{proof}
Let $\kk_{r_0}\subset\R$ be the field of real numbers which are algebraic
over $\Ralg(r_0)$. It is real closed, so \autoref{thm:rect} applies over
$\kk_{r_0}$. Apply it to $g(r_0,\cdot)$ on $B_q=(0,1)^q$. This gives charts
$\tau_1,\dots,\tau_s$ of $B_q$. Let $Z$ be the set of indices $i$ with
$g(r_0,\tau_i(\cdot))=0$ on $B_q$. For $i\notin Z$,
\[
 g(r_0,\tau_i(y))\,|\det\tau_i'(y)|=y^{\lambda_i}v_i(y)\qquad(y\in B_q),
\]
where $v_i$ is analytic on a neighbourhood of the closed cube and has no
zero there.

Every element of $\kk_{r_0}$ is defined by a formula over $\Ralg$ with the
parameter $r_0$: it is the $k$-th real root of a polynomial over
$\Ralg[r_0]$, and the $k$-th real root of a polynomial over $\Ralg[r]$ is
a semialgebraic function of $r$ over $\Ralg$
\citep[Propositions~2.2.4 and~5.2.2]{BochnakCosteRoy1998}; more generally
see definable choice \citep[Chapter~6, (1.2)]{vandenDries1998}. So $\tau_i$ and the restriction of $v_i$ to the closed
cube are the values at $r=r_0$ of families $\tau_i(r,\cdot)$ and
$v_i(r,\cdot)$ which are semialgebraic over $\Ralg$. The following
properties are first-order conditions on $r$ which hold at $r_0$, so they
hold for all $r$ near $r_0$.
\begin{itemize}
\item The maps $\tau_i(r,\cdot)$ are $C^1$ and injective from $B_q$ into
  $B_q$, with disjoint images and non-vanishing Jacobian determinant.
\item The complement of the union of the images has no interior point.
\item For $i\in Z$, $g(r,\tau_i(r,y))=0$ on $B_q$. For $i\notin Z$, the
  identity $g(r,\tau_i(r,y))\,|\det\partial_y\tau_i(r,y)|=y^{\lambda_i}v_i(r,y)$
  holds on $B_q$.
\item For $i\notin Z$, $v_i(r,\cdot)$ is continuous on the closed cube.
\end{itemize}
A semialgebraic set without interior points is a null set. So for $r$ near
$r_0$ the change of variables formula gives
\[
 \int_{[0,1]^q}g(r,x)\,\dd x=\sum_{i\notin Z}\int_{B_q}y^{\lambda_i}v_i(r,y)\,\dd y .
\]
The integral at $r_0$ is finite and $v_i(r_0,\cdot)$ has no zero on the
closed cube, so every entry of $\lambda_i$ is greater than $-1$ for $i\notin Z$.

It remains to show that $r\mapsto v_i(r,\cdot)$ is continuous in the uniform
norm on the closed cube, near $r_0$. Let $\eta>0$ be rational, and choose a
polynomial $p$ with rational coefficients with $|v_i(r_0,y)-p(y)|\le\eta$
on the closed cube. The condition ``$|v_i(r,y)-p(y)|\le\eta$ for all $y$ in
the closed cube'' is semialgebraic over $\Ralg$ in $r$, so it holds near
$r_0$, and then $\|v_i(r,\cdot)-v_i(r_0,\cdot)\|_\infty\le2\eta$. So the
family is continuous in the uniform norm at $r_0$. Continuity in the
uniform norm at a given parameter is again a first-order condition on the
parameter, so it holds at every $r$ near $r_0$. Since
\[
 \Bigl|\int_{B_q}y^{\lambda_i}\bigl(v_i(r,y)-v_i(r',y)\bigr)\,\dd y\Bigr|
 \le\|v_i(r,\cdot)-v_i(r',\cdot)\|_\infty\int_{B_q}y^{\lambda_i}\,\dd y,
\]
the integral is finite and continuous near $r_0$.
\end{proof}

\begin{lemma}[expansion and mass]
\label{lem:growth}
Let $P\in\I_q$ with a kernel $k$ as in \eqref{eq:parameter}.
\begin{enumerate}
\item $P$ agrees on some interval $(0,\rho)$ with a function in $\NN$.
\item The coefficients $p_{\beta,j}$ are uniquely determined by the germ
of $P$.
\item There are a positive integer $L$ and a rational $\epsilon>0$ with
\[
             \int_0^\epsilon\int_{[0,1]^q}r^L|k(r,x)|\,\dd x\,\dd r<\infty .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Restrict to a small interval with rational end point and extend the
integrand by zero off the cube. By the theorem of
\citet[Theorem~1.3]{CluckersMiller2011}, applied to the real and imaginary
parts of $k$, each of the two integrals is a finite sum of products of
globally subanalytic functions of $r$ and logarithms of positive globally
subanalytic functions of $r$. By the Puiseux lemma in one variable
\citep[Proposition~1.8.4]{Valette2025}, a non-zero globally subanalytic
germ at $0^+$ is $r^a v(r^{1/e})$ on some interval $(0,\rho)$, with $a\in\Q$,
$v$ a convergent power series and $v(0)\ne0$. If the function is positive,
its logarithm is $a\log r+\log v(r^{1/e})$, and $\log v$ is again a
convergent power series. Taking a common $e$ gives (1).

(2) It suffices to show that a function \eqref{eq:nilsson} which vanishes
on an interval has all coefficients zero. Otherwise divide by the smallest
power $r^\beta$ which occurs. The terms with that exponent form a non-zero
polynomial in $\log r$, which does not tend to zero as $r\to0$, while all
other terms tend to zero.

(3) This part does not use (1). Choose a rational $\epsilon_0\in(0,1]$ such
that $k(r,\cdot)$ is absolutely integrable for $0<r<\epsilon_0$, and extend
$k$ by zero to all $r\notin(0,\epsilon_0)$. Put
$\Phi(r)=\int_{[0,1]^q}|k(r,x)|\,\dd x$, which is finite for every $r$.
Finiteness of every fibre integral does not by itself bound the mass near
$r=0$. For example, for rational $c\in(0,\epsilon_0)$ let $k(r,x)=|r-c|^{-1}$
for $r\ne c$ and $k(c,x)=0$. Every fibre integral is finite, but
$\int_{c-\eta}^{c+\eta}\Phi=\infty$ for $0<\eta<c$. The point is to show
that such parameters $c$ do not accumulate at $0$.

\emph{Step 1: slabs of finite mass.} Every interval $(0,m_0)$,
$0<m_0\le\epsilon_0$, contains $\alpha<\beta$ with
$\int_\alpha^\beta\Phi(r)\,\dd r<\infty$. Indeed, take a generic
$r_0\in(0,m_0)$. By \autoref{lem:genericfibre} with $g=|k|$, $\Phi$ is
bounded near $r_0$.

Geometrically, Step~2 excludes a chart on which the density has a
non-integrable singularity $y_i^{b_i}$, $b_i\le-1$, along a face
$\{y_i=0\}$ on which $r$ does not vanish, while $r$ tends to $0$ along
another coordinate $y_j$: then every thin slab $\{\alpha<r<\beta\}$ near
$r=0$ has, over every value of $y_i\in(0,1)$, a section whose measure is
bounded below independently of $y_i$, and so has infinite mass, against
Step~1.

\emph{Step 2: charts.} On $B_{1+q}=(0,1)^{1+q}$, with coordinates
$(r,x)$, let $T(r,x)=r$ for $r<\epsilon_0$ and $T=0$ otherwise, and let
$h=|k|$. Rectilinearise $T$ and $h$ on $B_{1+q}$. On a chart $\tau$, either
$h\circ\tau=0$, or $T\circ\tau=0$, or
\[
  T\circ\tau=y^au,\qquad H:=(h\circ\tau)\,|\det\tau'|=y^bv,
\]
with $a,b\in\Z^{1+q}$. Here $u,v$ are analytic on a neighbourhood of the
closed cube, without zeros there, and $u,v>0$ on $B_{1+q}$. Since $T$ is
bounded, $a\ge0$; otherwise $y^au$ would be unbounded. Let $0<\kappa_u\le u$
and $u\le C$ on the closed cube, with $C\ge 1$. I claim that one of the
following holds.
\begin{enumerate}
\item[(i)] $a=0$. Then $T\circ\tau\ge\kappa_u$.
\item[(ii)] $b_i>-1$ for every $i$ with $a_i=0$.
\end{enumerate}
Suppose not. Then there are $j$ with $a_j\ge1$ and $i\ne j$ with $a_i=0$
and $b_i\le-1$. Put $m_0=2^{-|a|}\kappa_u$, where $|a|=a_1+\cdots+a_{1+q}$.
Let $y'$ be a point with $y'_i\in(0,1)$ and $y'_l\in(\frac12,1)$ for
$l\ne i,j$, and let $y(s)$ be $y'$ with the $j$-th coordinate replaced by
$s\in[0,1]$. Consider $\phi(s)=y(s)^au(y(s))$ on $[0,\frac34]$. For $s>0$
it equals $T(\tau(y(s)))$.
\begin{itemize}
\item $\phi(0)=0$, because $a_j\ge1$.
\item $\phi(\frac34)\ge m_0$, because $a_i=0$. Since $\phi(\frac34)$ is a
  value of $T$, this also gives $m_0<\epsilon_0$.
\item $\phi(s)\le Cs$, because the other factors of $y^a$ are at most $1$.
\item $\phi$ is Lipschitz with a constant $\Lambda$ independent of $y'$,
  since $y^au$ is analytic on a neighbourhood of the closed cube.
\end{itemize}
Let $0<\alpha<\beta<m_0$ and $S=\{s\in(0,\frac34):\alpha<\phi(s)<\beta\}$.
By the intermediate value theorem $\phi(S)\supseteq(\alpha,\beta)$, so
$|S|\ge(\beta-\alpha)/\Lambda$. On $S$ one has $s>\alpha/C$. Hence
$H\ge c_0\,y_i^{b_i}$ at the points $y(s)$, $s\in S$, with $c_0>0$
independent of $y'$; it depends on $\alpha$, through the bound $s>\alpha/C$,
which is harmless since $\alpha$ is fixed below. By Tonelli's theorem
\[
 \int_{\{\alpha<T\circ\tau<\beta\}}H\,\dd y\ \ge\
 \frac{c_0(\beta-\alpha)}{\Lambda}\,2^{-(q-1)}\int_0^1y_i^{b_i}\,\dd y_i=\infty .
\]
The left side is at most $\int_\alpha^\beta\Phi$, by Tonelli's theorem and
the change of variables formula on the image of $\tau$. This holds for all
$0<\alpha<\beta<m_0$, which contradicts Step~1 since $m_0\le\epsilon_0$.
This proves the claim.

\emph{Step 3: the weight.} Let $\kappa\le\epsilon_0$ be rational and
smaller than $\kappa_u$ for every chart of type (i). Choose a positive
integer $L$ with $La_j+b_j>-1$ for every chart of type (ii) and every $j$
with $a_j\ge1$. On a chart of type (i), the set $\{T\circ\tau<\kappa\}$ is
empty. On a chart of type (ii),
\[
 (T\circ\tau)^L H=y^{La+b}u^Lv,
\]
and every entry of $La+b$ is greater than $-1$, by (ii) where $a_i=0$ and by the
choice of $L$ where $a_i\ge1$. Since $u^Lv$ is bounded, this function is
integrable on $B_{1+q}$. Charts with $h\circ\tau=0$ or $T\circ\tau=0$
contribute nothing on $\{0<r<\kappa\}$. The images of the charts have full
measure, so by Tonelli's theorem and the change of variables formula
\[
 \int_0^\kappa\int_{[0,1]^q}r^L|k(r,x)|\,\dd x\,\dd r
 \le\sum_{\tau\text{ of type (ii)}}\int_{B_{1+q}}y^{La+b}u^Lv\,\dd y<\infty .
\]
This is (3) with $\epsilon=\kappa$.
\end{proof}

Part (3) uses only rectilinearisation and \autoref{lem:genericfibre}; it
does not use part (1) or the theorem of Cluckers and Miller.

The following elementary formula is used several times. For $u>0$,
\begin{equation}
                  \log u=\int_0^1\frac{u-1}{1+v(u-1)}\,\dd v .
\label{eq:log}
\end{equation}
The integrand is semialgebraic in $(u,v)$ and has the sign of $u-1$. So a
logarithm of a positive semialgebraic function costs one integration
variable.

\subsection{Filtered principal parts}

\begin{lemma}[filtered principal parts]
\label{lem:mellin}
Let $R\ge0$ be a bounded real semialgebraic function and $g$ a complex
semialgebraic function on $(0,1)^N$, such that $R^{w_0}|g|$ is integrable
for some $w_0>0$. Integrating over the set where $R>0$, put
\[
 I(w)=\int R^w g\,\dd x .
\]
Then $I$ continues from $\Re w>w_0$ to a meromorphic function on a
half-plane $\Re w>-\delta$, $\delta>0$, and for every $h\ge1$ the
coefficient of $w^{-h}$ in its Laurent expansion at zero belongs to
$\Sa_{N-h}$.
\end{lemma}

\begin{proof}
Rectilinearise $R$ and the real and imaginary parts of $g$ simultaneously.
Change variables on each chart and absorb the absolute value of the
Jacobian determinant into $g$. Charts on which $R$ vanishes contribute
nothing. On the other charts $R\circ\tau=y^\kappa u$ with a unit $u$, and
$u>0$ on the open cube because $R\ge0$ is not identically zero there.
Treating real and imaginary parts separately, it suffices to consider one
integral
\[
 I_0(w)=\int_{(0,1)^N} y^{\kappa w+\lambda} A(w,y)\,\dd y,\qquad
 A(w,y)=u(y)^w v(y),
\]
where $u>0$ and $v$ are units as in \autoref{thm:rect} and
$\kappa,\lambda\in\Z^N$. Here $\kappa_i\ge0$ because $R$ is bounded. Since
$R^{w_0}|g|$ is integrable, $\kappa_iw_0+\lambda_i>-1$ for every $i$. So
$\lambda_i<0$ implies $\kappa_i>0$. Let $J=\{i:\lambda_i<0\}$ and
$m_i=-\lambda_i$ for $i\in J$.

Let $\mathsf T_i$ be the Taylor projection in the variable $y_i$ at $y_i=0$
through degree $m_i-1$. The operators $\mathsf T_i$ and $1-\mathsf T_i$ for
different $i$ commute. Expand $A=\prod_{i\in J}\bigl(\mathsf T_i+(1-\mathsf
T_i)\bigr)A$. In each summand let $S\subseteq J$ be the set of indices
where $\mathsf T_i$ is applied, and fix a Taylor monomial $y_i^{\mu_i}$,
$0\le\mu_i<m_i$, for each $i\in S$. For $\Re w$ large the integration over
the variables $y_S$ gives the factor
\begin{equation}
              \prod_{i\in S}(\kappa_i w+\lambda_i+\mu_i+1)^{-1},
\label{eq:denom}
\end{equation}
and there remains the integral over $y_{S^c}\in(0,1)^{N-|S|}$ of
$\prod_{i\notin S}y_i^{\kappa_iw+\lambda_i}$ times the amplitude
 \[
  B(w,y_{S^c})=
   \Bigl(\prod_{i\in J\setminus S}(1-\mathsf T_i)\Bigr)
   \Bigl(\prod_{i\in S}
   \frac{\partial_i^{\mu_i}}{\mu_i!}\Bigr) A(w,y)\Big|_{y_S=0}.
 \]
For $w$ in a compact set $\Omega$ the iterated Taylor remainder formula gives
\[
 |B(w,y_{S^c})|\le C_\Omega\prod_{i\in J\setminus S}y_i^{m_i},
\]
because all mixed partial derivatives of $A$ are bounded on $\Omega$ times the
closed cube. Choose $\delta>0$ with $\kappa_i\delta<1/2$ for all $i$. For
$\Re w>-\delta$ the remaining integrand is then dominated, locally
uniformly in $w$, by an integrable function. So the remaining integral is
holomorphic there. Multiplying by \eqref{eq:denom} and summing gives the
meromorphic continuation. The possible poles lie among the zeros of the
affine polynomials $\kappa_iw+\lambda_i+\mu_i+1$ whose reciprocals make up
\eqref{eq:denom}, which are finitely many rational numbers. Some of them
may be positive, at $w=(m_i-\mu_i-1)/\kappa_i$ with $\mu_i<m_i-1$; they lie
in $\Re w<w_0$, and they can be genuine poles of $I$, as for
$\int_0^1y^{w-2}\,\dd y=(w-1)^{-1}$. Only the expansion at zero is used
below. After decreasing $\delta$, zero is the only possible pole in the
disc $|w|<\delta$.

A factor in \eqref{eq:denom} has a pole at zero exactly when
$\mu_i=m_i-1$. It is then $(\kappa_iw)^{-1}$. The other factors are
holomorphic at zero with rational Taylor coefficients, since then
$\lambda_i+\mu_i+1\ne0$. Suppose that $p$
factors have a pole at zero. This summand contributes to the coefficient of
$w^{-h}$ only if $p\ge h$, and the contribution is a rational combination
of the derivatives of order $a\le p-h$ at $w=0$ of the remaining integral.
I claim that such a derivative belongs to $\Sa_{N-|S|+a}$. Since
$p\le|S|$, this gives
\[
                 N-|S|+a\ \le\ N-p+(p-h)=N-h ,
\]
and the lemma follows. If $h>N$ there is no contribution at all.

To prove the claim, differentiate under the integral sign. Each derivative
falls on a power $y_i^{\kappa_iw}$, giving a factor $\kappa_i\log y_i$, or
on $u^w$ inside the amplitude, giving a factor $\log u$. At $w=0$ the
amplitude with $a'$ factors $\log u$ is obtained from $(\log u)^{a'}v$ by
the same Taylor operations in $y$. Write each factor $\log u$ by
\eqref{eq:log} with its own auxiliary variable, \emph{before} applying the
Taylor operations. The resulting integrand is analytic in $y$ near the
closed cube. It and its $y$-derivatives are bounded uniformly in the
auxiliary variables, since $u$ is bounded above and away from zero. The
Taylor operations commute with the auxiliary integrations. They produce
functions which are semialgebraic over $\Ralg$ in all variables, and the
remainder bound above holds uniformly in the auxiliary variables. Write
each factor $\log y_i$ by \eqref{eq:log} as well. Its integrand has constant
sign, so the integral of its absolute value is $|\log y_i|$. The total
integrand is therefore absolutely integrable, because every power of
$|\log y_i|$ is integrable against the bounded function which remains at
$w=0$. Hence the derivative is an absolutely convergent integral of a
semialgebraic function in $N-|S|+a$ variables.
\end{proof}

\subsection{The coefficient bound}

\begin{proposition}[coefficients of parameter integrals]
\label{prop:moving}
Let $P\in\I_q$, and let $p_{\beta,j}$ be the coefficient of
$r^\beta(\log r)^j$ in its expansion. Then
\[
                         p_{\beta,j}\in\Sa_{q-j}.
\]
In particular $p_{\beta,j}=0$ for $j>q$.
\end{proposition}

\begin{proof}
Use \autoref{lem:growth}. Choose a rational $\epsilon\in(0,1)$ for which the
mass bound (3) holds and which lies inside the interval of convergence of
the expansion. Fix $\beta\in\Q$ and consider
\[
 I_\beta(w)=\int_0^\epsilon r^{w-\beta-1}P(r)\,\dd r.
\]
For $\Re w\ge w_0$, with $w_0>0$ and $w_0-\beta-1\ge L$, Fubini's theorem and the
mass bound show that this is the integral of \autoref{lem:mellin} with
$N=q+1$, $R=r$ and $g=\mathbf 1_{r<\epsilon}\,r^{-\beta-1}k(r,x)$. The
data are semialgebraic over $\Ralg$ because $\beta$ and $\epsilon$ are
rational. So $I_\beta$ is meromorphic near zero and
$[w^{-j-1}]I_\beta\in\Sa_{q-j}$.

The same coefficient can be computed from the expansion. Subtract from $P$
the finitely many terms with exponent $\beta'\le\beta$. The remainder is
$O(r^{\beta+\eta})$ for some $\eta>0$, because the exponents are discrete,
the series converges and the degree in $\log r$ is bounded. Its
contribution to $I_\beta$ is holomorphic for $\Re w>-\eta$. A subtracted
monomial $r^{\beta'}(\log r)^l$ contributes
\[
             \partial_w^l\, \frac{\epsilon^{w+\beta'-\beta}}
                                       {w+\beta'-\beta}.
\]
For $\beta'<\beta$ this is holomorphic at $w=0$. For $\beta'=\beta$ it is
$(-1)^l\,l!\,w^{-l-1}$ plus a function holomorphic at zero, because
$(\epsilon^w-1)/w$ is entire. The two meromorphic continuations of
$I_\beta$ agree. Therefore
\begin{equation}
 [w^{-j-1}]I_\beta=(-1)^j j!\,p_{\beta,j}\ \in\ \Sa_{q-j} .
\label{eq:extract}
\end{equation}
The exponents of the expansion are rational, so every coefficient is
covered.
\end{proof}

The bound is sharp for a single monomial. If $A\ne0$ has finite level, the
germ $A\,r^\beta(\log r)^j$ with $\beta\in\Q$ belongs to $\I_q$ exactly
when $q\ge j+\ell(A)$. The necessity is \autoref{prop:moving}. For the
sufficiency write $A$ as an integral in $\ell(A)$ variables and each of the
$j$ logarithms by \eqref{eq:log}.

\section{Variations}
\label{sec:variations}

This section proves Theorems~\ref{thm:A} and~\ref{thm:B}, using one
statement from Part~II. The inclusion $2\pi\ii\,\I_{n-1}\subseteq\V_n$ is
elementary: a parameter integral $P(u)$ on an interval $[a,b]$ is placed
in the Cauchy integral $-\int_a^bP(u)\,\dd u/(u-t)$, which jumps by $2\pi\ii
P$ when $t$ goes once positively around the end point $a$, because
$\int_a^b\dd u/(u-t)=\log(b-t)-\log(a-t)$ changes by $-2\pi\ii$ (\autoref{lem:cauchy}). The
reverse inclusion is the main content of the paper. It follows from a
description of the branches of the generating function along a ray,
\autoref{thm:rays}, whose proof occupies Part~II.

\subsection{A prescribed change at an end point}

\begin{lemma}[a prescribed change at an end point]
\label{lem:cauchy}
Let $0<a<b$ be rational. Let $k$ be semialgebraic and absolutely
integrable on $[a,b]\times[0,1]^q$, and suppose that
$P(u)=\int_{[0,1]^q} k(u,x)\,\dd x$ agrees almost everywhere on $[a,b]$
with a function holomorphic on a neighbourhood of $[a,b]$, again denoted
$P$. Then
\[
                G(t)=-\int_a^b\frac{P(u)}{u-t}\,\dd u,\qquad |t|<a,
\]
is the generating function of a presentation with a single term on
$[0,1]^{q+1}$ and observable $x_1/a$. It continues analytically along a
small positive circuit about $a$ which starts at a point of $(0,a)$, and
the continuation changes it by $2\pi\ii P(t)$.
\end{lemma}

\begin{proof}
Substitute $u=a/y$. For $|t|<a$,
\begin{equation}
 G(t)=\int_{[0,1]^{q+1}}\frac{b_0(y,x)}{1-t y/a}\,\dd y\,\dd x,\qquad
 b_0(y,x)=-\mathbf 1_{[a/b,1]}(y)\,\frac{k(a/y,x)}{y}.
\label{eq:projection}
\end{equation}
The density $b_0$ is semialgebraic and absolutely integrable. Expanding the
geometric series gives \eqref{eq:mom} with the observable $y/a$.

For $t$ in a small disc about $a$ and not in $[a,b]$,
\[
 G(t)=-\int_a^b\frac{P(u)-P(t)}{u-t}\,\dd u
           +P(t)\bigl(\log(a-t)-\log(b-t)\bigr),
\]
where the logarithms are real for real $t<a$. The divided difference is
holomorphic in $t$ on the disc, and so is $\log(b-t)$. Along a positive
circuit about $a$ the function $\log(a-t)$ increases by $2\pi\ii$.
\end{proof}

\begin{proof}[Proof of $2\pi\ii\,\I_{n-1}\subseteq\V_n$ and of the last
sentence of \autoref{thm:A}]
Let $n\ge1$ and $P\in\I_{n-1}$ with kernel $k$. By \autoref{lem:growth}(1),
$P$ extends to a holomorphic function on a neighbourhood of an interval
$(0,\rho)$. By \autoref{lem:growth}(3) there are rational numbers
$0<a<b<\rho$ such that $k$ is absolutely integrable on
$[a,b]\times[0,1]^{n-1}$: on $[a,b]$ the weight $r^L$ is bounded below.
Apply \autoref{lem:cauchy}. The function $G$ is holomorphic on $|t|<a$. Its
continuation along the segment $[0,t_1]$, $t_1<a$ close to $a$, followed by
the circuit about $a$, is $G+2\pi\ii P$ near $t_1$. Both $G$ and
$G+2\pi\ii P$ continue along $(0,t_1]$. Their difference is the germ
$2\pi\ii P$. The observable is $c\,x_1$ with $c=1/a\in\Q_{>0}$.
\end{proof}

\begin{proof}[Proof of the converse part of \autoref{thm:B}]
Let $\Delta$ be a finite sum of terms $c_{\beta,j}t^\beta(\log t)^j$ with
$c_{\beta,j}/(2\pi\ii)\in\Sa_{n-1-j}$, and put $P=\Delta/(2\pi\ii)$. On
$[1,2]\times[0,1]^{n-1}$ write the scalar $c_{\beta,j}/(2\pi\ii)$ as an
integral over $n-1-j$ coordinates, and write each of the $j$ factors
$\log u$ by \eqref{eq:log} with one further coordinate. The function
$u^\beta$ is semialgebraic on $[1,2]$, because $\beta$ is rational. All
factors depending on $u$ are bounded there. So
$P(u)=\int_{[0,1]^{n-1}}k(u,x)\,\dd x$ with $k$ semialgebraic and
absolutely integrable, and $P$ is holomorphic on the plane cut along
$(-\infty,0]$. Apply \autoref{lem:cauchy} with $a=1$, $b=2$. The resulting
presentation has one term on $[0,1]^n$ with observable $x_1$, its
generating function changes by $\Delta$ along a positive circuit about $1$,
and $\Delta$ continues along $(0,1)$. So $\Delta\in\V_n$.
\end{proof}

For example, for $n\ge1$ the series
$\sum_m t^m/(m+1)^n=\int_{[0,1]^n}(1-tx_1\cdots x_n)^{-1}\,\dd x$ has a presentation of dimension $n$, and its change along a positive circuit
about $1$ is
\begin{equation}
    -\frac{2\pi\ii}{(n-1)!}\,t^{-1}(\log t)^{n-1}.
\label{eq:jump}
\end{equation}
Indeed, the substitution $x_i=\e^{-s_i}$, $u=\exp(\sum s_i)$ gives
$\frac{1}{(n-1)!}\int_1^\infty u^{-1}(\log u)^{n-1}(u-t)^{-1}\,\dd u$, and
the splitting in the proof of \autoref{lem:cauchy} applies on $[1,2]$; the
remaining integral over $[2,\infty)$ is holomorphic near $t=1$. By
\autoref{thm:B} the coefficient $-2\pi\ii/(n-1)!$ of $(\log t)^{n-1}$
shows again that $n$ variables are needed.

\subsection{Branches on a ray}
\label{sec:raystatement}

Fix a presentation \eqref{eq:mom} of dimension at most $n$ and put
\[
                 H(s)=s^{-1}G(1/s)=\sum_{m\ge0}M_ms^{-m-1}.
\]
\autoref{prop:continuation} in Part~II provides a finite set $E\subset\Qbar$
with $0\in E$ such that the germ of $H$ at infinity continues along every
path in $\C\setminus E$. A \emph{ray} is a map
\begin{equation}
            s(r)=a+\xi r \quad\text{or}\quad s(r)=\xi/r,
         \qquad a,\xi\in\Qbar,\quad \xi\ne0,\quad 0<r<r_0,
\label{eq:raydef}
\end{equation}
where $r_0$ is rational and so small that $s(r)\notin E$. Expansions are
taken in the parameter $r$, with $\log r$ real. This matters, because a
rescaling of $r$ by a transcendental constant can change the arithmetic
nature of a coefficient. A \emph{branch of $H$ on the ray} is a germ at
$r=0^+$ obtained by continuing $H$ from infinity along a path to a point of
the ray and then along the ray towards $r=0$.

\begin{theorem}[one branch and two branches on a ray]
\label{thm:rays}
Let $H$ come from a presentation of dimension at most $n$, and let $s(r)$
be a ray \eqref{eq:raydef}.
\begin{enumerate}
\item Every branch of $H$ on the ray belongs to $\I_n$.
\item The difference of two branches of $H$ on the ray belongs to
$2\pi\ii\,\I_{n-1}$.
\end{enumerate}
\end{theorem}

This is proved in \autoref{sec:transport}. Part (1) is the easy half: a
branch is the integral of a closed form over a chain which moves with $r$,
and this has to be rewritten as one semialgebraic integral for all $r$.
Part (2) is the heart of the paper. The difference of two branches is
$2\pi\ii$ times the integral of a residue form over a relative cycle in
the fibre $\{U=s(r)\}$ of an algebraic extension $U$ of the observable,
and this fibre has one dimension less.

\begin{corollary}[coefficients on a ray]
\label{cor:raycoeff}
In the situation of \autoref{thm:rays}, every branch of $H$ on the ray
has an expansion in $\NN$ in the parameter $r$, and the coefficient of
$r^\beta(\log r)^j$ belongs to $\Sa_{n-j}$. For a difference of two
branches it belongs to $\pi\Sa_{n-1-j}$.
\end{corollary}

\begin{proof}
By \autoref{thm:rays}, a branch belongs to $\I_n$, and a difference of two
branches to $2\pi\ii\,\I_{n-1}$. Apply \autoref{lem:growth}(1),(2) and
\autoref{prop:moving} with $q=n$ and $q=n-1$, and note that $2\ii$ is
algebraic.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:A} and~\ref{thm:B}}

\begin{proof}[Proof of $\V_n\subseteq2\pi\ii\,\I_{n-1}$, and of $\V_0=\{0\}$]
A branch of $G$ on the positive ray is $t^{-1}$ times a branch of $H$ on
the ray $s=1/r$, with $t=r$. The factor $t^{-1}$ is semialgebraic and adds
no variable. Apply \autoref{thm:rays}(2). For $n=0$ every term of
\eqref{eq:mom} is $f^mb$ with constants $f,b\in\Qbar$, so $G$ is a rational
function and has only one branch on the positive ray.
\end{proof}

Together with the previous subsection this proves \autoref{thm:A}.

\begin{proof}[Proof of \autoref{thm:B}]
Let $\Delta\in\V_n$ with $n\ge1$. By \autoref{thm:A},
$\Delta/(2\pi\ii)\in\I_{n-1}$. \autoref{lem:growth} gives the unique
expansion, and \autoref{prop:moving} gives
$c_{\beta,j}/(2\pi\ii)\in\Sa_{n-1-j}$. This is \eqref{eq:B}, since $\ii$ is
algebraic. For $n=0$ there is nothing to prove.

Let $L\in\Qbar(t)[\partial_t]$. The derivative of $t^\beta(\log t)^j$ is
$\beta\,t^{\beta-1}(\log t)^j+j\,t^{\beta-1}(\log t)^{j-1}$. So
differentiation shifts exponents, multiplies by rational numbers, and
moves coefficients to the same or a lower degree in $\log t$. A rational
function over $\Qbar$ has a Laurent expansion at zero with algebraic
coefficients and finite principal part. Hence each coefficient of
$L\Delta$ is a finite $\Qbar$-linear combination of coefficients
$c_{\beta',j'}$ with $j'\ge j$. The bound follows because the spaces
$\Sa_q$ are nested.

The converse was proved above. A non-zero finite sum belongs to $\V_n$ if
and only if $c_{\beta,j}/\pi\in\Sa_{n-1-j}$ for all its terms, that is, if
and only if $n-1-j\ge\ell(c_{\beta,j}/\pi)$ for all non-zero coefficients.
This is \eqref{eq:minjump}.
\end{proof}

\section{Mellin transforms and exact dimensions}
\label{sec:formulas}

This section proves \autoref{thm:C} and the exact counts of
Corollaries~\ref{cor:recip} and~\ref{cor:binom}. The idea of the proof of
\autoref{thm:C} is that the density of the measure near $0$ is the
difference of the two boundary values of $H$ on the real axis, hence a
difference of two branches of $H$ on the ray $s=r$, hence a parameter
integral in $n-1$ variables. A pole of order $h$ of the Mellin transform
at $w_0$ comes from a term $r^{-w_0-1}(\log r)^{h-1}$ of the density, whose
coefficient needs $n-h$ variables by \autoref{prop:moving}. The exact
counts then reduce to the levels of numbers, which I treat first.

\subsection{The levels of powers of \texorpdfstring{$\pi$}{pi}}
\label{sec:levels}

\begin{proposition}
\label{prop:pilevel}
\begin{enumerate}
\item $\ell(A)=0$ exactly when $A$ is algebraic, and
$\ell(AA')\le\ell(A)+\ell(A')$.
\item $\ell(\pi^j)\le j$ for $j\ge0$, and $\ell(\pi)=\ell(\log 2)=1$.
\item $\Sa_q\cap\pi^{q+1}\Per=\{0\}$ for all $q\ge0$, and $\ell(\pi^j)=j$
for all $j\ge0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) holds because $\Sa_0=\Qbar$ and $\Sa_a\Sa_b\subseteq\Sa_{a+b}$. For (2)
use $\pi=\int_0^14(1+x^2)^{-1}\,\dd x$ and $\log2=\int_0^1(1+x)^{-1}\,\dd x$,
and the transcendence of $\pi$ and $\log 2$. For (3) let
$b=\pi^{q+1}p\in\Sa_q$ with $p\in\Per$. Then
$b^2\in\Sa_{2q}\subseteq\RR_{2q+1}$ by \eqref{eq:RS}, and
$b^2=\pi^{2q+2}p^2$, so $b^2=0$ by \eqref{eq:level} for $2q+1$. In
particular $\pi^{j}\notin\Sa_{j-1}$ for $j\ge1$, and $\ell(\pi^j)=j$ by (2).
\end{proof}

The squaring in the proof of (3) is needed because $\Sa_q$ is only known
to lie in $\RR_{q+1}$. Equation \eqref{eq:exactrecip} follows from
\autoref{cor:recip} and \autoref{prop:pilevel}(3).

Let $j\ge1$. A bounded semialgebraic set in $\R^{j+1}$ can have volume $\pi^j$, namely
the set under the graph of $\prod_{i\le j}4(1+x_i^2)^{-1}$ on $[0,1]^j$,
while the volume of a bounded semialgebraic set in $\R^j$ lies in
$\Sa_{j-1}$. So the degree of $\pi^j$ in the sense of \citet{Wan2011} is
$j+1$, in agreement with \citet[Theorem~1.2(1)]{Goel2026} and
\citet[Theorem~1.1]{Twinheterodox2026} (\autoref{sec:whycount}); the level
is one less because the integrand may vary.

\subsection{Proof of Theorem~\ref{thm:C}}

Let $\nu$ be a finite complex Borel measure on $[0,c]$ whose moments
$M_m$ have a presentation of dimension at most $n$. For $|s|>c$,
\[
      H(s)=\sum_{m\ge0}M_ms^{-m-1}=\int_{[0,c]}\frac{\dd\nu(u)}{s-u}.
\]
The right side is holomorphic on $\C\setminus[0,c]$. Let $E$ be the finite
set of \autoref{prop:continuation} and choose $\epsilon\in(0,c]$ with
$(0,\epsilon)\cap E=\varnothing$.

\begin{lemma}
\label{lem:stieltjes}
There are functions $H^+$ and $H^-$, holomorphic on a neighbourhood of
$(0,\epsilon)$, which agree with $H$ above and below the real axis
respectively. On $(0,\epsilon)$ the measure $\nu$ has the real analytic
density
\[
               -\frac{1}{2\pi\ii}\bigl(H^+(x)-H^-(x)\bigr).
\]
\end{lemma}

\begin{proof}
Let $x_0\in(0,\epsilon)$ and let $B$ be an open disc about $x_0$ which does
not meet $E$. Take a point $s_2$ in the upper half of $B$. The germ of $H$
at $s_2$ is a continuation of the germ at infinity along a path in
$\C\setminus E$, because the set $\C\setminus([0,c]\cup E)$ is connected.
By \autoref{prop:continuation} it continues along every path in $B$.
Since $B$ is simply connected, this defines a holomorphic function $H^+$ on
$B$, which agrees with $H$ on the upper half of $B$. Different discs give
the same function on overlaps. Define $H^-$ in the same way from the lower
half.

Let $\varphi$ be continuous with compact support in $B\cap\R$. For $y>0$,
\[
 \int\varphi(x)\bigl(H(x+\ii y)-H(x-\ii y)\bigr)\,\dd x
 =-2\ii\int\Bigl(\int\frac{y\,\varphi(x)\,\dd x}{(x-u)^2+y^2}\Bigr)\dd\nu(u).
\]
As $y\to0$ the inner integral is bounded by $\pi\sup|\varphi|$ and tends to
$\pi\varphi(u)$ for every $u$. By dominated convergence the right side
tends to $-2\pi\ii\int\varphi\,\dd\nu$. The left side tends to
$\int\varphi\,(H^+-H^-)\,\dd x$, by uniform convergence on the support of
$\varphi$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:C}]
The functions $H^\pm$, restricted to $(0,\epsilon)$, are two branches of
$H$ on the ray $s(r)=r$ in the sense of \autoref{sec:raystatement}. By
\autoref{thm:rays}(2) and \autoref{lem:stieltjes},
\[
     \nu|_{(0,\epsilon')}=P(r)\,\dd r,\qquad P\in\I_{n-1},
\]
for some $\epsilon'\in(0,\epsilon)$, which I take rational and inside the
interval of convergence of the expansion $\sum p_{\beta,j}r^\beta(\log r)^j$
of $P$ (\autoref{lem:growth}). A possible atom of $\nu$ at $0$ plays no
role: it contributes a single-valued term $\nu(\{0\})/s$ to $H$, which
cancels in $H^+-H^-$, and nothing to $\Mel_\nu$, which integrates over
$(0,c]$. Since $\nu$ is a finite measure, $P$ is absolutely integrable on
$(0,\epsilon')$. So every exponent which occurs satisfies $\beta>-1$.
If $P=0$ there is nothing to show. Otherwise let $\beta$ be the least exponent with a non-zero coefficient and
$J'$ the largest $j$ with $p_{\beta,j}\ne0$. As $r\to0^+$ the leading term
$p_{\beta,J'}r^\beta(\log r)^{J'}$ dominates all the others, so
$|P(r)|\ge\frac12|p_{\beta,J'}|\,r^\beta|\log r|^{J'}$ near $0$, and this is
not integrable near $0$ if $\beta\le-1$. Now
\[
   \Mel_\nu(w)=\int_0^{\epsilon'}r^wP(r)\,\dd r+\int_{[\epsilon',c]}u^w\,\dd\nu(u),
\]
and the second term is an entire function of $w$. Fix a real number $b$.
Subtract from $P$ the finitely many terms with $\beta\le b$. The remainder
is $O(r^{b+\eta})$ with $\eta>0$ and contributes a function holomorphic in
$\Re w>-b-1-\eta$. A term $p_{\beta,j}r^\beta(\log r)^j$ contributes
\[
      p_{\beta,j}\,\partial_w^j\,\frac{\epsilon'^{\,w+\beta+1}}{w+\beta+1}
      =\frac{(-1)^jj!\,p_{\beta,j}}{(w+\beta+1)^{j+1}}+(\text{entire}).
\]
Since $b$ is arbitrary, $\Mel_\nu$ is meromorphic on $\C$. Its poles are
among the points $w_0=-\beta-1<0$, which are rational with denominator
dividing the integer $e$ of the expansion, and
\[
     [(w-w_0)^{-h}]\,\Mel_\nu=(-1)^{h-1}(h-1)!\;p_{\beta,h-1}
     \qquad(w_0=-\beta-1,\ h\ge1).
\]
By \autoref{prop:moving} this number belongs to
$\Sa_{(n-1)-(h-1)}=\Sa_{n-h}$. At points $w_0$ which are not of this form
all these coefficients vanish.
\end{proof}

\autoref{thm:C} compares two representations of one sequence. The measure
$\nu$ is arbitrary, and the presentation may involve complex observables,
whose value distribution is a measure in the plane. The two are related
only through the analytic function $H$. The theorem says that the
principal parts of $\Mel_\nu$ are invariants of the sequence which every
presentation has to pay for.

\subsection{Proof of Corollary~\ref{cor:recip}}

For $a>0$ and an integer $d\ge1$ let $\nu_{a,d}$ be the image of the
measure $\prod_{i\le d}x_i^{a-1}\,\dd x$ on $[0,1]^d$ under the map
$x\mapsto x_1\cdots x_d$. It is a finite positive measure on $[0,1]$ with
\begin{equation}
   \int u^w\,\dd\nu_{a,d}(u)=\Bigl(\int_0^1x^{w+a-1}\,\dd x\Bigr)^d
        =\frac{1}{(w+a)^d},\qquad \Re w>-a .
\label{eq:lerch}
\end{equation}
Let $M$ be the sequence in \eqref{eq:recip}. By \eqref{eq:lerch} at $w=m$
it is the moment sequence of $\nu=\sum A_{a,d}\,\nu_{a,d}$, and
$\Mel_\nu(w)=\sum A_{a,d}(w+a)^{-d}$. The pairs are distinct, so the
coefficient of $(w+a)^{-d}$ in the Laurent expansion at $-a$ is $A_{a,d}$.

Suppose that $M$ has a presentation of dimension $n$. By \autoref{thm:C},
$A_{a,d}\in\Sa_{n-d}$, so $n\ge d+\ell(A_{a,d})$ for every pair. If some
level is infinite there is no presentation.

Conversely suppose that all levels are finite. For rational $a$ the
density $\prod x_i^{a-1}$ is semialgebraic, and \eqref{eq:lerch} at $w=m$ is a
presentation of $(m+a)^{-d}$ of dimension $d$ with observable
$x_1\cdots x_d$. Multiply the density by a semialgebraic function of
$\ell(A_{a,d})$ further variables with integral $A_{a,d}$, and add. This
gives a presentation of dimension $\max(d+\ell(A_{a,d}))$. \qed

\medskip
The lower bound did not use the rationality of $a$. For real irrational
$a>0$ and $A\ne0$, \autoref{thm:C} shows that $A/(m+a)^d$ has no
presentation, because the pole of $\Mel_\nu$ at $-a$ is not rational.

\subsection{Proof of Corollary~\ref{cor:binom}}

Let $B_m=\binom{2m}{m}$ and $C_m=B_m/(m+1)$. For $m\ge0$,
\[
 \pi B_m=\int_0^4\frac{x^m\,\dd x}{\sqrt{x(4-x)}},\qquad
 2\pi C_m=\int_0^4x^m\sqrt{\frac{4-x}{x}}\,\dd x .
\]
The first formula follows from $x=4\sin^2\theta$ and the Wallis integrals.
The second integral is four times the first minus the first with $m+1$ in
place of $m$, and $4B_m-B_{m+1}=2C_m$. Let $\rho$ denote either of the two
densities on $(0,4)$, and $\lambda$ the constant $\pi$ or $2\pi$, so that
$\int x^m\rho\,\dd x=\lambda X_m$. By the beta integral,
\[
 \int_0^4x^w\rho(x)\,\dd x=
   4^{w}\,\frac{\Gamma(w+\frac12)\Gamma(\frac12)}{\Gamma(w+1)}
 \quad\text{or}\quad
   4^{w+1}\,\frac{\Gamma(w+\frac12)\Gamma(\frac32)}{\Gamma(w+2)} .
\]
In both cases there is a simple pole at $w=-\frac12$. Its residue $c_\rho$
is $\frac12$ and $2$ respectively.

Let $\nu_k$ be the image of the product measure $\prod_{i\le k}\rho(x_i)\,\dd x$
on $(0,4)^k$ under $x\mapsto x_1\cdots x_k$. It is a finite measure on
$[0,4^k]$, its moments are $\lambda^kX_m^k$, and its Mellin transform is
the $k$-th power of the function above. So $\Mel_{\nu_k}$ has a pole of
order $k$ at $-\frac12$ with leading coefficient $c_\rho^k$.

Suppose that $\pi^rX_m^k$ has a presentation of dimension $n$. It is the
moment sequence of $\nu=\pi^r\lambda^{-k}\nu_k$. By \autoref{thm:C} the
leading coefficient of $\Mel_\nu$ at $-\frac12$ satisfies
\[
      \pi^r\lambda^{-k}c_\rho^k\ \in\ \Sa_{n-k}.
\]
This number is a non-zero rational multiple of $\pi^{r-k}$, so
$\pi^{r-k}\in\Sa_{n-k}$. If $r<k$, this puts $\pi^{-(k-r)}$ in $\Per$.
Multiplying by $\pi^{k-r-1}\in\Per$ gives $1/\pi\in\Per$, which contradicts
\eqref{eq:invpi}. This proves (1). If $r\ge k$, it gives
$n\ge k+\ell(\pi^{r-k})=r$, by \autoref{prop:pilevel}(3).

For the upper bound in (2), rescale $(0,4)^k$ to the unit cube. The density
$\prod\rho(x_i)$ and the observable $x_1\cdots x_k$ are semialgebraic,
and they give a presentation of $\lambda^kX_m^k$ of dimension $k$.
Since $\lambda^k\pi^{-k}$ is rational, the same holds for $\pi^kX_m^k$.
Multiply the density by the function $\prod_i4(1+y_i^2)^{-1}$ of $r-k$
further variables, whose integral over $[0,1]^{r-k}$ is $\pi^{r-k}$. \qed

\section{Levels and the Hodge degree}
\label{sec:hodge}

The exact counts of \autoref{sec:formulas} reduce the number of variables
of a sequence to the levels of numbers. This section gives a general lower
bound for the level, the Hodge degree of \autoref{sec:profiles}, and
computes the levels of all products of powers of $\pi$, logarithms and
multiple zeta values. The bound comes from (H3) by the same squaring trick
as in \autoref{prop:pilevel}.

\begin{proposition}
\label{prop:hodgelevel}
Let $A\ne0$ be a period with a Hodge profile. Then
\[
       A\notin\RR_{q}\quad\text{for } q<\hdeg(A),
       \qquad\text{and}\qquad
       \ell(A)\ge\hdeg(A).
\]
\end{proposition}

\begin{proof}
The first statement is (H3). For the second, let $A\in\Sa_q$. Then
$A^2\in\Sa_{2q}\subseteq\RR_{2q+1}$ by \eqref{eq:RS}, and $A^2$ is exhibited
by $P^2$ by (H2). By (H3), $2\hdeg(A)\le 2q+1$, so $\hdeg(A)\le q$.
\end{proof}

For the examples three kinds of profile are needed.
\begin{enumerate}
\item A non-zero algebraic number $a$ is exhibited by the constant $a$, and
$\pi$ is exhibited by $\pi t$, through the Tate object.
\item For algebraic $z\ne0,1$, the principal value $\log z$ is exhibited
by $t\log z$, through the Kummer motive of $z$ (\autoref{ex:profiles}(2)).
The system is the relative cohomology $H^1(\mathbb G_m,\{1,z\})$, an
extension $0\to\Q(0)\to H^1(\mathbb G_m,\{1,z\})\to\Q(-1)\to0$; the rows
of $c^{-1}$ in \autoref{ex:profiles}(2) are indexed by the path from $1$ to
$z$ and the circle about $0$, and its columns by the de Rham classes coming
from $\Q(0)$ and $\dd x/x$.
\item Call $u=(n_1,\ldots,n_r)$ \emph{admissible} if $r\ge1$, $n_i\ge1$ and
$n_1\ge2$. Its weight is $\mathrm{wt}(u)=n_1+\cdots+n_r$, and
\[
 \zeta(u)=\sum_{m_1>\cdots>m_r\ge1}m_1^{-n_1}\cdots m_r^{-n_r}.
\]
Then $\zeta(u)$ is exhibited by $\zeta(u)\,t^{\mathrm{wt}(u)}$.
\end{enumerate}
For (3), take the period matrix of the unipotent fundamental groupoid of
$\mathbb P^1\setminus\{0,1,\infty\}$ between the tangential base points
$\vec{1}_0$ and $-\vec{1}_1$, truncated at words of length
$w=\mathrm{wt}(u)$. Index its rows and columns by words, with the Tate
period $(2\pi\ii)^{|v|}$ in the diagonal entry of the word $v$. The library
shows that this system is of geometric origin, as the realisation of an
effective mixed Tate motive over $\Qbar$ in a category of geometric motives
which it builds from finite cell complexes of smooth schemes
(\autoref{app:inputs}). Here $(\mu(t)c^{-1})^{-1}=\operatorname{diag}(t^{|v|})\,c$,
so the evaluation scales the row of $c$ belonging to a word $v$ by
$t^{|v|}$. The coefficient of the Drinfeld associator at the word coding
$u$, which is $(-1)^r\zeta(u)$ \citep{OAIZeta}, is a rational combination
of the entries of the row of that word, which has length $w$. (The library
sums over increasing indices, so the index used there is
$(n_r,\ldots,n_1)$.)

\begin{corollary}[levels of zeta values]
\label{cor:zetalevel}
\begin{enumerate}
\item $\ell(\pi^j)=j$ for $j\ge0$, and $\ell(\log z)=1$ for real algebraic
$z>0$ with $z\ne1$.
\item $\ell(\zeta(u))=\mathrm{wt}(u)$ for every admissible $u$. In
particular $\ell(\zeta(3))=3$, and $\zeta(3)\notin\RR_2$.
\item For $j\ge0$, real algebraic $\alpha_1,\ldots,\alpha_s>0$ different
from $1$, and admissible $u_1,\ldots,u_k$,
\[
   \ell\bigl(\pi^j\log\alpha_1\cdots\log\alpha_s\,
        \zeta(u_1)\cdots\zeta(u_k)\bigr)
        =j+s+\mathrm{wt}(u_1)+\cdots+\mathrm{wt}(u_k).
\]
In particular $\zeta(3)^k\notin\RR_{3k-1}$ and
$\zeta(3)^k\notin\Sa_{3k-1}$ for $k\ge1$.
\end{enumerate}
\end{corollary}

\begin{proof}
The lower bounds come from \autoref{prop:hodgelevel}, (H2) and the
profiles above. Multiple zeta values are positive and
$\log\alpha_i\ne0$, so the products are non-zero. For the upper bounds use
$\Sa_a\Sa_b\subseteq\Sa_{a+b}$, $\pi=\int_0^14(1+x^2)^{-1}\,\dd x$,
$\log z=\int_0^1(z-1)(1+(z-1)x)^{-1}\,\dd x$, and Kontsevich's iterated
integral
\[
  \zeta(u)=\int_{0<x_1<\cdots<x_w<1}\omega_1(x_1)\cdots\omega_w(x_w),
\]
where $w=\mathrm{wt}(u)$ and $\omega_1\cdots\omega_w$ is the word
$\alpha\beta^{n_r-1}\cdots\alpha\beta^{n_1-1}$ in $\alpha=\dd x/(1-x)$ and
$\beta=\dd x/x$. Its integrand is a positive rational function on a simplex
in $w$ variables, so $\zeta(u)\in\RR_w\subseteq\Sa_w$. The statements
$\zeta(3)\notin\RR_2$ and $\zeta(3)^k\notin\RR_{3k-1}$ are the first part of
\autoref{prop:hodgelevel}.
\end{proof}

Part (1) recovers the exact levels in \autoref{prop:pilevel}, by a
different route. With \autoref{cor:recip} it gives exact counts for
sequences with zeta values in the coefficients: for integers $d\ge1$,
$j,k\ge0$ and rational $a>0$,
\begin{equation}
   \mdim\Bigl(\frac{\pi^j\zeta(3)^k}{(m+a)^d}\Bigr)=d+j+3k .
\label{eq:exactzeta}
\end{equation}
For example, $1/(m+1)^2$ needs two variables, $\pi/(m+1)^2$ three, and
$\zeta(3)/(m+1)^2$ five.

In these examples the Hodge degree is half of a gap of motivic weights:
$2\pi\ii$ is a period of $\Q(-1)$, of weight $2$, and $\log z$ and $\zeta(u)$
are periods framed by graded pieces $\Q(0)$ and $\Q(-w)$, of weights $0$ and
$2w$, with $w=1$ and $w=\mathrm{wt}(u)$. \autoref{cor:zetalevel} shows that
the bound of \autoref{prop:hodgelevel} is attained for all products of
powers of $\pi$, logarithms of positive real algebraic numbers and multiple
zeta values.

\begin{remark}
\label{rem:elliptic}
Outside the mixed Tate case the bound of \autoref{prop:hodgelevel} can
be strict. Let
\[
 I_1=\int_0^1\frac{\dd x}{\sqrt{1-x^4}},\qquad
 I_2=\int_0^1\frac{x^2\,\dd x}{\sqrt{1-x^4}} .
\]
Both lie in $\Sa_1$. On the curve $y^2=1-x^4$, of genus one, the
differential $\dd x/y$ is of the first kind, and $x^2\dd x/y$ is of the
second kind: it has double poles without residue at the two points at
infinity. The lift of $[-1,1]$ to the sheet $y>0$, followed by the lift of
$[1,-1]$ to the sheet $y<0$, is a closed cycle, since $y=0$ at $\pm1$; the
integrands are even in $x$, so the integrals of $\dd x/y$ and $x^2\dd x/y$
over this cycle are $4I_1$ and $4I_2$. So $4I_1$ and $4I_2$ are non-zero
periods of differentials of the first and of the second kind on an
elliptic curve over $\Q$, and such periods are transcendental by
\citet[Satz~I$'$]{Schneider1937}; see also \citet[Corollary~13.13]{HuberWustholz2022}, where this is a
special case of the analytic subgroup theorem. So $\ell(I_1)=\ell(I_2)=1$. The beta
integral gives $I_1=\frac14B(\frac14,\frac12)$,
$I_2=\frac14B(\frac34,\frac12)$ and
\[
  I_1I_2=\frac\pi4 .
\]
Every non-zero period has a Hodge profile \citep{OAIrepo}. By (H2) the
product of the profiles of $I_1$ and $I_2$ exhibits $\pi/4$, so by (H1) it
equals $\frac\pi4t$. A product of two polynomials which is a monomial is a
product of two monomials. So both profiles are monomials, their degrees
add up to one, and one of $I_1$, $I_2$ has Hodge degree $0$ although it is
transcendental. The example also shows that the level is not additive:
$\ell(I_1I_2)=1<\ell(I_1)+\ell(I_2)$.
\end{remark}

\part{The geometry of a presentation}
\label{part:two}

\section{From a presentation to a relative residue}
\label{sec:geometry}

This part proves \autoref{thm:rays}, and with it the inclusion
$\V_n\subseteq2\pi\ii\,\I_{n-1}$ of \autoref{thm:A}. In this section the
generating function is written, piece by piece, as an integral
$\int_{\sigma}\omega/(s-U)$ of an algebraic form over a cube in a smooth
affine variety $Y$, where $U$ is an algebraic extension of the observable.
Away from finitely many values of $s$ the triple formed by $Y$, the
boundary divisor $D$ of the cube and the fibre $\{U=s\}$ is locally
trivial. Continuation in $s$ is then transport of a relative homology
class, and two continuations differ by a tube over a relative cycle in the
fibre, whose integral is $2\pi\ii$ times the integral of a residue form.
\autoref{sec:transport} turns these fibre integrals into parameter
integrals. In outline:
\begin{enumerate}
\item rectilinearisation (\autoref{thm:rect}) cuts the presentation into
pieces $\int_{[0,1]^p}b/(s-u)$ with $u$, $b$ analytic near the closed cube;
\item each piece is lifted to data $(Y,D,U,\omega)$ over $\Qbar$: a smooth
affine variety \'etale over $\mathbb A^p$, the faces of the cube, the
observable and the density (\autoref{lem:lift});
\item a simple normal crossings compactification and vector fields tangent
to the boundary give transport of the triples $(Y,D,F_s)$ over
$\C\setminus E_0$ (\autoref{sec:trivial});
\item continuation of $H$ is transport in the local system $\Lambda_s$,
and the relative Leray residue writes the difference of two continuations
as $2\pi\ii$ times a fibre integral (\autoref{prop:continuation},
\eqref{eq:difference});
\item along a ray, Hardt's semialgebraic triviality and a triangulation
turn each fibre integral into a single semialgebraic kernel
(\autoref{lem:transport}).
\end{enumerate}

Fix a presentation \eqref{eq:mom} of dimension at most $n$ and write, as
in \autoref{sec:raystatement},
\[
                 H(s)=s^{-1}G(1/s)=\sum_{m\ge0}M_ms^{-m-1}.
\]

\subsection{A cube with analytic data}

On each summand of \eqref{eq:mom} apply \autoref{thm:rect}, with
$\kk=\Ralg$, to the real and imaginary parts of $f_\nu$ and $b_\nu$ on the
open cube. Absorb the absolute value of the Jacobian determinant of each
chart into the density, and discard the charts on which the density
vanishes. On each remaining chart a non-zero component of the density is a
monomial times a unit. Its exponents are greater than $-1$ by
integrability at $m=0$, so they are non-negative. Suppose that a component
of the observable had a negative exponent in the coordinate $y_i$. For
large $m$ the product of the $m$-th power of its absolute value with the
absolute value of a non-zero density component would have exponent at most
$-1$ in $y_i$. Since $|f|^m|b|$ is at least this product, and the other
coordinates can be kept in a compact box inside the open cube, this
contradicts absolute convergence. So all components extend analytically to
a neighbourhood of the closed cube. In particular the observables are
bounded on the charts, and $G$ converges near zero.

Consequently $H$ is, near infinity, a finite sum of functions
\begin{equation}
               H_0(s)=\int_{[0,1]^p}\frac{b(x)}{s-u(x)}\,\dd x ,
                  \qquad p\le n,
\label{eq:chart}
\end{equation}
where $u$ and $b$ are complex functions, analytic on a neighbourhood of
$[0,1]^p$ and semialgebraic on $[0,1]^p$. I call them \emph{pieces}. If $u$
is constant, its value $c$ is algebraic and $H_0(s)=(s-c)^{-1}\int b$ is a
rational function with $\int b\in\Sa_p$. This includes all pieces with
$p=0$. These are the \emph{constant pieces}. From now on $u$ is
non-constant and $p\ge1$.

\subsection{An algebraic lift}
\label{sec:lift}

\begin{lemma}[algebraic lift]
\label{lem:lift}
There are a smooth connected affine variety $Y$ of dimension $p$ over
$\Qbar$, an \'etale morphism $z:Y\to\mathbb A^p$ and regular functions
$U,B$ on $Y$, all defined over $\Qbar$, and a real analytic map
$\sigma:[0,1]^p\to Y(\C)$ with
\[
     z(\sigma(x))=x,\qquad U(\sigma(x))=u(x),\qquad B(\sigma(x))=b(x).
\]
\end{lemma}

\begin{proof}
Let $\Omega$ be a connected neighbourhood of the cube in $\R^p$ on which
the four real components of $u$ and $b$ are analytic. Each component
satisfies a non-zero polynomial equation over $\Ralg[x]$ on the open cube,
because its graph is semialgebraic. The equation holds on $\Omega$ by
analyticity. Adjoin the four components to $\Ralg[x]$ inside the ring of
analytic functions on $\Omega$. This gives a finitely generated domain
$A_0$ over $\Ralg$ of dimension $p$. Let $A_1$ be its normalisation in its
field of fractions. It is a finite $A_0$-module. Its elements are quotients
of analytic functions which are integral over the ring of analytic germs at
each point of $\Omega$. That ring is a regular local ring, hence integrally
closed. So the elements of $A_1$ are analytic functions on $\Omega$.

An element of the field of fractions of $A_1$ which is algebraic over
$\Ralg$ is a meromorphic function on the connected set $\Omega$ with
finitely many values. So it is a constant in $\Ralg$. Hence $\Ralg$ is
algebraically closed in the field of fractions, $A_1$ is geometrically
integral, and $\Spec(A_1\otimes_{\Ralg}\C)$ is an irreducible normal
variety.

Evaluation at a point $a\in[0,1]^p$ is a real point of
$\Spec(A_1\otimes_{\Ralg}\R)$. Taylor expansion at $a$ maps the completed
local ring at this point to $\R[[x-a]]$, and composed with the map induced by
$\Ralg[x]\subseteq A_1$ it gives the identity of $\R[[x-a]]$. So the Taylor map
is surjective. The completed local ring is a normal local domain of
dimension $p$, since normality is preserved by the separable base change
\citep[(6.14.2)]{EGAIV2}
and by completion for rings of finite type over a field, which are
excellent \citep[(7.8.3)(ii), (iii), (v)]{EGAIV2}, \citep[Theorem~32.2(i) and p.~260]{Matsumura1986}. The kernel of the
Taylor map is a prime ideal whose quotient has dimension $p$. It is
therefore zero. So the completions agree, and $x$ is \'etale at the
evaluation point.

The locus where $x$ is not \'etale is closed and defined over $\Ralg$. Let
$g_1,\ldots,g_l\in A_1$ generate its ideal. At a real \'etale point the
real numbers $g_j$ are not all zero, so $\sum g_j^2\ne0$ there. Inverting
$\sum g_j^2$ removes the locus where $x$ is not \'etale and keeps every
evaluation point. Let $Y$ be the spectrum of the resulting ring, tensored
with $\Qbar$. It is smooth, since it is \'etale over affine space, and it is
irreducible. Put $z=x$, and let $U$, $B$ be the combinations of the real
and imaginary components. The map $\sigma$ is evaluation.
\end{proof}

Put
\[
 D=\bigcup_{i=1}^p\{z_i=0\}\cup\{z_i=1\},\qquad
 \omega=B\,\dd z_1\wedge\cdots\wedge\dd z_p .
\]
Since $z$ is \'etale, each set $\{z_i=c\}$ is smooth. Its irreducible
components are its connected components, and components for different $i$
meet transversally. So $D$ is a divisor with simple normal crossings, in
the strict sense that its irreducible components are smooth. The form
$\omega$ is a regular form of top degree. The chain $\sigma([0,1]^p)$, with
the orientation of the cube, is a compact relative cycle of the pair
$(Y,D)$, and
\[
           H_0(s)=\int_{\sigma([0,1]^p)}\frac{\omega}{s-U}
           \qquad\text{for } s\notin u([0,1]^p).
\]

\subsection{Trivialisations which preserve the divisor}
\label{sec:trivial}

Embed $Y$ as a closed subvariety of $\mathbb A^N$ and close the graph of
$U$ in $\mathbb P^N\times\mathbb P^1$. Resolve the singularities of the
closure, by Hironaka's theorem, without changing the smooth open subset
$Y$. The complement of $Y$ is the support of the pull-back of the
hyperplane at infinity of $\mathbb P^N$, because the graph is closed in
$\mathbb A^N\times\mathbb P^1$. So it is a hypersurface. Consider the union
of this hypersurface and the closure of $D$. Every point of $Y$ is a simple
normal crossings point of this union. By
\citet[Theorem~1.4]{BierstoneEtAl2014}, with empty initial exceptional
divisor, there is a sequence of blowings-up which are isomorphisms over the
simple normal crossings locus and after which the total transform has
simple normal crossings. All of this can be done over $\Qbar$. The result
is a smooth projective variety $\bar Y\supseteq Y$, a morphism
$\bar U:\bar Y\to\mathbb P^1$ extending $U$, and a simple normal crossings
divisor $\bar D$ on $\bar Y$ which contains $\bar Y\setminus Y$ and the
closure of $D$ as unions of components.

Apply generic smoothness to $\bar U$ on $\bar Y$ and on every intersection
of components of $\bar D$. This gives a finite set $E_0\subset\mathbb P^1$,
defined over $\Qbar$, which contains $\infty$ and the images of the
intersections on which $\bar U$ is constant, such that for $s\notin E_0$
the fibre $\bar U^{-1}(s)$ is smooth and transverse to every intersection
of components of $\bar D$. For such $s$ the fibre
\[
                         F_s=\{U=s\}\subset Y
\]
is empty or smooth, and $F_s\cap D$ is a simple normal crossings divisor in
$F_s$. The points of $E_0$ other than $\infty$ are algebraic numbers.

Trivialisations by ambient diffeomorphisms are constructed as follows. Let
$\xi$ be a smooth vector field on $\mathbb P^1$ with compact support in
$\mathbb P^1\setminus E_0$. Near a point of
$\bar U^{-1}(\operatorname{supp}\xi)$ choose local coordinates in which the
components of $\bar D$ through the point are coordinate hyperplanes and in
which $\bar U$ is one of the remaining coordinates. This is possible
because $\bar U$ is a submersion on the intersection of these components.
Choose the chart so small that it meets only the components of $\bar D$
through its centre. The lift of $\xi$ which is constant in the other
coordinates is then tangent to every component of $\bar D$ which meets the
chart, and it depends linearly on $\xi$. Glue these local lifts by a
partition of unity and extend by zero; a combination of vector fields
tangent to a submanifold is tangent to it. The result is a
smooth vector field on the compact manifold $\bar Y$ which lifts $\xi$ and
is tangent to every component of $\bar D$. Its flow is complete, preserves
every component of $\bar D$, hence preserves $Y$ and $D$, and covers the
flow of $\xi$.

First, local translations. Let $\mathbb D\subset\mathbb D'$ be concentric
open discs centred at a point $s_1$, with the closure of $\mathbb D'$ in
$\C\setminus E_0$, and let $\chi$ be a smooth function with compact support
in $\C\setminus E_0$ which equals one on $\mathbb D'$. For a small complex
number $w$ let $\Psi_w$ be the time-one flow of the lift of the field
$w\chi$, and $\varphi_w$ the time-one flow of $w\chi$ itself. Then
$\Psi_w$ depends smoothly on $w$, its inverse is $\Psi_{-w}$ because the
lift is linear in the field, and, for $|w|$ smaller than the difference of
the radii, so that the flow line of $w\chi$ from a point of $\mathbb D$ is
a segment of length $|w|$ inside $\mathbb D'$,
\begin{equation}
     U\circ\Psi_w=\varphi_w\circ U,\qquad
     \varphi_w(s)=s+w\quad\text{for } s\in\mathbb D .
\label{eq:translation}
\end{equation}
So $\Psi_w$ maps $F_s$ onto $F_{s+w}$ for $s\in\mathbb D$. It preserves
every component of $D$. Through $\dd U$ the normal bundle of $F_s$ is
identified with the tangent space of $\C$ at $s$, and $\varphi_w$ is a
translation near $s$, so $\Psi_w$ preserves the complex orientation of the
normal bundle. In particular the triples $(Y,D,F_s)$ are locally trivial
over $\C\setminus E_0$.

Next, \emph{transport} along an arbitrary continuous path
$s:[0,1]\to\C\setminus E_0$; no smoothness of the path is needed. Its
image is compact, so it is covered by finitely many discs
$\mathbb D_1,\ldots,\mathbb D_l$ as above, with local translations
$\Psi^{(k)}_w$ defined for $|w|<w_k$. By uniform continuity there is a
subdivision $0=\tau_0<\tau_1<\cdots<\tau_N=1$ and indices $k(i)$ such that
$s([\tau_i,\tau_{i+1}])\subseteq\mathbb D_{k(i)}$ and
$|s(\tau)-s(\tau_i)|<w_{k(i)}$ for $\tau\in[\tau_i,\tau_{i+1}]$. Put
$\Psi_0=\mathrm{id}$ and, inductively,
\[
   \Psi_\tau=\Psi^{(k(i))}_{s(\tau)-s(\tau_i)}\circ\Psi_{\tau_i},
   \qquad \tau\in[\tau_i,\tau_{i+1}] .
\]
The two definitions agree at $\tau_i$, since $\Psi^{(k)}_0$ is the identity.
So $(\tau,y)\mapsto\Psi_\tau(y)$ and $(\tau,y)\mapsto\Psi_\tau^{-1}(y)$ are
continuous, each $\Psi_\tau$ is a diffeomorphism of $Y$ which preserves $D$
and its components and the orientation of the normal bundles of the
fibres, and $\Psi_\tau$ carries $F_{s(0)}$ onto $F_{s(\tau)}$, by
\eqref{eq:translation}. On homology, $\Psi_\tau$ induces the parallel
transport of the local systems defined by the local trivialisations, which
does not depend on the choices.

\subsection{Continuation and the relative tube}

For $s\notin E_0$ consider the group
\[
          \Lambda_s=H_p(Y\setminus F_s,D\setminus F_s;\Z).
\]
Homology is singular homology. The groups $\Lambda_s$ are finitely
generated, since they are homology groups of pairs of complex algebraic
varieties. By the preceding subsection they form a local system over
$\C\setminus E_0$. For $\kappa\in\Lambda_s$ put
\[
        \langle\kappa\rangle(s)=\int_\kappa\frac{\omega}{s-U}.
\]
The form is closed and holomorphic of top degree on $Y\setminus F_s$, so it
restricts to zero on each component of $D$. The pairing with relative
classes is defined in \autoref{app:chains}: it can be computed on any
piecewise smooth representative.

\begin{lemma}
\label{lem:pairing}
Let $\kappa_\tau$ be the transport of a class $\kappa\in\Lambda_{s_1}$
along a path $s_\tau$ in $\C\setminus E_0$. Then
$\tau\mapsto\langle\kappa_\tau\rangle(s_\tau)$ is the analytic continuation
of the germ $\langle\kappa\rangle$ at $s_1$ along the path.
\end{lemma}

\begin{proof}
It suffices to consider a short path in a small disc $\mathbb D$ about
$s_1$, as in \eqref{eq:translation}. A compact representative $c$ of
$\kappa$ avoids the fibres $F_s$ for $|s-s_1|<d$, for some $d>0$. So
$s\mapsto\int_c\omega/(s-U)$ is holomorphic on this disc. Let $|w|<d$ be
small, also as in \eqref{eq:translation}. Since $\varphi_{\tau w}$ is
bijective and, by \eqref{eq:translation}, maps $s_1+(1-\tau)w\in\mathbb D$
to $s_1+w$, a point $y$ with $U(\Psi_{\tau w}(y))=s_1+w$, $0\le\tau\le1$,
has $U(y)=s_1+(1-\tau)w$. So
the homotopy $\tau\mapsto\Psi_{\tau w}(c)$ stays off the fibre $F_{s_1+w}$,
and $c$ represents the transported class $[\Psi_w(c)]$ in
$\Lambda_{s_1+w}$. Integrals over homologous relative cycles agree by
Stokes' theorem.
\end{proof}

Let $E$ be the union of the sets $E_0\setminus\{\infty\}$ over the finitely
many non-constant pieces, together with the poles of the constant pieces
and the point $0$. It is a finite set of algebraic numbers.

\begin{proposition}[continuation]
\label{prop:continuation}
The series $G$ converges near zero. The germ of $H$ at infinity continues
analytically along every path in $\C\setminus E$ which starts at a point
$s_1$ with $|s_1|$ large. The continuation is the sum of the constant
pieces and of the functions $\langle\kappa_\tau\rangle(s_\tau)$, where for
each non-constant piece $\kappa_\tau$ is the transport of the class of
$\sigma([0,1]^p)$ in $\Lambda_{s_1}$. In the coordinate $t=1/s$, the
function $G$ continues along every path which avoids
$\{1/a:a\in E,\ a\neq0\}$ and $0$, and starts in the disc of convergence.
\end{proposition}

\begin{proof}
For $|s_1|>\sup|u|$ the chain $\sigma([0,1]^p)$ lies in $Y\setminus
F_{s_1}$ and $H_0=\langle[\sigma([0,1]^p)]\rangle$ near $s_1$. Apply
\autoref{lem:pairing}. The statement for $G$ follows from
$G(t)=t^{-1}H(1/t)$.
\end{proof}

A branch of $G$ on the positive ray was defined by continuation along a
path from $0$ to a point $t_1>0$, followed by the segment from $t_1$ towards
$0$, on which the sum $G$ continues. Such a path may pass through points
$1/a$, $a\in E$, at which that particular continuation is regular. First
choose $t_1'\in(0,t_1]$ such that $(0,t_1']$ contains none of these finitely
many points, and split the path into a compact part, the path to $t_1$
followed by the segment from $t_1$ to $t_1'$, and the final segment
$(0,t_1']$, which already avoids them. Cover the compact part by finitely
many discs on which the continuation is holomorphic. Inside these discs it
can be moved off the finite set, with fixed end points, without changing
the germ at $t_1'$. So every branch is obtained from a path which avoids
these points, and \autoref{prop:continuation} describes it. The same
argument applies to the branches of $H$ on a ray, with a final segment of
the ray of the form $s((0,r_1'])$.

Now take two paths in $\C\setminus E$ from $s_1$ to the same point $s$,
and let $\kappa,\kappa'\in\Lambda_s$ be the two transports of the class of
$\sigma([0,1]^p)$. Their images in $H_p(Y,D)$ coincide, because the
transports are diffeomorphisms of $(Y,D)$ isotopic to the identity.
Consider
\begin{equation}
 H_{p-1}(F_s,F_s\cap D)\xrightarrow{\ \delta_s\ }
 H_p(Y\setminus F_s,D\setminus F_s)\longrightarrow H_p(Y,D).
\label{eq:leray}
\end{equation}
Here $\delta_s$ is the tube map. It sends a relative cycle on the fibre to
the positively oriented circle bundle over it in a tubular neighbourhood.
The sequence \eqref{eq:leray} is exact, and for $\eta\in H_{p-1}(F_s,F_s\cap D)$
\begin{equation}
 \int_{\delta_s\eta}\frac{\omega}{s-U}
       =2\pi\ii\int_{\eta}\res_{F_s}\frac{\omega}{s-U}.
\label{eq:tube}
\end{equation}
This is the relative Leray residue sequence and residue formula
\citep[\S3.4, Remark~3.16, (3.10) and Appendix~B.2]{BerghoffPanzer2025}.
\autoref{app:tube} gives a direct verification in the present situation,
including the orientation. If $\omega=\dd U\wedge\alpha$ near $F_s$, the
residue is $-\alpha|_{F_s}$. It is a holomorphic form of top degree on
$F_s$, so it is closed and restricts to zero on every component of
$F_s\cap D$.

By exactness there is $\eta_s$ with $\kappa-\kappa'=\delta_s\eta_s$, and
then
\begin{equation}
 \langle\kappa\rangle(s)-\langle\kappa'\rangle(s)
       =2\pi\ii\int_{\eta_s}\res_{F_s}\frac{\omega}{s-U}.
\label{eq:difference}
\end{equation}
Choose $\eta_s$ at one point of a segment in $\C\setminus E_0$ and transport
it along the segment. The tube map is natural for diffeomorphisms of
triples which preserve the orientation of the normal bundle. So the
transported classes satisfy $\kappa-\kappa'=\delta_s\eta_s$ along the whole
segment, and \eqref{eq:difference} holds along the segment with a
transported family $\eta_s$. The injectivity of $\delta_s$ is not needed.

\section{One integrand for a whole ray}
\label{sec:transport}

Equation \eqref{eq:difference} is an integral on each fibre. For
transcendental $s$ the fibre is not defined over $\Qbar$. To count
variables in a coefficient one needs a single formula over $\Ralg$ in which
$s$ varies along a ray. The idea is to trivialise the family of pairs
semialgebraically along the ray, by Hardt's theorem, to represent the
class at one rational parameter by a finite simplicial cycle, and to push
this cycle along the ray by the trivialisation. The continuation paths,
which may be transcendental, enter only through the integer coefficients
of the simplicial cycle. The trivialisation is only continuous, so
\autoref{app:chains} shows that the integral of a form over the image of a
simplex is still an absolutely convergent integral of the pulled-back
density.

Throughout this section $s(r)$ is a ray \eqref{eq:raydef}.

\begin{lemma}[transport of a relative period]
\label{lem:transport}
Let $(X_r,B_r)$ be either the fibre pair or the complement pair,
\[
 (F_{s(r)},F_{s(r)}\cap D)
 \qquad\text{or}\qquad
 (Y\setminus F_{s(r)},D\setminus F_{s(r)}).
\]
Let $\eta_r\in H_q(X_r,B_r;\Z)$ be a transported family of classes, and
let $\rho_r$ be a closed smooth $q$-form on $X_r$ which restricts to zero
on each component of $B_r$. Assume that the coefficients of $\rho_r$ in the
coordinates $z$ are restrictions of functions of $r$ and of the point of
$Y$ whose real and imaginary parts are semialgebraic. Then
\[
                            r\longmapsto\int_{\eta_r}\rho_r
                                  \quad\text{belongs to }\I_q .
\]
\end{lemma}

\begin{proof}
\emph{One trivialisation.}
Identify $Y(\C)\subset\C^N$ with a real algebraic subset of $\R^{2N}$. The
family of pairs $(X_r,B_r)$, with the components of $B_r$, is a
semialgebraic family over $\Ralg$ with parameter $r$. By Hardt's theorem on
semialgebraic triviality over the real closed field $\Ralg$
\citep[Theorem~9.3.2]{BochnakCosteRoy1998} (over $\R$ see also
\citealp[Theorem~4.1]{Coste2002}; the version over $\Ralg$ also follows
from the one over $\R$ by the transfer argument at the end of this step),
there are an interval $(0,r_1)$ with $r_1$ rational, a rational point $r_*$
in it, and a continuous map $h:(0,r_1)\times X_{r_*}\to Y(\C)$, semialgebraic
over $\Ralg$ as a map of the whole family, whose restrictions
$h_r=h(r,\cdot)$ are homeomorphisms of pairs
$h_r:(X_{r_*},B_{r_*})\to(X_r,B_r)$ with $h_{r_*}$ the identity. The
trivialisation is compatible with the face loci: $h_r$ maps
$X_{r_*}\cap D_\iota$ onto $X_r\cap D_\iota$ for every irreducible component
$D_\iota$ of $D$, each of which lies in one of the sets $\{z_i=0\}$,
$\{z_i=1\}$. For a fixed, possibly transcendental, $r$ the map $h_r$ and
the pair $(X_r,B_r)$ are only semialgebraic over $\R$; the coefficient
field $\Ralg$ is used only for the whole family, and this is what the
kernel below inherits. A semialgebraic homeomorphism over $\Ralg$ remains
one over $\R$. Take $r_1\le r_0$. Let $\Psi_r$ be the transport of \autoref{sec:trivial} along
the ray from $r_*$ to $r$. Then $(r,x)\mapsto\Psi_r^{-1}(h_r(x))$ is a
homotopy of maps of the fixed pair $(X_{r_*},B_{r_*})$ into itself which
starts at the identity. Hence $h_r$ and $\Psi_r$ induce the same map on
homology, and $\eta_r=(h_r)_*\eta_{r_*}$.

The same holds for the triangulation below. To pass from $\R$ to $\Ralg$,
fix the finite combinatorics and the semialgebraic formula templates of a
real solution and replace its real coefficients by unknowns. The
assertions that the resulting maps are compatible homeomorphisms,
including continuity of the inverses, are first-order over $\Ralg$, and
they have a solution in $\R$. Since $\Ralg$ is an elementary substructure
of $\R$ \citep[Proposition~5.2.3]{BochnakCosteRoy1998}, they have a solution in
$\Ralg$, which is again a solution over $\R$.

\emph{One finite cycle.}
A singular relative cycle representing $\eta_{r_*}$ has compact support. So
it lies in the intersection $C$ of $X_{r_*}$ with a closed ball of rational
radius, where for the complement pair one also imposes
$|U-s(r_*)|\ge c_0$ with a small rational $c_0>0$. The pair
$(C,C\cap B_{r_*})$ is a compact semialgebraic pair over $\Ralg$ and the
cycle is a relative cycle of it. Triangulate this pair over $\Ralg$,
compatibly with the components of $B_{r_*}$
\citep[Theorem~9.2.1]{BochnakCosteRoy1998} (over $\R$ see also
\citealp[Theorem~3.12]{Coste2002}). Let $\theta:P\to C$ be the
triangulation, with $P$ a finite simplicial complex whose vertices have
coordinates in $\Ralg$. Simplicial and singular homology of a finite
simplicial pair agree. So there is an integral simplicial relative cycle
$\sum_\varsigma m_\varsigma\,\varsigma$ on $P$, a combination of oriented
$q$-simplices, whose image under $\theta$ represents $\eta_{r_*}$ in
$H_q(X_{r_*},B_{r_*})$. The integers $m_\varsigma$ are the only place where
the possibly transcendental continuation paths enter.

\emph{One integrand.}
Put $\Phi_r=h_r\circ\theta:P\to X_r$. On each oriented $q$-simplex
$\varsigma$ use affine coordinates. Let $k_\varsigma(r,x)$ be the
coefficient of $\Phi_r^*\rho_r$ with respect to these coordinates at the
interior points $x$ of $\varsigma$ near which $\Phi_r$ is continuously
differentiable in $x$, and zero elsewhere. This prescription is
first-order over $\Ralg$, so $k_\varsigma$ is semialgebraic over $\Ralg$ in
$(r,x)$. For each fixed $r$ the set where $\Phi_r$ fails to be
differentiable is semialgebraic over $\R$ of lower dimension. \autoref{app:chains} proves that
$k_\varsigma(r,\cdot)$ is absolutely integrable and that
\[
        \int_{\eta_r}\rho_r=\sum_\varsigma m_\varsigma\int_\varsigma k_\varsigma(r,x)\,\dd x
\]
for every $r\in(0,r_1)$, although the maps $h_r$ are only continuous. For
$q=0$ the right side is a finite sum of values. Map each simplex into
$[0,1]^q$ by an affine map over $\Ralg$, extend by zero and add. This gives
the required kernel \eqref{eq:parameter}.
\end{proof}

\begin{proof}[Proof of \autoref{thm:rays}]
A constant piece is a number in $\Sa_p$, $p\le n$, times a rational
function of $s$ over $\Qbar$. Its restriction to the ray is in $\I_p$, and
it has only one branch. Consider a non-constant piece. By the remark after
\autoref{prop:continuation} the paths may be assumed to avoid $E$ and to
end at a common point $s(r_2)$ with $r_2<r_0$.

(1) By \autoref{prop:continuation} the branch is
$\langle\kappa_r\rangle(s(r))$ for a transported family
$\kappa_r\in\Lambda_{s(r)}$. Apply \autoref{lem:transport} to the
complement pair with $q=p$ and $\rho_r=\omega/(s(r)-U)$. The coefficient
of this form, extended by zero to the points where $U=s(r)$, is a function
of $r$ and of the point of $Y$ as required in the lemma.

(2) In the \'etale coordinates put $v_i=\partial U/\partial z_i$. These
are regular functions. On the open set $\{\dd U\ne0\}$ put
\[
 \alpha=\frac{B}{\sum_i|v_i|^2}
  \sum_i(-1)^{i-1}\,\overline{v_i}\;
    \dd z_1\wedge\cdots\wedge\widehat{\dd z_i}
                      \wedge\cdots\wedge\dd z_p .
\]
This is a smooth form with $\dd U\wedge\alpha=\omega$. Its coefficients
have semialgebraic real and imaginary parts. On a smooth fibre $F_s$ its
restriction agrees with the restriction of any local holomorphic solution
$\alpha'$ of $\dd U\wedge\alpha'=\omega$, since $\dd U\wedge(\alpha-\alpha')=0$
and $\dd U\ne0$. So $-\alpha|_{F_s}$ is the residue in
\eqref{eq:difference}, for every $s\notin E_0$. If the fibres $F_{s(r)}$
are empty (by local triviality they are empty for all $r$ or for none), then $\delta_s=0$ (\autoref{app:tube}), so $\kappa=\kappa'$ by
exactness of \eqref{eq:leray}, and the two branches agree; their difference
$0$ lies in $2\pi\ii\,\I_{p-1}$. Otherwise, by \eqref{eq:difference}
and the remark after it, the difference of the two branches is
$2\pi\ii\int_{\eta_r}(-\alpha)$ for a transported family
$\eta_r\in H_{p-1}(F_{s(r)},F_{s(r)}\cap D)$. Apply \autoref{lem:transport}
to the fibre pair with $q=p-1$ and $\rho_r=-\alpha|_{F_{s(r)}}$. The
coefficients of $\alpha$ are extended by zero to the set where $\dd U=0$,
which does not meet the fibres $F_{s(r)}$.

Finally add over the pieces.
\end{proof}

This completes the proof of \autoref{thm:rays}, and hence of
Theorems~\ref{thm:A} and~\ref{thm:B}, \autoref{cor:raycoeff} and
\autoref{thm:C}, apart from the facts on chains in \autoref{app:chains}.

\part{Monodromy and diagonals}
\label{part:three}

\section{The branch representation}
\label{sec:branch}

This section proves \autoref{thm:D}. The idea is the following. The
geometry of Part~II gives the monodromy an integral structure, which
produces an element $Z$ of $V$ that is fixed by the monodromy modulo the
radical of $V$, the intersection of its maximal invariant proper subspaces
(\autoref{lem:idempotent}). The radical is the solution
space of a differential operator $L$ with algebraic coefficients
(\autoref{lem:descent}), so $LZ$ is single valued, hence rational. Its
expansion at $0$ is $LG$, which has algebraic coefficients, plus a
combination of branch differences, whose coefficients lie in $\pi\Per$ by
\autoref{thm:B}. An arithmetic lemma based on \eqref{eq:invpi} separates
the two, and shows that $LG$ is rational (\autoref{lem:kronecker}). Then
all branch differences lie in the radical.

In this section a presentation of dimension at most $n$ is fixed, with
generating function $G\ne0$. The notation is that of
\autoref{sec:branchrep}. I first show that $V$, $W$ and the image of
$\Gamma$ in the group of linear automorphisms of $V$ do not depend on
$\Sigma$ and $t_0$. Let $(\Sigma',t_0')$ be a second admissible choice.
First move both base points to a common one. Choose $t_0''>0$ with
$t_0''\le\min(t_0,t_0')$ and $(0,t_0'']\cap(\Sigma\cup\Sigma')=\varnothing$,
which is possible because $\Sigma\cup\Sigma'$ is finite. The segment
$[t_0'',t_0]$ lies in the disc of convergence and avoids $\Sigma$, and
continuation along it is a bijection of germs which carries the spaces
and the actions for $(\Sigma,t_0)$ to those for $(\Sigma,t_0'')$; similarly
for $\Sigma'$. So I may assume $t_0=t_0'$, and that $t_0$ is admissible for
$\Sigma\cup\Sigma'$ as well. A loop in $\C\setminus(\Sigma\cup\Sigma')$ is a
loop in $\C\setminus\Sigma$. Conversely, every loop in $\C\setminus\Sigma$
based at $t_0$ is homotopic in $\C\setminus\Sigma$, with fixed end points,
to a loop which avoids the finite set $\Sigma'$. All elements of $V$, and
more generally all continuations of $G$, continue along every path in
$\C\setminus\Sigma$; by the monodromy theorem, homotopic loops act in the
same way on all of them. So $\Sigma$ and $\Sigma\cup\Sigma'$ give the same
germs $G_\gamma$, the same spaces $V$ and $W$ and the same image of the
fundamental group, and by symmetry so do $\Sigma'$ and $\Sigma\cup\Sigma'$.

Therefore I may take
\[
        \Sigma=\{0,\infty\}\cup\{1/a:\ a\in E,\ a\ne0\}
\]
with $E$ as in \autoref{prop:continuation}, and a base point $t_0>0$ so
small that $s_0=1/t_0$ exceeds $\sup|u|$ for every piece \eqref{eq:chart}.
For $\gamma\in\Gamma$ and $v\in V$ write $\gamma v$ for the continuation of
$v$ along $\gamma$. Loops are composed so that $(\gamma\delta)v=\gamma(\delta
v)$. Since $\gamma(G_\delta-G)=(G_{\gamma\delta}-G)-(G_\gamma-G)$, the space
$W$ is invariant. The \emph{radical} $\rad V$ is the intersection of the
maximal invariant proper subspaces of $V$.

Only Sections~\ref{sec:descent} and~\ref{sec:proofD} use that the moments
are algebraic; \autoref{sec:Dprime} replaces this by \eqref{eq:Kpi}.

\subsection{An integral structure}

\begin{lemma}
\label{lem:lattice}
There are a finitely generated abelian group $\Lambda$ with an action of
$\Gamma$, an invariant homomorphism $\varepsilon:\Lambda\to\Z$, an element
$\lambda_0$ with $\varepsilon(\lambda_0)=1$, and a homomorphism $\Pi$ from
$\Lambda$ to the germs of holomorphic functions at $t_0$, such that
\[
     \Pi(\lambda_0)=G,\qquad \Pi(\gamma\lambda)=\gamma\,\Pi(\lambda)
     \quad(\gamma\in\Gamma,\ \lambda\in\Lambda).
\]
In particular $G_\gamma=\Pi(\gamma\lambda_0)$, and $V$ has finite dimension.
\end{lemma}

\begin{proof}
Let $\Lambda=\Z\oplus\bigoplus_i\Lambda^{(i)}_{s_0}$, where $i$ runs over
the non-constant pieces and $\Lambda^{(i)}_{s_0}$ is the group of
\autoref{sec:geometry} for the $i$-th piece. The group $\Gamma$ acts on the
second summand by transport along the loops $1/\gamma$, which avoid $E$,
and trivially on $\Z$. Let $\varepsilon$ be the first projection, and let
$\lambda_0$ have first coordinate $1$ and $i$-th coordinate the class of
$\sigma_i([0,1]^{p_i})$. Let $\Pi$ send $1\in\Z$ to $t^{-1}$ times the sum
of the constant pieces at $s=1/t$, a rational function, and
$\kappa\in\Lambda^{(i)}_{s_0}$ to the germ of $t^{-1}\langle\kappa\rangle(1/t)$.
The assertions follow from \autoref{lem:pairing} and
\autoref{prop:continuation}, since $G(t)=t^{-1}H(1/t)$. The groups
$\Lambda^{(i)}_{s_0}$ are finitely generated, so $V=\Pi(\C\Gamma\lambda_0)$
has finite dimension.
\end{proof}

\begin{lemma}
\label{lem:idempotent}
There is an element $a=\sum_g a_g\,g$ of the rational group algebra
$\Q\Gamma$ with $\sum_ga_g=1$ such that the element
\[
            Z=\sum_g a_g\,G_g\ \in V
\]
satisfies $\gamma Z-Z\in\rad V$ for every $\gamma\in\Gamma$.
\end{lemma}

\begin{proof}
Let $N=\Q\Gamma\lambda_0\subseteq\Lambda\otimes\Q$, a finite-dimensional
rational vector space, and let $A$ be the image of $\Q\Gamma$ in
$\End_\Q(N)$. If $x=\sum x_gg$ acts as zero on $N$, then
$0=\varepsilon(x\lambda_0)=\sum x_g$. So the augmentation
$x\mapsto\sum x_g$ factors through an algebra homomorphism
$\varepsilon:A\to\Q$. The map $\Pi$ extends to a surjection of
$\C\Gamma$-modules $N\otimes\C\to V$. So $V$ and its subquotients are
modules over $A_\C=A\otimes\C$.

Let $\mathfrak J$ be the radical of the finite-dimensional $\Q$-algebra $A$.
It is a nilpotent ideal and $A/\mathfrak J=B_1\times\cdots\times B_l$ with
simple algebras $B_i$. The homomorphism $\varepsilon$ vanishes on
$\mathfrak J$, and on all factors except one, say $B_1$, on which it is an
isomorphism $B_1\to\Q$. Let $e_1,\ldots,e_l$ be the central idempotents of
$A/\mathfrak J$ and choose $a\in\Q\Gamma$ whose image in $A/\mathfrak J$ is
$e_1$. Then $\sum a_g=\varepsilon(e_1)=1$.

Let $S$ be a simple $A_\C$-module. Then $(\mathfrak J\otimes\C)S$ is a
submodule and $\mathfrak J$ is nilpotent, so $(\mathfrak J\otimes\C)S=0$,
and $S$ is a module over $(A/\mathfrak J)\otimes\C$. Each $e_i$ acts on $S$
as $0$ or $1$ by Schur's lemma, and exactly one acts as $1$. If $e_1$ acts
as $1$, every $x\in A$ acts as $xe_1=\varepsilon(x)e_1$, so every
$g\in\Gamma$ acts trivially. Conversely, if $\Gamma$ acts trivially then
$x$ acts as $\varepsilon(x)$, and $e_1$ acts as $1$. Hence $a$ acts as the
identity on the trivial simple module and as zero on every other simple
module.

The module $V/\rad V$ embeds in a finite direct sum of simple quotients
$V/M$, so it is semisimple. By the preceding paragraph $a$ maps it into the
sum of its trivial simple submodules. Thus the class of $Z=aG$ in
$V/\rad V$ is fixed by $\Gamma$.
\end{proof}

\subsection{Moderate growth}

At each point $p\in\Sigma$ fix the local coordinate $z=t$ if $p=0$,
$z=1/t$ if $p=\infty$, and $z=1/t-a$ if $p=1/a$. Let $\NN_p$ be the ring of
functions on the universal cover of a small punctured disc about $p$ which
have the form \eqref{eq:nilsson} in the variable $z$. It contains the
functions meromorphic at $p$ and is stable under $\dd/\dd t$.

\begin{lemma}
\label{lem:mg}
\begin{enumerate}
\item Every continuation of every $v\in V$ to a punctured disc about
$p\in\Sigma$ belongs to $\NN_p$.
\item A single-valued element of $\NN_p$ is meromorphic at $p$.
\item Let $f,g\in\NN_p$, $f\ne0$, and suppose that the local monodromy
multiplies $f$ by a constant. If $g/f$ is single valued, it is meromorphic
at $p$, and the zeros of $f$ do not accumulate at $p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) It suffices to treat $v=G_\gamma$. Continue it along a path to a point
of the segment $0<z<\rho$ and then along the segment. The result is
$t^{-1}$ times a branch of $H$ on the ray $s=1/z$, $s=z$ or $s=a+z$,
respectively. These are rays in the sense of \eqref{eq:raydef}, because $a$
is algebraic. By \autoref{thm:rays}(1) and \autoref{lem:growth}(1) the
branch agrees on the segment with a function of the form \eqref{eq:nilsson}.
Both sides are holomorphic on the universal cover of a punctured disc, so
they agree there. The factor $t^{-1}$ is meromorphic in $z$.

(2) On the sector $0\le\arg z\le2\pi$ the function is $O(|z|^{-L})$. If it
is single valued, this bound holds on a punctured disc, and the
singularity is a pole or removable.

(3) Let the constant be $\e^{2\pi\ii\mu}$. Then $z^{-\mu}f$ is
single valued and $O(|z|^{-L})$ on the sector, hence meromorphic at $p$ and
not zero. So the zeros of $f$ do not accumulate at $p$, and
$g/f=z^{-\mu}g/(z^{-\mu}f)$ is $O(|z|^{-L'})$ on the sector. Apply the
argument of (2).
\end{proof}

\subsection{Operators and invariant subspaces}

Write $\partial=\dd/\dd t$. The ring $\C(t)[\partial]$ of differential
operators with rational coefficients has right division with remainder:
for $L,R$ with $R\ne0$ there are $Q,L'$ with $L=QR+L'$ and $\ord L'<\ord R$.
The following standard fact is used.
\begin{itemize}
\item[(F)] If $L\in\C(t)[\partial]$ is non-zero of order $m$, the germs of
meromorphic functions at $t_0$ annihilated by $L$ form a space of dimension
at most $m$.
\end{itemize}
Indeed, finitely many such germs are holomorphic at some nearby point
$t_1$ where the coefficients of $L$ are holomorphic and the leading
coefficient does not vanish. At $t_1$ the solutions form a space of
dimension $m$.

\begin{lemma}
\label{lem:operators}
\begin{enumerate}
\item For every invariant subspace $U\subseteq V$ there is a unique monic
$L_U\in\C(t)[\partial]$ of order $\dim U$ which annihilates $U$. Moreover
$U=\{v\in V:L_Uv=0\}$.
\item For invariant subspaces, $U\subseteq U'$ if and only if
$L_{U'}\in\C(t)[\partial]\,L_U$.
\item If $R\in\C(t)[\partial]$ is monic and $L_V\in\C(t)[\partial]\, R$,
then $R=L_U$ for the invariant subspace $U=\{v\in V:Rv=0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $u_1,\ldots,u_d$ be a basis of $U$ and put
\[
     L_Uy=\frac{\Wr(u_1,\ldots,u_d,y)}{\Wr(u_1,\ldots,u_d)}
        =y^{(d)}+\sum_{i<d}c_i\,y^{(i)} .
\]
The Wronskian of linearly independent holomorphic germs is not identically
zero, so the $c_i$ are germs of meromorphic functions at $t_0$. Each $c_i$
is a quotient $g_i/f$ with $f=\Wr(u_1,\ldots,u_d)$ and $g_i$ a determinant
in the derivatives of the $u_j$. Continuation along $\gamma\in\Gamma$
multiplies $f$ and $g_i$ by the determinant of $\gamma$ on $U$. So $c_i$
continues to a single-valued meromorphic function on $\C\setminus\Sigma$.
At $p\in\Sigma$ the functions $f$ and $g_i$ belong to $\NN_p$ by
\autoref{lem:mg}(1), and the local monodromy multiplies $f$ by a constant.
By \autoref{lem:mg}(3), $c_i$ is meromorphic at $p$. So $c_i\in\C(t)$.
Clearly $L_U$ annihilates $U$. A second monic operator of order $d$
annihilating $U$ would differ from $L_U$ by an operator of order less than
$d$ annihilating $U$, which is zero by (F). Also by (F), the space
$\{v\in V:L_Uv=0\}$ has dimension at most $d$, and it contains $U$.

(2) If $U\subseteq U'$, write $L_{U'}=QL_U+L'$ with $\ord L'<\dim U$.
Then $L'$ annihilates $U$, so $L'=0$ by (F). Conversely, if
$L_{U'}=QL_U$, then $L_{U'}$ annihilates $U$, so $U\subseteq U'$ by (1).

(3) The space $U$ is invariant, because $R$ has rational coefficients and
so commutes with continuation. Write $L_V=QR$. The map $v\mapsto Rv$ on $V$
has kernel $U$, and its image consists of germs of meromorphic functions
annihilated by $Q$. By (F), $\dim V-\dim U\le\ord Q=\dim V-\ord R$. Also
$\dim U\le\ord R$ by (F). So $R$ is monic of order $\dim U$ and annihilates
$U$, and $R=L_U$ by (1).
\end{proof}

\subsection{Descent}
\label{sec:descent}

\begin{lemma}[descent]
\label{lem:descent}
Suppose that $M_m\in\Qbar$ for all $m$. Then $L_V$ and $L_{\rad V}$ have
coefficients in $\Qbar(t)$.
\end{lemma}

\begin{proof}
Let $\tau$ be a field automorphism of $\C$ which fixes $\Qbar$. It acts on
$\C(t)$, on $\C((t))$ and on $\C(t)[\partial]$ through the coefficients.
These actions are compatible with Laurent expansion at $0$ and with the
action of differential operators on $\C((t))$.

The function $L_VG$ is meromorphic on the disc of convergence of $G$ and
vanishes near $t_0$. So it is zero, and $L_VG=0$ in $\C((t))$. Since the
coefficients of $G$ are algebraic, $\tau(G)=G$, and therefore
$\tau(L_V)\,G=\tau(L_VG)=0$. So the operator $\tau(L_V)$ annihilates $G$
near $t_0$. Its coefficients are rational, so it annihilates every
$G_\gamma$, hence $V$. It is monic of order $\dim V$. By
\autoref{lem:operators}(1), $\tau(L_V)=L_V$.

It follows that $\tau$ permutes the monic right factors of $L_V$ in
$\C(t)[\partial]$ and preserves right divisibility among them. By
\autoref{lem:operators}, $U\mapsto L_U$ is a bijection from the invariant
subspaces of $V$ to these factors, under which inclusion corresponds to
right divisibility. So $\tau$ induces a bijection $U\mapsto U^\tau$ of the
set of invariant subspaces, with $L_{U^\tau}=\tau(L_U)$, which preserves
inclusion in both directions. It permutes the maximal invariant proper
subspaces. The radical is the largest invariant subspace contained in all
of them. Hence $(\rad V)^\tau=\rad V$, that is,
$\tau(L_{\rad V})=L_{\rad V}$.

Finally, the elements of $\C$ fixed by all such $\tau$ are the elements of
$\Qbar$: a number $x\notin\Qbar$ is part of a transcendence basis of $\C$
over $\Qbar$, and the automorphism $x\mapsto x+1$ of the purely
transcendental extension generated by this basis extends to $\C$. A
rational function has a unique expression as a quotient of coprime
polynomials with monic denominator. So a rational function fixed by all
$\tau$ lies in $\Qbar(t)$.
\end{proof}

The descent does not hold for arbitrary invariant subspaces. For the
rational moments $M_m=\int_0^1x^m\,\dd x+\int_0^2x^{m+1}\,\dd x$ the space
$W$ is spanned by $t^{-1}$ and $t^{-2}$ with trivial action. The invariant
line spanned by $t^{-1}+\pi t^{-2}$ has the operator
$\partial+(t+2\pi)/(t(t+\pi))$. The radical is special because it is
defined by the lattice of invariant subspaces alone.

\subsection{An arithmetic lemma}

\begin{lemma}
\label{lem:kronecker}
Let $y_m\in\Qbar$ and $q_m\in\Per$ for $m\ge m_0$. If
$\sum_m(y_m+\pi q_m)t^m$ is the Laurent expansion at zero of a rational
function, then so is $\sum_my_mt^m$.
\end{lemma}

\begin{proof}
Put $r_m=y_m+\pi q_m$. Multiplying the rational function by its
denominator shows that there are $N\ge0$, $m_1\ge m_0$ and a non-zero
vector $(b_0,\ldots,b_N)$ with $\sum_jb_jr_{m+j}=0$ for all $m\ge m_1$. So
the vectors $(r_m,\ldots,r_{m+N})$, $m\ge m_1$, lie in a hyperplane, and
every determinant formed from $N+1$ of them vanishes. The corresponding
determinant formed from the vectors $(y_m,\ldots,y_{m+N})$ is an algebraic
number. Since $\Per$ is a ring containing $\Qbar$ and $\pi$, expanding the
determinant shows that it differs from the determinant of the $r$'s by an
element of $\pi\Per$. So it lies in $\Qbar\cap\pi\Per$, which is zero by
\eqref{eq:invpi}. Hence the vectors $(y_m,\ldots,y_{m+N})$, $m\ge m_1$, lie
in a hyperplane as well: there is a non-zero $(c_0,\ldots,c_N)$ with
$\sum_jc_jy_{m+j}=0$ for $m\ge m_1$. Then
$\bigl(\sum_jc_jt^{N-j}\bigr)\sum_my_mt^m$ is a Laurent polynomial.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:D}}
\label{sec:proofD}

Let $M_m\in\Qbar$, not all zero. Put $U=\rad V$ and $L=L_U$. By
\autoref{lem:descent}, $L\in\Qbar(t)[\partial]$. Let $Z$ be as in
\autoref{lem:idempotent}.

\emph{The function $LZ$ is rational.} For $\gamma\in\Gamma$ the
continuation of $LZ$ along $\gamma$ is $L(\gamma Z)=LZ+L(\gamma Z-Z)=LZ$,
since $\gamma Z-Z\in U$. So $LZ$ is a single-valued meromorphic function on
$\C\setminus\Sigma$. At each $p\in\Sigma$ it belongs to $\NN_p$ by
\autoref{lem:mg}(1), so it is meromorphic at $p$ by \autoref{lem:mg}(2).
Let $\sum_mr_mt^m$ be its Laurent expansion at zero.

\emph{Its coefficients.} Since $G\in\Qbar[[t]]$ and
$L\in\Qbar(t)[\partial]$, $LG=\sum_my_mt^m$ with $y_m\in\Qbar$. Next,
\[
        Z-G=\sum_ga_g\,(G_g-G),\qquad a_g\in\Q ,
\]
because $\sum a_g=1$. Continue along $(0,t_0]$. Each $G_g-G$ is then a
difference of two branches of $G$ on the positive ray, so it belongs to
$\V_n$. By \autoref{thm:B} the function $L(G_g-G)$ has an expansion
\eqref{eq:B} with all coefficients in $\pi\Per$. Hence so has $L(Z-G)$. On
the other hand $L(Z-G)=\sum_m(r_m-y_m)t^m$ for small $t>0$. By the
uniqueness of expansions, \autoref{lem:growth}(2),
\[
                r_m-y_m\in\pi\Per\qquad\text{for all } m .
\]

\emph{Conclusion.} By \autoref{lem:kronecker}, $LG$ is a rational function.
So for every $\gamma$ the continuation $L(G_\gamma)$ of $LG$ along $\gamma$
equals $LG$. Thus $L(G_\gamma-G)=0$, and $G_\gamma-G\in U$ by
\autoref{lem:operators}(1). This shows
\[
                        W\subseteq\rad V .
\]
Since $V\ne0$ has finite dimension, $\rad V\ne V$, so $W\ne V$. As
$V=\C G+W$, the subspace $W$ is a hyperplane, and it is contained in every
maximal invariant proper subspace. So it is the only one. Every invariant
proper subspace lies in a maximal one, hence in $W$. \qed

\begin{proof}[Proof of \autoref{cor:reducible}]
If all the moments are zero then $G=0$ is rational. Otherwise
\autoref{thm:D} applies. If $V$ is completely reducible, $W$ has an
invariant complement $C$. If $W\ne0$ then $C$ is an invariant proper
subspace not contained in $W$, which contradicts \autoref{thm:D}. So
$W=0$. Then $G$ is single valued on $\C\setminus\Sigma$, and it is
meromorphic at the points of $\Sigma$ by \autoref{lem:mg}. So $G$ is
rational. If $G$ is algebraic, it has finitely many branches, $\Gamma$ acts
on $V$ through a finite group, and $V$ is completely reducible by
Maschke's theorem.
\end{proof}

\subsection{Moments generating a field without multiples of \texorpdfstring{$\pi$}{pi}}
\label{sec:Dprime}

The moments of a presentation are periods: each integral in \eqref{eq:mom}
lies in $\Sa_n$. Algebraicity enters the proof of \autoref{thm:D} only
through the condition $\Qbar\cap\pi\Per=\{0\}$, and this condition
generalises.

\begin{theorem}
\label{thm:Dprime}
Suppose that a sequence $(M_m)$, not all zero, has a presentation, and that
\begin{equation}
            \Q(M_0,M_1,\ldots)\cap\pi\Per=\{0\}.
\label{eq:Kpi}
\end{equation}
Then the conclusions of \autoref{thm:D} and \autoref{cor:reducible} hold.
\end{theorem}

Since $\Per$ is a ring containing the $M_m$, the condition \eqref{eq:Kpi}
is equivalent to $\Q[M_0,M_1,\ldots]\cap\pi\Per=\{0\}$: if $a/b=\pi p$ with
$a,b\in\Q[M_0,M_1,\ldots]$, $b\ne0$ and $p\in\Per$, then $a=\pi bp$ with $bp\in\Per$. It is
also equivalent to the existence of some subfield $F\subseteq\C$ which
contains all $M_m$ and satisfies $F\cap\pi\Per=\{0\}$. By \eqref{eq:invpi} it
holds when all $M_m$ are algebraic, so \autoref{thm:Dprime} contains
\autoref{thm:D}. It fails for the sequence of \autoref{rem:guards}(1),
since $\pi=M_0$. There are also sequences with transcendental moments which
satisfy \eqref{eq:Kpi}; \autoref{prop:logfield} below gives those in the
fields $\Qbar(\log\alpha)$.

The proof follows that of \autoref{thm:D}, with two changes.

\emph{Descent over a subfield.} Let $k\subseteq\C$ be a subfield which contains
all $M_m$. Then $L_V$ and $L_{\rad V}$ have coefficients in $k(t)$. Indeed,
the proof of \autoref{lem:descent} uses only that every automorphism $\tau$
fixes the coefficients of $G$, so it applies to the automorphisms of $\C$
which fix $k$. It remains to see that the elements of $\C$ fixed by all
of them are the elements of $k$. Let $x\in\C\setminus k$. If $x$ is
transcendental over $k$, argue as in \autoref{lem:descent}, with a
transcendence basis of $\C$ over $k$. If $x$ is algebraic over $k$, its
minimal polynomial has degree at least two and no multiple roots, so it has
a root $x'\ne x$. The $k$-isomorphism $k(x)\to k(x')$ extends to the
algebraic closure of $k$ in $\C$, and then, by the identity on a
transcendence basis, to $\C$.

\emph{The arithmetic lemma over a ring of periods.} Let $A\subseteq\Per$ be
a subring with $A\cap\pi\Per=\{0\}$. If $y_m\in A$ and $q_m\in\Per$ for
$m\ge m_0$, and $\sum_m(y_m+\pi q_m)t^m$ is the Laurent expansion at zero of
a rational function, then so is $\sum_my_mt^m$. The proof of
\autoref{lem:kronecker} applies verbatim: the determinant formed from the
vectors $(y_m,\ldots,y_{m+N})$ lies in $A$, and since $\Per$ is a ring
containing $A$ and $\pi$ it differs from the vanishing determinant of the
$r$'s by an element of $\pi\Per$. The inclusion $A\subseteq\Per$ is needed
here, for the mixed terms of the expansion.

\begin{proof}[Proof of \autoref{thm:Dprime}]
Let $R=\Q[M_0,M_1,\ldots]$ and $K=\Q(M_0,M_1,\ldots)$. Then $R\subseteq\Per$,
and $R\cap\pi\Per=\{0\}$ by \eqref{eq:Kpi}. Put $U=\rad V$ and $L=L_U$. By
the descent over a subfield, with $k=K$, $L\in K(t)[\partial]$. Since $K(t)$ is the field of
fractions of $R[t]$, there is a polynomial $h\in R[t]$, $h\ne0$, with
$D=hL\in R[t][\partial]$. Let $Z$ be as in \autoref{lem:idempotent}. As in
\autoref{sec:proofD}, $LZ$ is rational, hence so is $DZ$; let
$\sum_mr_mt^m$ be its Laurent expansion at zero. Since $G\in R[[t]]$ and
$D$ has coefficients in $R[t]$, $DG=\sum_my_mt^m$ with $y_m\in R$.

Each $G_g-G$ belongs to $\V_n$, so by \autoref{thm:B} its expansion
\eqref{eq:B} has coefficients in $\pi\Per$. Differentiation shifts
exponents, multiplies coefficients by rational numbers and moves them to
the same or a lower power of $\log t$, and multiplication by an element of
$R[t]$ shifts exponents and multiplies by elements of $R$. So each
coefficient of $D(G_g-G)$ is a finite linear combination, with coefficients
in $R$, of the coefficients of $G_g-G$. Since $\Per$ is a ring containing
$R$, these lie in $\pi\Per$. Hence so do the coefficients of
$D(Z-G)=\sum_ga_gD(G_g-G)$. By the uniqueness of expansions,
$r_m-y_m\in\pi\Per$ for all $m$.

By the arithmetic lemma with $A=R$, $DG$ is rational, and so is
$LG=DG/h$. The rest of the proof of \autoref{thm:D}, and the proof of
\autoref{cor:reducible}, apply without change.
\end{proof}

The operator must be cleared of denominators before the coefficients are
compared. The Laurent coefficients of a rational function over $K$ lie
in $K$, and $K\cdot\pi\Per$ need not be contained in $\pi\Per$.

In particular, if the moments of a presentation generate a field which
contains no non-zero element of $\pi\Per$, and $G$ is algebraic, then $G$
is rational.

\begin{remark}
\label{rem:guards}
Both hypotheses of \autoref{thm:D} are needed.

(1) The sequence $\pi\,4^{-m}\binom{2m}{m}=\int_0^1x^m(x(1-x))^{-1/2}\,\dd x$
has a presentation, and its terms are not algebraic. Here
$G=\pi(1-t)^{-1/2}$ and $V=W$ is a line.

(2) Over the field $\R$ in place of $\Ralg$, the density
$1+\pi^{-1}(x(1-x))^{-1/2}$ on $(0,1)$ with observable $x$ has the rational
moments $(m+1)^{-1}+4^{-m}\binom{2m}{m}$. Here
$G=-t^{-1}\log(1-t)+(1-t)^{-1/2}$. The space $V$ is spanned by $G$,
$t^{-1}$ and $(1-t)^{-1/2}$, and $W$ by the last two. The span of
$t^{-1}\log(1-t)$ and $t^{-1}$ is an invariant plane which is not contained
in $W$.

By \autoref{thm:D}, the second sequence has no presentation over $\Ralg$. A
difference of two branches in (2) has the algebraic coefficient $-2$, and
$2\pi\ii$ times the factor $1/\pi$ in the density is algebraic. Over
$\Ralg$ this cannot happen, by \eqref{eq:invpi}.
\end{remark}

The next result gives sequences with transcendental moments to which
\autoref{thm:Dprime} applies.

\begin{proposition}
\label{prop:logfield}
Let $\alpha>0$ be a real algebraic number, $\alpha\ne1$. Then
$\Qbar(\log\alpha)\cap\pi\Per=\{0\}$. So every sequence in
$\Qbar(\log\alpha)$ satisfies \eqref{eq:Kpi}.
\end{proposition}

\begin{proof}
The proof uses profiles which are twisted by complex conjugation. For a
system $(c,T)$ of geometric origin put
$\bar\mu(t)=\overline{\mu(\bar t)}$. The Mumford--Tate group $\MT$ is defined
over $\Q$, so $\bar\mu(t)\in\MT(\C)$ for all $t\in\C^\times$. Replace $\mu$
by $\bar\mu$ in the definition of a profile in \autoref{sec:profiles}, and
call the result a \emph{twisted profile}. The proofs of (H1) and (H2) use
only that $\mu(t)\in\MT(\C)$. So twisted profiles are unique and
multiplicative, and in the same way they are additive. An algebraic number
$a$ has the twisted profile $a$, by the constant polynomial $p=a$. Every
period has a twisted profile: by \autoref{sec:levelproof} it lies in some
$\mathcal C_d$, and the definition of $\mathcal C_d$ allows every
automorphism $\sigma$ of $\C$. By \autoref{ex:profiles}(1) the
twisted profile of $\pi$ is $\pi t$. Hence
\begin{equation}
  \text{the twisted profile of every element of $\pi\Per$ vanishes at $t=0$.}
\label{eq:twistzero}
\end{equation}

Let $L=\log\alpha$. In \autoref{ex:profiles}(2), with $z=\alpha$, the number
$\kappa=-L/(2\pi\ii)$ is purely imaginary, so the upper right entry of
$\bar\mu(t)$ is $\bar\kappa(1-t)=-\kappa(1-t)$. The upper right entry of
$\bar\mu(t)c^{-1}$ is therefore
\[
           L-2\pi\ii\,\kappa(1-t)=L+L(1-t)=L(2-t),
\]
and this is the twisted profile of $L$. For $f\in\Qbar[X]$ it follows that
$f(L)$ has the twisted profile $f(L(2-t))$. If $f(L)\in\pi\Per$, then
$f(2L)=0$ by \eqref{eq:twistzero}. Since $0\in\pi\Per$, the same argument
applies to the polynomials $f(2X),f(4X),\ldots$ and gives $f(2^kL)=0$ for all
$k\ge1$. As $L\ne0$, $f$ has infinitely many zeros, so $f=0$. This shows
that $f(L)\in\pi\Per$ only for $f=0$; in particular, with $f(L)=0$, that $L$ is
transcendental. Finally let $f(L)/g(L)=\pi p$ with $f,g\in\Qbar[X]$,
$g(L)\ne0$ and $p\in\Per$. Then $f(L)=\pi g(L)p\in\pi\Per$, because $L\in\Per$.
So $f=0$, and the quotient is zero.
\end{proof}

For example, $M_m=\log2/(m+1)=\int_{[0,1]^2}x^m(1+y)^{-1}\,\dd x\,\dd y$ has
only transcendental moments and satisfies \eqref{eq:Kpi}. Here
$G=-\log2\;t^{-1}\log(1-t)$, the space $V$ is spanned by $G$ and $t^{-1}$,
and $W$ is the line spanned by $t^{-1}$, in agreement with
\autoref{thm:Dprime}.

The representation on $W$ need not be unipotent, and it can be
irreducible. For $M_m=(m+1)^{-2}$ the space $V$ is spanned by $G$,
$t^{-1}\log t$ and $t^{-1}$, the monodromy is unipotent, and $W$ is the
span of the last two. For the observable $16x(1-x)y(1-y)$ on $[0,1]^2$
with unit density, the moments satisfy $(m+\frac12)^2M_m=m^2M_{m-1}$. With
$\theta=t\partial$ and $R=(\theta+\frac12)^2-t(\theta+1)^2$ this gives
$RG=\frac14$. So $W$ lies in the solution space of $R$, which is $t^{-1/2}$
times the solution space of the hypergeometric equation with parameters
$(\frac12,\frac12;1)$. That space is irreducible of dimension two, since
none of $a,b,c-a,c-b$ is an integer for $(a,b;c)=(\frac12,\frac12;1)$
\citep[Propositions~3.2 and~3.3]{BeukersHeckman1989}. Also $W\neq0$, because $G$ is
not rational. Indeed, $M_m=\bigl(\int_0^1(4x(1-x))^m\,\dd x\bigr)^2
=\bigl(4^m(m!)^2/(2m+1)!\bigr)^2$, and Stirling's formula gives
$M_m\sim\pi/(4m)$. Since the $M_m$ are positive, $G(t)$ grows like
$\frac\pi4\log\frac1{1-t}$ as $t\to1^-$, whereas a rational function which is
unbounded as $t\to1^-$ grows at least like a constant multiple of
$(1-t)^{-1}$. So $W$ is an irreducible
representation of dimension two, and $V/W$ is the trivial line.

\section{Separation from diagonals}
\label{sec:separation}

This section proves \autoref{thm:E} and \autoref{cor:transc}. The proof
has three steps. First, series with algebraic coefficients are treated, in
a wider class than in the theorem: on one side all generating functions of
presentations with algebraic moments, on the other side all series which
become such generating functions after multiplication by a power of $\pi$;
diagonals with algebraic coefficients are of the second kind
(\autoref{lem:diagpres}). For these, algebraic relations are converted into
linear relations among branch differences by a Lie algebra argument
(Lemmas~\ref{lem:closure} to~\ref{lem:ranklemma}), and the linear
relations are split by comparing coefficients, as in the proof of
\autoref{thm:D}: on the moment side the branch differences have
coefficients in $\pi\Per$, on the diagonal side the branches have
coefficients in $\BB=\bigcup_k\pi^{-k}\Sa_k$, and $\BB\cap\pi\Per=\{0\}$ by
\eqref{eq:level}. Finally, arbitrary complex coefficients are reduced to
algebraic ones by specialisation (\autoref{lem:special}).

Write $\Qbar(t)\subseteq\C(t)$, both inside $\C((t))$.

\subsection{Two classes of series}

Let $\Amom$ be the set of generating functions of presentations all of
whose moments are algebraic numbers. Let $\Adiag$ be the set of series
$\sum_ma_mt^m$ with $a_m\in\Qbar$ for which there is an integer $d\ge0$ such
that the sequence $(\pi^da_m)_m$ has a presentation of dimension at most
$d$. For $f,h\in\Qbar[x_1,\ldots,x_n]$ the series $G_{f,h}$ of
\eqref{eq:polymoment} belongs to $\Amom$. Indeed, the real and imaginary
parts of $f$ and $h$ are polynomials over $\Ralg$, so \eqref{eq:polymoment}
is a presentation; and its moments are algebraic, because $f^mh$ is a
polynomial with algebraic coefficients and
$\int_{[0,1]^n}x^\alpha\,\dd x=\prod_i(\alpha_i+1)^{-1}$ for every
monomial $x^\alpha$.

\begin{lemma}
\label{lem:diagpres}
Let $R\in\C(x_1,\ldots,x_d)$ be regular at the origin, and let $\rho>0$ be
a rational number such that the denominator of $R$ has no zero on the
closed polydisc $|x_i|\le\rho$. Put $c(v)=(1+\ii(2v-1))/(1-\ii(2v-1))$. For
$\epsilon\in\{1,-1\}^d$ and $v\in[0,1]^d$ put
\[
 f_\epsilon(v)=\rho^{-d}\prod_{i=1}^d\frac{\epsilon_i}{c(v_i)},\qquad
 b_\epsilon(v)=R\bigl(\rho\,\epsilon_1c(v_1),\ldots,\rho\,\epsilon_dc(v_d)\bigr)
     \prod_{i=1}^d\frac{4\ii}{1+(2v_i-1)^2}.
\]
These are rational functions of $v$ without poles on $[0,1]^d$, and
\begin{equation}
 (2\pi\ii)^d\,\Diag_R(t)=\sum_{\epsilon}\int_{[0,1]^d}
     \frac{b_\epsilon(v)}{1-t f_\epsilon(v)}\,\dd v,\qquad |t|<\rho^d .
\label{eq:diagformula}
\end{equation}
If the coefficients of $R$ are algebraic, then $\Diag_R\in\Adiag$.
\end{lemma}

\begin{proof}
The Taylor series $\sum a_\alpha x^\alpha$ of $R$ converges absolutely and
uniformly on the torus $|x_i|=\rho$. Integrating term by term,
\[
 \int_{|x_i|=\rho}R(x)\,(x_1\cdots x_d)^{-m}\,
     \frac{\dd x_1}{x_1}\cdots\frac{\dd x_d}{x_d}
     =(2\pi\ii)^d\,a_{(m,\ldots,m)} .
\]
For $v\in[0,1]$ the point $c(v)$ runs once through the half circle
$|x|=1$, $\Re x\ge0$, and $\dd c/c=4\ii\,\dd v/(1+(2v-1)^2)$. So the
maps $v\mapsto(\rho\,\epsilon_ic(v_i))_i$ parametrise the torus, up to a
set of measure zero, and the integral above is
$\sum_\epsilon\int_{[0,1]^d}f_\epsilon^mb_\epsilon\,\dd v$. Since
$|f_\epsilon|=\rho^{-d}$, summation over $m$ gives \eqref{eq:diagformula}.
If $R$ has algebraic coefficients, the real and imaginary parts of
$f_\epsilon$ and $b_\epsilon$ are semialgebraic. So
$((2\pi\ii)^da_{(m,\ldots,m)})_m$ has a presentation of dimension $d$.
Multiply the densities by the algebraic number $(2\ii)^{-d}$.
\end{proof}

Put
\[
                \BB=\bigcup_{k\ge0}\pi^{-k}\Sa_k .
\]
By a branch of a derivative $\partial^eG$ on the positive ray I mean the
derivative of a branch of $G$.

\begin{lemma}[coefficients on the two sides]
\label{lem:twocoeff}
\begin{enumerate}
\item The union $\BB$ is increasing. It is a vector space over $\Qbar$, and
$\BB\cap\pi\Per=\{0\}$.
\item Let $G\in\Amom$ and $e\ge0$. The difference of two branches
of $\partial^eG$ on the positive ray has an expansion \eqref{eq:B} with all
coefficients in $\pi\Per$.
\item Let $Y\in\Adiag$ and $e\ge0$. Every branch of $\partial^eY$ on
the positive ray has an expansion of the form \eqref{eq:nilsson} with all
coefficients in $\BB$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\pi\in\Sa_1$,
$\pi^{-k}\Sa_k=\pi^{-k-1}\pi\Sa_k\subseteq\pi^{-k-1}\Sa_{k+1}$. So the union
is increasing, and it is a $\Qbar$-vector space. Let $\pi^{-k}a=\pi p$ with
$a\in\Sa_k$ and $p\in\Per$. Then $a\in\Sa_k\cap\pi^{k+1}\Per$, which is
zero by \autoref{prop:pilevel}(3).

(2) This is \autoref{thm:B}, with $L=\partial^e$.

(3) Let $\pi^dY$ be the generating function of a presentation of
dimension at most $d$. A branch of $\pi^dY$ on the positive ray is
$t^{-1}$ times a branch of the corresponding function $H$ on the ray
$s=1/r$, with $t=r$. By \autoref{cor:raycoeff} it has an expansion with
coefficients in $\Sa_d$. Differentiation multiplies coefficients by
rational numbers and adds them.
\end{proof}

This lemma is the only place where the degree bound \eqref{eq:level}
enters.

\subsection{Single-valued functions}
\label{sec:single}

Let $\Sigma$ be a finite subset of the Riemann sphere which contains $0$
and $\infty$. Let $t_0\in\C\setminus\Sigma$ and
$\Gamma=\pi_1(\C\setminus\Sigma,t_0)$. At $p\in\Sigma$ use the local
coordinate $z$ and the ring $\NN_p$ of \autoref{sec:branch}, with
$z=1/t-1/p$ for $p\ne0,\infty$. Let $\OO_\Sigma$ be the set of germs of
holomorphic functions at $t_0$ which continue along every path in
$\C\setminus\Sigma$, and all of whose continuations to a punctured disc
about each $p\in\Sigma$ belong to $\NN_p$. It is a ring without zero
divisors. It contains $\C[t]$, and it is stable under $\partial$ and under
continuation along the elements of $\Gamma$. Let $\mathcal F_\Sigma$ be its
field of fractions, inside the field of germs of meromorphic functions at
$t_0$. It contains $\C(t)$. The elements of $\mathcal F_\Sigma$ continue to
meromorphic functions on the universal cover of $\C\setminus\Sigma$. So
$\Gamma$ acts on $\mathcal F_\Sigma$ by field automorphisms which fix
$\C(t)$. It acts on $\mathcal F_\Sigma^r$ coordinatewise.

\begin{lemma}
\label{lem:invariants}
\begin{enumerate}
\item The elements of $\mathcal F_\Sigma$ fixed by $\Gamma$ are the rational
functions.
\item Every $\mathcal F_\Sigma$-subspace of $\mathcal F_\Sigma^r$ which is
stable under $\Gamma$ is spanned by its intersection with $\C(t)^r$.
\item Elements $y_1,\ldots,y_r$ of $\mathcal F_\Sigma$ are linearly
independent over $\C(t)$ if and only if there are
$\gamma_1,\ldots,\gamma_r\in\Gamma$ with $\det(\gamma_jy_i)_{i,j}\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $v=g/f$ with $f,g\in\OO_\Sigma$ be fixed by $\Gamma$. Then $v$ is
a single-valued meromorphic function on $\C\setminus\Sigma$. Fix
$p\in\Sigma$ and continue $f$ and $g$ to the sector
$\{0<|z|<\rho,\ 0\le\arg z\le2\pi\}$. In the expansion \eqref{eq:nilsson}
of $f$ let $\beta_0$ be the least exponent which occurs, and let
$c_0(\log z)^{j_0}$ be the leading term of the polynomial in $\log z$
which multiplies $z^{\beta_0}$. All other terms are
$o(|z|^{\beta_0}|\log z|^{j_0})$ as $z\to0$ in the sector: those with
exponent $\beta_0$ because $|\log z|\to\infty$, and the others because the
series converges and the exponents are discrete. So $f$ has no zero in the
sector for small $|z|$, and $1/f=O(|z|^{-L})$ there. Also $g=O(|z|^{-L})$.
Since $v$ is single valued, it is holomorphic on a punctured disc about $p$
and bounded by a power of $|z|^{-1}$. So $v$ is meromorphic at $p$. A
meromorphic function on the sphere is rational.

(2) Let $M$ be such a subspace. The support of a vector is the set of
places of its non-zero coordinates. Let $b\in M$ be a non-zero vector whose
support is minimal among the supports of the non-zero vectors of $M$, and
scale it so that one coordinate is $1$. For $\gamma\in\Gamma$ the vector
$\gamma b-b\in M$ has a strictly smaller support. So it is zero, and
$b\in\C(t)^r$ by (1). Now let $a\in M$ be non-zero. I show by induction on
the size of its support that $a$ lies in the span of $M\cap\C(t)^r$. Among
the non-zero vectors of $M$ with support contained in that of $a$ choose
one, $b$, with minimal support, and scale it as before. Then
$b\in\C(t)^r$. If the coordinate of $b$ at the place $i$ is $1$, the vector
$a-a_ib$ has a smaller support than $a$.

(3) Suppose that $\sum_i\alpha_iy_i=0$ with polynomials $\alpha_i$, not all
zero. Then $\sum_i\alpha_i\,\gamma_jy_i=0$ for every $j$. So the
determinant vanishes wherever the vector $(\alpha_i)$ is not zero, hence
identically. Conversely, let $M$ be the set of $a\in\mathcal F_\Sigma^r$
with $\sum_ia_i\,\gamma y_i=0$ for all $\gamma\in\Gamma$. It is a subspace,
and it is stable under $\Gamma$. If the vectors $(\gamma y_i)_i$,
$\gamma\in\Gamma$, do not span $\mathcal F_\Sigma^r$, then $M\ne0$. By (2)
there is a non-zero $a\in M\cap\C(t)^r$, and $\gamma=1$ gives a linear
relation over $\C(t)$. If they do span, $r$ of them form a basis, and the
determinant is non-zero.
\end{proof}

\subsection{The algebraic case}

\begin{proposition}
\label{prop:algcase}
Let $y'=(y_1,\ldots,y_a)$ and $y''=(y_{a+1},\ldots,y_c)$, where each $y_i$
with $i\le a$ is a derivative of some order of an element of $\Amom$, and
each $y_i$ with $i>a$ is a derivative of some order of an element of
$\Adiag$. Then
\begin{enumerate}
\item $\Qbar(t)$ is algebraically closed in $\Qbar(t)(y')$;
\item $\trdeg_{\Qbar(t)}\Qbar(t)(y',y'')=\trdeg_{\Qbar(t)}\Qbar(t)(y')+\trdeg_{\Qbar(t)}\Qbar(t)(y'')$;
\item the fields $\Qbar(t)(y')$ and $\Qbar(t)(y'')$ are linearly disjoint
over $\Qbar(t)$.
\end{enumerate}
\end{proposition}

All $y_i$ are convergent power series with algebraic coefficients. The
first step compares $\Qbar(t)$ with $\C(t)$.

\begin{lemma}
\label{lem:constants}
Let $y=(y_1,\ldots,y_c)$ with $y_i\in\Qbar((t))$, and let
$P\in\C[t][X_1,\ldots,X_c]$ with $P(y)=0$. Write $P=\sum_k\theta_kP_k$
with $P_k\in\Qbar[t][X]$ and with complex numbers $\theta_k$ which are
linearly independent over $\Qbar$. Then $P_k(y)=0$ for all $k$.
Consequently $\trdeg_{\C(t)}\C(t)(y)=\trdeg_{\Qbar(t)}\Qbar(t)(y)$, and
$\C(t)\cap\Qbar((t))=\Qbar(t)$.
\end{lemma}

\begin{proof}
Each $P_k(y)$ lies in $\Qbar((t))$, and $\sum_k\theta_kP_k(y)=0$. Compare the
coefficients of each power of $t$. If some of the $y_i$ are algebraically
independent over $\Qbar(t)$, a relation $P$ between them over $\C(t)$ has
all $P_k=0$, so $P=0$. This gives the equality of transcendence degrees. If
$u=g/f$ with $f,g\in\C[t]$ lies in $\Qbar((t))$, apply the first part to
$P=fX-g$ and $y=u$. Some $P_k=f_kX-g_k$ is not zero, and $f_ku=g_k$ with
$f_k\ne0$.
\end{proof}

\begin{proof}[Proof of \autoref{prop:algcase}(1)]
Let $R=P(y')/Q(y')$ be algebraic over $\Qbar(t)$, where
$P,Q\in\Qbar(t)[X]$ and $Q(y')\ne0$. Let $\Sigma$ contain the sets $\Sigma$
of \autoref{sec:branch} for the presentations involved, the poles of the
coefficients of $P$ and $Q$, and the singular points of the algebraic
function $R$. Take $t_0>0$ small and let $\gamma\in\Gamma$. Continuing
$P(y')=R\,Q(y')$ along $\gamma$ and subtracting gives
\[
 (\gamma R-R)\,Q(y')
     =\bigl(P(\gamma y')-P(y')\bigr)-\gamma R\,\bigl(Q(\gamma y')-Q(y')\bigr).
\]
Continue both sides along $(0,t_0]$ towards $0$. The functions $R$ and
$\gamma R$ are roots of a polynomial over $\Qbar(t)$. So they are
convergent Puiseux series with algebraic coefficients. The series $y_i$ and
the coefficients of $P$ and $Q$ are convergent Laurent series with
algebraic coefficients. By \autoref{lem:twocoeff}(2) each $\gamma y_i-y_i$
has an expansion with coefficients in $\pi\Per$. Now $P(\gamma y')-P(y')$
is a polynomial without constant term in the differences $\gamma y_i-y_i$,
whose coefficients are polynomials in $y'$ over $\Qbar(t)$, and similarly
for $Q$. Since $\pi\Per$ is an ideal of the ring $\Per\supseteq\Qbar$, and
each coefficient of a product of two expansions is a finite sum of products
of coefficients, the right side has an expansion with coefficients in
$\pi\Per$. The left side has an expansion with algebraic coefficients. By
the uniqueness of expansions, \autoref{lem:growth}(2), and by
\eqref{eq:invpi}, both sides are zero. So $\gamma R=R$ for all $\gamma$.
An algebraic function which is single valued on $\C\setminus\Sigma$ is
rational. So $R\in\C(t)\cap\Qbar((t))=\Qbar(t)$, by \autoref{lem:constants}.
\end{proof}

\subsubsection*{The monodromy group}

The objects below have a standard meaning. The set
$\mathbf G$ is the Zariski closure, over $\Q$, of the image of $\Gamma$ in
$\prod_i\mathrm{GL}(\Lambda_i\otimes\Q)$, made into an affine variety by
the extra coordinate $d=\det^{-1}$, that is, the closure of the points
$(\gamma,\det\gamma^{-1})$; and $\mathfrak b$ is the projection of its
tangent space at $1$, its Lie algebra.
Lemmas~\ref{lem:closure}--\ref{lem:ranklemma} prove from scratch what is
needed: $\mathbf G$ is a group whose tangent spaces are translates of
$\mathfrak b_{\mathsf k}$; the rational elements of $\mathfrak b$ are
rational combinations of the elements $\gamma-1$; the differential at $y$
of a relation satisfied by all $\gamma y$ vanishes on the vectors
$y(\xi)$, $\xi\in\mathfrak b$; and these tangent vectors to the orbit of
$y$, and those of each subtuple, span a space whose dimension is at least
the transcendence degree. A reader familiar with linear algebraic groups
may skip their proofs; they are standard facts on algebraic groups
\citep{Borel1991,Humphreys1975}, written out because the points are taken
with coordinates in fields of functions and the rational structure is
used.

For the proof of (2) write $y_i=\kappa_i\,\partial^{e_i}G_i$, where $G_i$
is the generating function of a presentation and $\kappa_i$ is $1$ for
$i\le a$ and a power of $\pi^{-1}$ for $i>a$. Let $\Sigma$ be the union of
the sets $\Sigma$ of \autoref{sec:branch} for these presentations, and
take $t_0>0$ small. Let $\Lambda_i$, $\lambda_i$ and $\Pi_i$ be the group,
the element and the homomorphism of \autoref{lem:lattice} for $G_i$, where
$\Lambda_i$ is replaced by its subgroup $\Z\Gamma\lambda_i$. Then
$\Pi_i(\Lambda_i)$ is contained in the space $V$ of $G_i$, hence in
$\OO_\Sigma$ by \autoref{lem:mg}(1). Put
\[
 \mathfrak g=\prod_{i=1}^c\End_\C(\Lambda_i\otimes\C),\qquad
 y_i(g)=\kappa_i\,\partial^{e_i}\Pi_i(g_i\lambda_i)\in\OO_\Sigma
 \quad\text{for } g=(g_i)\in\mathfrak g ,
\]
where $\Pi_i$ is extended linearly. The map $g\mapsto y(g)=(y_i(g))_i$ is
$\C$-linear. Write $\gamma$ also for the image of $\gamma\in\Gamma$ in
$\mathfrak g$. By \autoref{lem:lattice},
\begin{equation}
           y(1)=y,\qquad y(\gamma g)=\gamma\,y(g)
           \qquad(\gamma\in\Gamma,\ g\in\mathfrak g).
\label{eq:equivariance}
\end{equation}

\emph{The rational structure.} Let
$\mathfrak g_\Q=\prod_i\End_\Q(\Lambda_i\otimes\Q)$, so that
$\mathfrak g=\mathfrak g_\Q\otimes\C$. The map $g\mapsto y(g)$ is
$\C$-linear, so its restriction to $\mathfrak g_\Q$ is $\Q$-linear. For a
field $\mathsf k\supseteq\mathcal F_\Sigma$ extend it $\mathsf k$-linearly to a map
$\mathfrak g_\Q\otimes \mathsf k\to \mathsf k^c$, again written $g\mapsto y(g)$. On
$\mathfrak g$ it agrees with the original map.

To have inverses available, add one coordinate. Put
$\mathcal E_\Q=\mathfrak g_\Q\times\Q$ and
$\mathcal E_\mathsf k=\mathcal E_\Q\otimes\mathsf k=(\mathfrak g_\Q\otimes \mathsf k)\times \mathsf k$
for a field $\mathsf k\supseteq\Q$, with the product $(g,d)(g',d')=(gg',dd')$, and
let
\[
   \widehat\Gamma=\{(\gamma,\det\gamma^{-1}):\gamma\in\Gamma\}\subset\mathcal E_\Q ,
\]
where $\gamma$ also denotes the image of $\gamma$ in $\mathfrak g_\Q$ and
$\det$ is the product of the determinants of the components. Polynomials
on $\mathcal E_\mathsf k$ are polynomials in the coordinates with respect to a
basis of $\mathcal E_\Q$, with coefficients in $\mathsf k$. Let
\[
   \mathfrak I=\{P\in\Q[\mathcal E]:\ P(h)=0\text{ for all }h\in\widehat\Gamma\},
\]
and let $\mathbf G(\mathsf k)\subseteq\mathcal E_\mathsf k$ be the set of common zeros of
$\mathfrak I$. For $a\in\mathbf G(\mathsf k)$ let
\[
   \mathrm T_a(\mathsf k)=\{v\in\mathcal E_\mathsf k:\ \dd P_a(v)=0\text{ for all }P\in\mathfrak I\}
\]
be the Zariski tangent space, and put $\mathfrak b_\mathsf k=\mathrm T_1(\mathsf k)$,
where $1=(1,1)$. The space $\mathfrak b_\Q$ is defined by linear equations
with rational coefficients, and $\mathfrak b_\mathsf k=\mathfrak b_\Q\otimes\mathsf k$. Let
$\mathfrak b\subseteq\mathfrak g$ be the image of $\mathfrak b_\C$ under
the projection $\mathcal E_\C\to\mathfrak g$. It is spanned by the images
of the elements of $\mathfrak b_\Q$, which I call the \emph{rational
elements} of $\mathfrak b$. The same notation $y$ is used for its composite
with the projection onto the first factor: on $\mathcal E_\Q$ and
$\mathcal E_\C$ with values in $\mathcal F_\Sigma^c$, and on $\mathcal E_\mathsf k$
with values in $\mathsf k^c$ when $\mathsf k\supseteq\mathcal F_\Sigma$.

\begin{lemma}
\label{lem:closure}
Let $\mathsf k\supseteq\Q$ be a field.
\begin{enumerate}
\item A polynomial over $\mathsf k$ which vanishes on $\widehat\Gamma$ lies in the
ideal $\mathfrak I\,\mathsf k[\mathcal E]$. In particular it vanishes on
$\mathbf G(\mathsf k)$, and its differential at a point $a\in\mathbf G(\mathsf k)$
vanishes on $\mathrm T_a(\mathsf k)$.
\item $\mathbf G(\mathsf k)$ is a group under the product of $\mathcal E_\mathsf k$, and
$\widehat\Gamma\subseteq\mathbf G(\mathsf k)$.
\item For $a\in\mathbf G(\mathsf k)$ let $\lambda_a(v)=av$ be the left
multiplication on $\mathcal E_\mathsf k$. Then $\mathrm T_a(\mathsf k)=\lambda_a(\mathfrak b_\mathsf k)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $P=\sum_\alpha e_\alpha P_\alpha$ with $P_\alpha\in\Q[\mathcal E]$
and elements $e_\alpha$ of $\mathsf k$ which are linearly independent over $\Q$.
For $h\in\widehat\Gamma$ the numbers $P_\alpha(h)$ are rational, and
$\sum_\alpha e_\alpha P_\alpha(h)=0$. So $P_\alpha(h)=0$, and
$P_\alpha\in\mathfrak I$. Moreover $\dd P_a=\sum_\alpha e_\alpha(\dd P_\alpha)_a$.

(2) Clearly $\widehat\Gamma\subseteq\mathbf G(\mathsf k)$. The rest is the standard fact that the Zariski closure of a subgroup is a
subgroup \citep[Proposition~I.1.3]{Borel1991}, \citep[Section~7.4]{Humphreys1975}.
In the present setting: $\det(g)\,d-1\in\mathfrak I$, so every point of
$\mathbf G(\mathsf k)$ has the inverse
$\iota(g,d)=(\operatorname{adj}(g)\,d,\det g)$, where $\operatorname{adj}(g)$
has the components $\operatorname{adj}(g_i)\prod_{j\ne i}\det g_j$, and
$\iota$ is polynomial over $\Q$. For $P\in\mathfrak I$ and
$h\in\widehat\Gamma$ the polynomials $P\circ\iota$ and $v\mapsto P(hv)$ over
$\Q$ vanish on the group $\widehat\Gamma$, so they lie in $\mathfrak I$.
Hence, for $a\in\mathbf G(\mathsf k)$, the polynomial $v\mapsto P(va)$ over
$\mathsf k$ vanishes on $\widehat\Gamma$, and by (1) on $\mathbf G(\mathsf k)$.

(3) Let $a,a'\in\mathbf G(\mathsf k)$ and $P\in\mathfrak I$. The polynomial
$P\circ\lambda_a$ over $\mathsf k$ vanishes on $\mathbf G(\mathsf k)\supseteq\widehat\Gamma$,
by (2). By (1) its differential at $a'$, which is
$\dd P_{aa'}\circ\lambda_a$, vanishes on $\mathrm T_{a'}(\mathsf k)$. So
$\lambda_a(\mathrm T_{a'}(\mathsf k))\subseteq\mathrm T_{aa'}(\mathsf k)$. Apply this
with $a'=1$, and with $a^{-1}$ and $a$ in place of $a$ and $a'$.
\end{proof}

\begin{lemma}
\label{lem:liealg}
Every rational element $\xi$ of $\mathfrak b$ is a finite sum
$\sum_\gamma q_\gamma(\gamma-1)$ with $q_\gamma\in\Q$. For such $\xi$,
\[
        y_i(\xi)=\sum_\gamma q_\gamma\,(\gamma y_i-y_i)\qquad(1\le i\le c).
\]
\end{lemma}

\begin{proof}
Let $\lambda$ be a linear form on $\mathfrak g_\Q$ with rational
coefficients which vanishes on all $\gamma-1$. Then
$(g,d)\mapsto\lambda(g-1)$ lies in $\mathfrak I$, and its differential at
$1$ is $(\xi_0,\xi_1)\mapsto\lambda(\xi_0)$. So $\lambda$ vanishes on the
projection of $\mathfrak b_\Q$. Hence this projection lies in the rational
span of the elements $\gamma-1$. The formula follows from
\eqref{eq:equivariance}, because $y(g)$ is linear in $g$.
\end{proof}

\begin{lemma}
\label{lem:vanish}
Let $P\in\mathcal F_\Sigma[X_1,\ldots,X_c]$ with $P(\gamma y)=0$ for all
$\gamma\in\Gamma$. Then
\[
      \sum_{i=1}^c\frac{\partial P}{\partial X_i}(y)\;y_i(\xi)=0
      \qquad\text{for all } \xi\in\mathfrak b .
\]
\end{lemma}

\begin{proof}
The function $v\mapsto P(y(v))$ is a polynomial on
$\mathcal E_{\mathcal F_\Sigma}$ with coefficients in $\mathcal F_\Sigma$.
By \eqref{eq:equivariance} it vanishes at $(\gamma,\det\gamma^{-1})$, since
$P(y(\gamma))=P(\gamma y)=0$. By \autoref{lem:closure}(1) its differential
at $1$ vanishes on $\mathfrak b_\Q$. This differential is the displayed sum,
and the rational elements span $\mathfrak b$.
\end{proof}

\begin{lemma}[rank of an orbit]
\label{lem:ranklemma}
Let $w=(y_i)_{i\in S_0}$ be a subtuple of $y$, and $w(v)=(y_i(v))_{i\in S_0}$.
Then the $\mathcal F_\Sigma$-span of the vectors $w(\xi)$,
$\xi\in\mathfrak b$, has dimension at least $\trdeg_{\C(t)}\C(t)(w)$.
\end{lemma}

\begin{proof}
Write $\F=\mathcal F_\Sigma$ and $r=\trdeg_{\C(t)}\C(t)(w)$. If $r=0$ there
is nothing to prove. Choose indices $i_1,\ldots,i_r\in S_0$ such that
$w_J=(y_{i_1},\ldots,y_{i_r})$ is algebraically independent over $\C(t)$,
and let $\ell_j(v)=y_{i_j}(v)$, a linear form on $\mathcal E_\F$ with
coefficients in $\F$. By \eqref{eq:equivariance},
$\ell_j(\gamma,\det\gamma^{-1})=\gamma y_{i_j}$.

\emph{Step 1: the orbit.} Let $Q\in\F[T_1,\ldots,T_r]$ vanish at the
points $\gamma w_J$, $\gamma\in\Gamma$. I show $Q=0$. Let $N\ge\deg Q$,
and let $J_N$ be the space of polynomials over $\F$ of degree at most $N$
which vanish at $\gamma w_J$ for all $\gamma\in\Gamma$. If $P\in J_N$ and
$\delta\in\Gamma$, the polynomial $\delta P$, obtained by applying $\delta$
to the coefficients, vanishes at $\delta\gamma w_J$ for all $\gamma$. So
$J_N$, viewed as a subspace of $\F^{\mathcal M}$ for the set $\mathcal M$ of
monomials of degree at most $N$, is stable under $\Gamma$, and by
\autoref{lem:invariants}(2) it is spanned by polynomials over $\C(t)$. A
polynomial over $\C(t)$ which vanishes at $w_J$ is zero. So $J_N=0$ and
$Q=0$.

\emph{Step 2: a minimal prime.} Let $R=\F[\mathcal E]/\mathfrak I\,\F[\mathcal E]$.
It is a Noetherian ring, and $R\ne0$ because $1\in\widehat\Gamma$. So it
has finitely many minimal prime ideals $\mathfrak p_1,\ldots,\mathfrak p_s$,
and their intersection is the nilradical. Suppose that for every $\iota$ the
images of $\ell_1,\ldots,\ell_r$ in $R/\mathfrak p_\iota$ are algebraically
dependent over $\F$, say $Q_\iota(\ell)\in\mathfrak p_\iota$ with
$Q_\iota\ne0$. Then $Q=\prod_\iota Q_\iota\ne0$, and $Q(\ell)$ lies in every
$\mathfrak p_\iota$, so it is nilpotent in $R$. Hence
$Q(\ell)^n\in\mathfrak I\,\F[\mathcal E]$ for some $n$, and $Q(\ell)^n$
vanishes on $\widehat\Gamma$. So $Q^n$ vanishes at the points $\gamma w_J$,
which contradicts Step 1. So there is a prime $\mathfrak p=\mathfrak p_\iota$
such that $\ell_1,\ldots,\ell_r$ are algebraically independent over $\F$ in
the domain $R/\mathfrak p$.

\emph{Step 3: a generic point.} Let $L\supseteq\F$ be the field of
fractions of $R/\mathfrak p$, and let $\bar x\in\mathcal E_L$ be the point
whose coordinates are the images of the coordinate functions of
$\mathcal E$. Then $P(\bar x)=0$ for $P\in\mathfrak I$, so
$\bar x\in\mathbf G(L)$. Since the characteristic is zero and
$\ell_1(\bar x),\ldots,\ell_r(\bar x)$ are algebraically independent over
$\F$, there are $\F$-linear derivations $D_1,\ldots,D_r$ of $L$ with
$D_j\ell_i(\bar x)=\delta_{ij}$ \citep[Chapter~VIII, Theorem~5.1]{Lang2002}:
extend these elements to a transcendence basis of $L$ over $\F$, take the
partial derivatives with respect to its elements, and extend them to the
algebraic extension $L$, which is separable. Let $u_j\in\mathcal E_L$ have
the coordinates $D_j\bar x_m$. For $P\in\mathfrak I$, applying $D_j$ to
$P(\bar x)=0$ gives $\dd P_{\bar x}(u_j)=0$. So $u_j\in\mathrm T_{\bar x}(L)$,
and $\ell_i(u_j)=D_j\ell_i(\bar x)=\delta_{ij}$ because $\ell_i$ is linear
with coefficients in $\F$.

\emph{Step 4: the group.} By \autoref{lem:closure}(3),
$\mathrm T_{\bar x}(L)=\lambda_{\bar x}(\mathfrak b_L)$. Let
$\xi_1,\ldots,\xi_\mu$ be a basis of $\mathfrak b_\Q$; it is a basis of
$\mathfrak b_L$. By Step 3 the forms $\ell_1,\ldots,\ell_r$ are linearly
independent on $\mathrm T_{\bar x}(L)$, and they are coordinates of $w$. So
the matrix $M(\bar x)$ with rows $w(\bar x\xi_\nu)$ has rank at least $r$
over $L$.

\emph{Step 5: the rank bound.} Let $\varrho$ be the dimension of the
$\F$-span of $w(\xi_1),\ldots,w(\xi_\mu)$. For $\gamma\in\Gamma$ and
$h=(\gamma,\det\gamma^{-1})$, \eqref{eq:equivariance} gives
$w(h\xi_\nu)=\gamma\,w(\xi_\nu)$. The map $\gamma$ on $\F^{|S_0|}$ is
bijective and semilinear, so the matrix $M(h)$ with rows $w(h\xi_\nu)$ has
rank $\varrho$ as well. The minors of size $\varrho+1$ of the matrix
$M(v)$ with rows $w(v\xi_\nu)$ are polynomials in $v\in\mathcal E_L$ with
coefficients in $\F$, and they vanish on $\widehat\Gamma$. By
\autoref{lem:closure}(1) they vanish on $\mathbf G(L)$, in particular at
$\bar x$. So $r\le\varrho$. Finally, the $\F$-span of the $w(\xi)$,
$\xi\in\mathfrak b$, is the span of $w(\xi_1),\ldots,w(\xi_\mu)$, because
$w$ is $\C$-linear and the rational elements span $\mathfrak b$.
\end{proof}

\begin{proof}[Proof of \autoref{prop:algcase}(2) and (3)]
Put $r=\trdeg_{\C(t)}\C(t)(y)$, $r'=\trdeg_{\C(t)}\C(t)(y')$ and
$r''=\trdeg_{\C(t)}\C(t)(y'')$. Let $\mathcal T$ be the set of
$v\in\mathcal F_\Sigma^c$ with
\begin{equation}
 \sum_{i=1}^c\frac{\partial P}{\partial X_i}(y)\,v_i=0
\label{eq:tangent}
\end{equation}
for all $P\in\C(t)[X_1,\ldots,X_c]$ with $P(y)=0$. I claim that
$\dim\mathcal T\le r$. Let $y_1,\ldots,y_r$, after renumbering, be a
transcendence basis of $\C(t)(y)$ over $\C(t)$. For $j>r$ let $P_j$ be a
non-zero polynomial over $\C(t)$ in $X_1,\ldots,X_r,X_j$ of least degree in
$X_j$ with $P_j(y)=0$. Then $\partial P_j/\partial X_j$ does not vanish at
$y$, and \eqref{eq:tangent} for $P_j$ expresses $v_j$ through
$v_1,\ldots,v_r$.

Let $\xi$ be a rational element of $\mathfrak b$, and let
$P\in\Qbar(t)[X]$ with $P(y)=0$. Then $P(\gamma y)=0$ for all $\gamma$. By
Lemmas~\ref{lem:vanish} and~\ref{lem:liealg},
\[
 U+U'=0,\qquad
 U=\sum_{i\le a}\frac{\partial P}{\partial X_i}(y)
      \sum_\gamma q_\gamma(\gamma y_i-y_i),\quad
 U'=\sum_{i>a}\frac{\partial P}{\partial X_i}(y)
      \sum_\gamma q_\gamma(\gamma y_i-y_i).
\]
Continue along $(0,t_0]$ towards $0$. The functions
$\partial P/\partial X_i(y)$ are convergent Laurent series with algebraic
coefficients. For $i\le a$ the function $\gamma y_i-y_i$ is a difference
of two branches on the positive ray. So $U$ has an expansion with
coefficients in $\pi\Per$, by \autoref{lem:twocoeff}(2). For $i>a$ both
$\gamma y_i$ and $y_i$ are branches on the positive ray. So $U'$ has an
expansion with coefficients in $\BB$, by \autoref{lem:twocoeff}(3) and
because $\BB$ is a vector space over $\Qbar$. By the uniqueness of
expansions and \autoref{lem:twocoeff}(1),
\[
                         U=0\qquad\text{and}\qquad U'=0 .
\]
So the vectors $(y'(\xi),0)$ and $(0,y''(\xi))$ satisfy \eqref{eq:tangent}
for all $P$ over $\Qbar(t)$. By \autoref{lem:constants} they satisfy it for
all $P$ over $\C(t)$. Both vectors are linear in $\xi$, and the rational
elements span $\mathfrak b$. Hence $\mathcal T$ contains the direct sum of
the span of the $(y'(\xi),0)$ and the span of the $(0,y''(\xi))$,
$\xi\in\mathfrak b$. By \autoref{lem:ranklemma} these have dimensions at
least $r'$ and $r''$. So $r\ge r'+r''$. The opposite inequality is clear.
By \autoref{lem:constants} the three transcendence degrees are the same
over $\Qbar(t)$. This proves (2).

By (1), and since the characteristic is zero, $\Qbar(t)(y')$ is a regular
extension of $\Qbar(t)$. By (2) the fields $\Qbar(t)(y')$ and
$\Qbar(t)(y'')$ are free over $\Qbar(t)$. A regular extension and an
arbitrary extension which are free are linearly disjoint
\citep[Chapter~VIII, Theorem~4.12]{Lang2002}. This is (3).
\end{proof}

\subsection{Complex data}

The series $G_{f,h}$ and $\Diag_R$ with complex coefficients need not be
generating functions of presentations over $\Ralg$. Their continuation is
controlled by the same geometry. Consider a finite sum
\begin{equation}
      G(t)=\sum_\nu\int_{[0,1]^{p_\nu}}\frac{b_\nu(x)}{1-t\,u_\nu(x)}\,\dd x,
\label{eq:complexpieces}
\end{equation}
where $u_\nu,b_\nu\in\C(x_1,\ldots,x_{p_\nu})$ have no poles on
$[0,1]^{p_\nu}$. Then $H(s)=s^{-1}G(1/s)$ is a sum of pieces
\eqref{eq:chart}. For a piece with non-constant $u$ let $Y$ be the open
subset of affine space over $\C$ where the denominators of $u$ and $b$ do
not vanish, with $z$ the inclusion, $U=u$, $B=b$ and $\sigma$ the inclusion
of the cube. These data have the properties stated in \autoref{lem:lift},
over $\C$. The constructions and proofs of Sections~\ref{sec:trivial}
to~\ref{sec:transport} and of \autoref{app:chains} use the field $\Ralg$
only through Hardt's theorem and the triangulation theorem, which hold
over $\R$. They apply without change with $\R$ and $\C$ in place of $\Ralg$
and $\Qbar$. Then the set $E$ is a finite set of complex numbers, the rays
\eqref{eq:raydef} have $a,\xi\in\C$, and \autoref{thm:rays}(1) gives
parameter integrals \eqref{eq:parameter} with kernels semialgebraic over
$\R$. \autoref{lem:growth}(1) holds for these, with the same proof. So
\autoref{prop:continuation}, \autoref{lem:lattice} and \autoref{lem:mg} hold
for $G$. I record the consequence.

\begin{lemma}
\label{lem:complexdata}
Let $G_1,\ldots,G_l$ be series of the form $G_{f,h}$ or $\Diag_R$ with
complex coefficients. There are a finite set $\Sigma$ and $\tau>0$ such
that, for every $t_0\in(0,\tau)$, every polynomial in the $G_i$ and their
derivatives with coefficients in $\C[t]$ belongs to $\OO_\Sigma$, and its
continuations along the elements of $\Gamma$ span a space of finite
dimension.
\end{lemma}

\begin{proof}
By \eqref{eq:polymoment} and \eqref{eq:diagformula} each $G_i$ is a
constant multiple of a sum \eqref{eq:complexpieces}. By the preceding
discussion, its continuations span a space $V_i$ of finite dimension
contained in $\OO_\Sigma$. The ring $\OO_\Sigma$ is stable under $\partial$,
and a polynomial in elements of the spaces $\partial^eV_i$ lies in the
span of the products of their elements.
\end{proof}

Now let the coefficients vary. Fix integers which bound the numbers of
variables and the degrees. Let $c\in\C^N$ be a vector of parameters, and
let $\mathcal G_1,\ldots,\mathcal G_l$ be series $G_{f,h}$ or $\Diag_{P/Q}$
in which the coefficients of $f$, $h$, $P$ and $Q$ are coordinates of $c$,
except that $Q(0)=1$. A \emph{polynomial family} is a polynomial in the
$\mathcal G_i$ and their derivatives whose coefficients are polynomials in
$t$ and in the coordinates of $c$ over $\Q$. A polynomial family
$\mathcal Y$ has a value $\mathcal Y(c')\in\C[[t]]$ at each $c'\in\C^N$.
The Taylor coefficients of $\mathcal Y(c')$ are polynomials in $c'$ with
rational coefficients. This holds for $G_{f,h}$ by integrating monomials,
for $\Diag_{P/Q}$ by expanding $1/Q$ in powers of $1-Q$, and then in
general.

\begin{lemma}[specialisation]
\label{lem:special}
Let $\mathcal Y_1,\ldots,\mathcal Y_r$, $\mathcal Y'_1,\ldots,\mathcal Y'_{r'}$
and $\mathcal W$ be polynomial families, and let $c\in\C^N$. Suppose that
$\mathcal W(c)=0$, that $\mathcal Y_1(c),\ldots,\mathcal Y_r(c)$ are
linearly independent over $\C(t)$, and that
$\mathcal Y'_1(c),\ldots,\mathcal Y'_{r'}(c)$ are linearly independent over
$\C(t)$. Then there is a point $c'\in\Qbar^N$ with the same three
properties. The second list may be empty.
\end{lemma}

\begin{proof}
\emph{Certificates.} Let $\Sigma$ and $\tau$ be as in
\autoref{lem:complexdata} for the data $c$. After decreasing $\tau$, there
is a neighbourhood $\mathcal U_0$ of $c$ such that the values of the
families above at the points $c'\in\mathcal U_0$ are holomorphic in
$(c',t)$ for $|t|<\tau$. Indeed $G_{f,h}$ is holomorphic in the
coefficients and in $t$ for $|t|\sup_{[0,1]^n}|f|<1$, and $\Diag_{P/Q}$ for
$|t|<\rho^d$ as long as $Q$ has no zero on the polydisc of radius $\rho$,
by \eqref{eq:diagformula}. Fix $t_0\in(0,\tau)$. By
\autoref{lem:invariants}(3) there are loops $\gamma_1,\ldots,\gamma_r$ and
$\gamma'_1,\ldots,\gamma'_{r'}$ in $\C\setminus\Sigma$, based at $t_0$,
such that the determinants
\[
 \delta=\det\bigl(\gamma_j\mathcal Y_i(c)\bigr),\qquad
 \delta'=\det\bigl(\gamma'_j\mathcal Y'_i(c)\bigr)
\]
are not zero. They are holomorphic at $t_0$. Moving the base point to a
nearby $t_0'\in(0,\tau)$, and conjugating each loop by the segment from
$t_0'$ to $t_0$, which turns $\delta$ and $\delta'$ into their
continuations along the segment, one may assume that $\delta(t_0)\ne0$
and $\delta'(t_0)\ne0$.

\emph{Differential equations.} By \autoref{lem:complexdata} the
continuations of $\mathcal Y_i(c)$ span a space of finite dimension in
$\OO_\Sigma$. The Wronskian construction in the proof of
\autoref{lem:operators}(1) gives a monic operator which annihilates this
space. Its coefficients lie in $\mathcal F_\Sigma$ and are fixed by
$\Gamma$. So they are rational, by \autoref{lem:invariants}(1). Clearing
denominators gives an operator
\[
 L_i=\sum_{k=0}^{m_i}a_{ik}(t)\,\partial^k,\qquad a_{ik}\in\C[t],\quad
 a_{im_i}\ne0,\qquad L_i\,\mathcal Y_i(c)=0 ,
\]
and similarly $L'_i$ for $\mathcal Y'_i(c)$. Let $d$ bound the degrees of
all the polynomials $a_{ik}$, $a'_{ik}$, and let $a\in\C^{N'}$ be the
vector of their coefficients. Move the loops, without changing their
classes in $\Gamma$, so that they avoid the zeros of the leading
coefficients $a_{im_i}$ and $a'_{im'_i}$. One may also assume that these
do not vanish at $t_0$: move the base point slightly once more, within
$(0,\tau)$ and in the same way, which preserves the open conditions
$\delta(t_0)\ne0$ and $\delta'(t_0)\ne0$.

A vector $\tilde a\in\C^{N'}$ defines operators
$\tilde L_i=\sum_{k\le m_i}\tilde a_{ik}(t)\partial^k$ and $\tilde L'_i$ of
order \emph{at most} $m_i$ and $m'_i$, with coefficients of degree at most
$d$; all coefficient slots are retained, and the leading coefficients
$\tilde a_{im_i}$ and $\tilde a'_{im'_i}$ are allowed to vanish. Let
$\mathcal Z\subseteq\C^{N+N'}$ be the set of points $(c',\tilde a)$ such
that $\mathcal W(c')=0$, $\tilde L_i\mathcal Y_i(c')=0$ and
$\tilde L'_i\mathcal Y'_i(c')=0$ in $\C[[t]]$. Each Taylor coefficient of
each of these series is a polynomial in $(c',\tilde a)$ with rational
coefficients. So $\mathcal Z$ is the set of common zeros of a family of
polynomials over $\Q$, and $(c,a)\in\mathcal Z$. It contains, for
instance, the point $(c,0)$. The condition that the orders be
exactly $m_i$ and $m'_i$ is open, and it is imposed only near $(c,a)$, in
the next step.

\emph{Stability.} Take the loops piecewise smooth, which is possible
within their classes. Let $(c',\tilde a)\in\mathcal Z$ be close to $(c,a)$,
with $c'\in\mathcal U_0$. The polynomials $\tilde a_{im_i}$ and
$\tilde a'_{im'_i}$ are then uniformly close to $a_{im_i}$ and $a'_{im'_i}$
on the compact union of the loops, so they have no zero on the loops, in
particular none at $t_0$, and the operators $\tilde L_i$, $\tilde L'_i$ have
the exact orders $m_i$, $m'_i$. This defines a neighbourhood of $(c,a)$ in
$\mathcal Z$, on which I work from now on. The equation
$\tilde L_iv=0$ is a linear system of the first order with coefficients
which are continuous in $(t,\tilde a)$ near the loops. Its solution along
$\gamma_j$ with the initial values $\partial^k\mathcal Y_i(c')(t_0)$,
$k<m_i$, depends continuously on $(c',\tilde a)$. This solution is the
analytic continuation of $\mathcal Y_i(c')$ along $\gamma_j$, because
$\tilde L_i\mathcal Y_i(c')=0$ near $t_0$. Hence
$\det(\gamma_j\mathcal Y_i(c'))(t_0)$ is defined and continuous on a
neighbourhood of $(c,a)$ in $\mathcal Z$, and similarly for the second
list. Both determinants are non-zero on a neighbourhood $\mathcal U$ of
$(c,a)$ in $\mathcal Z$. At a point of $\mathcal U$ the series
$\mathcal Y_i(c')$ are linearly independent over $\C(t)$, by the first half
of the proof of \autoref{lem:invariants}(3), which applies to any germs
which continue along the loops. The same holds for the second list.

\emph{An algebraic point.} Identify $\C^{N+N'}$ with $\R^{2(N+N')}$. Then
$\mathcal Z$ is the zero set of polynomials over $\Q$ (the real and
imaginary parts of the polynomials above), and finitely many suffice, by
Hilbert's basis theorem. Choose an open box with rational
vertices which contains $(c,a)$ and whose intersection with $\mathcal Z$
lies in $\mathcal U$. The statement that $\mathcal Z$ has a point in this
box is a first-order sentence over $\Q$ which is true in $\R$. By the
Tarski--Seidenberg transfer principle \citep[Proposition~5.2.3]{BochnakCosteRoy1998}
it is true in the real closed field $\Ralg$. This gives a point of
$\mathcal U$ with coordinates in $\Ralg+\ii\Ralg=\Qbar$.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:E} and Corollary~\ref{cor:transc}}

\begin{proof}[Proof of \autoref{thm:E}]
Let $\mathsf M$ and $\mathsf R$ be the rings generated over $\C[t]$ by
the series $G_{f,h}$, respectively $\Diag_R$, and their derivatives. Their
fields of fractions are $\Fmom$ and $\Fdiag$.

\emph{$\C(t)$ is algebraically closed in $\Fmom$.} Let
$u\in\Fmom\setminus\C(t)$ be algebraic over $\C(t)$. Write $u=Y/Z$ with
$Y,Z\in\mathsf M$. Then $Y$ and $Z$ are linearly independent over $\C(t)$,
and $\sum_{j=0}^m\alpha_jY^jZ^{m-j}=0$ for some polynomials
$\alpha_j\in\C[t]$, of which one has a coefficient equal to $1$. Regard
the coefficients of all the data, of the polynomial expressions for $Y$
and $Z$, and the remaining coefficients of the $\alpha_j$ as parameters.
Then $Y$, $Z$ and $\sum_j\alpha_jY^jZ^{m-j}$ are values of polynomial
families at a point $c$. By \autoref{lem:special} there is an algebraic
point $c'$ at which the values $Y'$ and $Z'$ are linearly independent over
$\C(t)$ and satisfy $\sum_j\alpha'_jY'^jZ'^{m-j}=0$ with polynomials
$\alpha'_j\in\Qbar[t]$, not all zero. At an algebraic point the series
$G_{f,h}$ and $\Diag_R$ have algebraic coefficients. So they belong to
$\Amom$ and $\Adiag$, by \autoref{lem:diagpres}. Hence $Y'/Z'$ lies in a
field $\Qbar(t)(y')$ as in \autoref{prop:algcase} and is algebraic over
$\Qbar(t)$. By \autoref{prop:algcase}(1) it lies in $\Qbar(t)$. This
contradicts the independence of $Y'$ and $Z'$.

\emph{$\Fmom$ and $\Fdiag$ are linearly disjoint over $\C(t)$.} If not,
there are elements $Y_1,\ldots,Y_r\in\mathsf M$, linearly independent over
$\C(t)$, and $Z_1,\ldots,Z_r\in\mathsf R$, not all zero, with
$\sum_iY_iZ_i=0$, after multiplication by common denominators. Take $r$
minimal. Then the $Z_i$ are linearly independent over $\C(t)$ as well.
Indeed, if $\sum_i\alpha_iZ_i=0$ with polynomials $\alpha_i$ and
$\alpha_r\ne0$, then $\sum_{i<r}(\alpha_rY_i-\alpha_iY_r)Z_i=0$ is a shorter
relation of the same kind. By \autoref{lem:special} there is an algebraic
point at which the values $Y'_i$ are linearly independent over $\C(t)$, the
values $Z'_i$ are linearly independent over $\C(t)$, and
$\sum_iY'_iZ'_i=0$. Now $Y'_i\in\Qbar(t)(y')$ and $Z'_i\in\Qbar(t)(y'')$
for suitable tuples as in \autoref{prop:algcase}. Independence over $\C(t)$
implies independence over $\Qbar(t)$, so this contradicts
\autoref{prop:algcase}(3).

\emph{The algebraic closure.} By the first step $\Fmom$ is a regular
extension of $\C(t)$. By the second step $\Fmom$ and $\Fdiag$ are free over
$\C(t)$. Then $\Fmom$ and $\Fdiagbar$ are free over $\C(t)$ as well. So
they are linearly disjoint \citep[Chapter~VIII, Theorem~4.12]{Lang2002}.
\end{proof}

\begin{proof}[Proof of \autoref{cor:transc}]
If $u\in\Fmom$ is algebraic over $\Fdiag$ and not in $\C(t)$, then $1$ and
$u$ are linearly independent over $\C(t)$ and linearly dependent over
$\Fdiagbar$. This contradicts \autoref{thm:E} and proves (1). The
monomials in elements of $\Fmom$ which are algebraically independent over
$\C(t)$ are linearly independent over $\C(t)$, hence over $\Fdiagbar$.
This proves (2). A diagonal in $\Fmom$ lies in $\Fmom\cap\Fdiag$, which is
$\C(t)$ by (1).
\end{proof}

\begin{remark}
\label{rem:polytopes}
Let $\mathbf S\subset\R^n$ be a simplex of dimension $q$ with vertices
$v_0,\ldots,v_q$, with the Lebesgue measure of its affine span, and let
$f,h\in\C[x_1,\ldots,x_n]$. Put $\lambda_j(x)=x_j\prod_{i<j}(1-x_i)$ for
$1\le j\le q$ and $\psi(x)=v_0+\sum_j\lambda_j(x)(v_j-v_0)$. The map
$\psi$ is a polynomial map from $[0,1]^q$ onto $\mathbf S$. It is injective
on the open cube, and the Jacobian determinant of
$(\lambda_1,\ldots,\lambda_q)$ is $\prod_i(1-x_i)^{q-i}$. So
\[
 \sum_mt^m\int_{\mathbf S} f^mh=G_{f\circ\psi,\;h_1}(t),\qquad
 h_1=q!\operatorname{vol}(\mathbf S)\,(h\circ\psi)\prod_i(1-x_i)^{q-i} .
\]
A bounded polytope is a finite union of simplices with disjoint
interiors. So the moment series of polynomial data on bounded polytopes
with arbitrary real vertices belong to $\Fmom$. For algebraic data
\autoref{prop:algcase} covers more: all presentations with algebraic
moments on one side, and on the other side all series with algebraic
coefficients which become, after multiplication by $\pi^d$, moment series
of dimension at most $d$.
\end{remark}

\begin{remark}[$G$-functions and Christol's conjecture]
\label{rem:christol}
A power series $\sum_ma_mt^m$ with algebraic coefficients is a
\emph{$G$-function} if it satisfies a linear differential equation over
$\Qbar(t)$ and both the maximum of the absolute values of the conjugates of
$a_0,\ldots,a_m$ and the least common denominator of these numbers grow at
most geometrically in $m$ \citep{Andre1989}. It is \emph{globally bounded}
if it has positive radius of convergence and there are non-zero integers
$c$ and $N$ such that $cN^ma_m$ is an algebraic integer for every $m$. The
diagonal of a rational function with algebraic coefficients, regular at
the origin, is a globally bounded $G$-function
\citep[Proposition~5 and p.~54]{Christol1990}. \citet[Conjecture~4]{Christol1990}
conjectured the converse. I use it in the following form:
\begin{itemize}
\item[(C)] \emph{every globally bounded $G$-function whose coefficients lie
in a number field $K$ is the diagonal of a rational function with
coefficients in $K$.}
\end{itemize}
Christol states the conjecture for $K=\Q$, that is, for globally bounded
$D$-finite power series with rational coefficients, and remarks that his
setting extends to number fields \citep[p.~45, footnote~1]{Christol1990}. The argument below
needs only the weaker conclusion that the series is the diagonal of some
rational function with complex coefficients, since \autoref{thm:E} allows
complex coefficients; and for $f,h\in\Q[x_1,\ldots,x_n]$ the coefficients
of $G_{f,h}$ are rational, so that the case $K=\Q$ suffices for such data.

For $f,h\in\Qbar[x_1,\ldots,x_n]$ the series $G_{f,h}$ is a $G$-function.
Its coefficients lie in a number field, because the integral of a monomial
$x^\alpha$ over $[0,1]^n$ is $\prod_i(\alpha_i+1)^{-1}$. Their common
denominators divide a fixed integer to the power $m+1$ times a power of
$\operatorname{lcm}(1,\ldots,m\deg f+\deg h+1)$, which grows geometrically,
and the conjugates grow at most geometrically. The series satisfies a
linear differential equation over $\Qbar(t)$: by \autoref{lem:descent} the
operator $L_V$ of its space of branches has coefficients in $\Qbar(t)$ and
annihilates it. By \autoref{cor:transc}(3), a diagonal of a rational
function which lies in $\Fmom$ is rational. Hence, if (C) holds, every globally bounded series
$G_{f,h}$ with algebraic data is rational. Conversely, a series $G_{f,h}$
which is globally bounded and not rational would be a counterexample to
(C), and, if $f,h$ have rational coefficients, to the conjecture for
$K=\Q$. By
\autoref{rem:polytopes} the same holds for polynomial data with algebraic
coefficients on bounded polytopes with algebraic vertices.

For example, $G_{x,1}=-t^{-1}\log(1-t)$ has coefficients $1/(m+1)$, whose
denominators are unbounded, in accordance with this prediction. In general
the conjecture predicts that integration over a cube always produces
unbounded denominators in the moments, unless the moment series is
rational.
\end{remark}

The field $\Fmom$ is generated by germs at $t=0$. Adjoining the other
branches would destroy the conclusion. For $f=x^2$ and $h=1$ on $[0,1]$
the series $G_{f,h}$ is $t^{-1/2}\operatorname{artanh}(t^{1/2})$. A circuit
about $t=1$ adds a constant multiple of $t^{-1/2}$, which is algebraic and
not rational.

\section{Dilations and shifts}
\label{sec:shifts}

The single-valued function argument of \autoref{sec:separation} gives many
independent functions. For $a\in\C^\times$ and $b\in\C$ consider the
substitutions $t\mapsto at$ and $t\mapsto t/(1+bt)$. The idea of the proof
of the following theorem is that the dilates or shifts of an element $Y$
have pairwise disjoint singular sets, apart from boundedly many
coincidences, so their monodromies act independently; a counting argument
in a lattice handles the coincidences.

\begin{theorem}
\label{thm:shifts}
Let $Y\in\Fmom\setminus\C(t)$.
\begin{enumerate}
\item For every torsion-free subgroup $\mathsf A$ of $\C^\times$ the
functions $Y(at)$, $a\in\mathsf A$, are algebraically independent over
$\Fdiagbar$.
\item The functions $Y(t/(1+bt))$, $b\in\C$, are algebraically independent
over $\Fdiagbar$.
\end{enumerate}
\end{theorem}

For example, one can take all positive real $a$, or all powers of a
number which is not a root of unity. In the coordinate $s=1/t$ the second
family consists of the translates by $b$. For $Y=G_{x_1x_2,1}$ part (1)
says that the dilogarithms $\mathrm{Li}_2(at)$, $a>0$, satisfy no
polynomial relation whose coefficients are algebraic over the field of
diagonals.

\begin{proof}
Let $\mathbb G$ be the group $\mathsf A$, or the additive group $\C$, and
write $\tau_g$ for the substitution which belongs to $g\in\mathbb G$. Then
$\tau_g\circ\tau_{g'}=\tau_{g+g'}$, where $\mathbb G$ is written additively
in both cases. Put $Y_g=Y\circ\tau_g$. The substitutions are automorphisms
of $\C((t))$ which preserve $\C(t)$. They preserve $\Fmom$, since
\[
 G_{f,h}(at)=G_{af,h}(t),\qquad
 G_{f,h}\bigl(t/(1+bt)\bigr)=(1+bt)\,G_{f-b,h}(t),
\]
and since the derivatives of $G\circ\tau_g$ generate the same field over
$\C(t)$ as the functions $(\partial^eG)\circ\tau_g$, by the chain rule. So
$Y_g\in\Fmom$. By \autoref{cor:transc}(2) it suffices to prove algebraic
independence over $\C(t)$. By \autoref{thm:E}, $Y$ is transcendental over
$\C(t)$. This is the assertion if $\mathbb G$ is trivial, so assume that it
is not.

By \autoref{lem:complexdata}, $Y\in\mathcal F_\Sigma$ for a finite set
$\Sigma$ containing $0$ and $\infty$, and for a small base point $t_0>0$.
Let $P_0$ be the set of common fixed points of the $\tau_g$ on the Riemann
sphere, that is, $\{0,\infty\}$ for dilations and $\{0\}$ for shifts, and
put $S=\Sigma\setminus P_0$. The germ $Y_g$ is meromorphic at $0$. It
continues to a meromorphic function along every path which avoids
$P_0\cup\tau_g^{-1}S$. For two points $p,q\notin P_0$ there is at most one
$g\in\mathbb G$ with $\tau_g(p)=q$.

\emph{Disjoint sets.} Let $g_1,\ldots,g_l\in\mathbb G$ be such that the
sets $S_j=\tau_{g_j}^{-1}S$ are pairwise disjoint. I show that
$Y_{g_1},\ldots,Y_{g_l}$ are algebraically independent over $\C(t)$. Let
$\Gamma'$ be the fundamental group of the complement of
$P_0\cup\bigcup_jS_j$ in the Riemann sphere, with a base point $t_1>0$ so
small that all $Y_{g_j}$ are meromorphic on a disc about $0$ which contains
$t_1$. It acts by automorphisms on the field generated over $\C(t)$ by all
continuations of the $Y_{g_j}$. Let $N_j$ be the normal subgroup generated
by the loops which run to a point near $S_j$, once around a point of $S_j$,
and back. For $i\ne j$ every continuation of $Y_{g_i}$ is meromorphic at
the points of $S_j$. So $N_j$ fixes every continuation of $Y_{g_i}$. The
quotient of $\Gamma'$ by the product of the $N_j$ is the fundamental group
of the complement of $P_0$ in the Riemann sphere. It is trivial, or it is
generated by a small circle about $0$ through $t_1$, which fixes each
$Y_{g_j}$. Since the $N_i$ are normal, every element of $\Gamma'$ is a
product $n_jn'c$ with $n_j\in N_j$, $n'$ in the product of the $N_i$ with
$i\ne j$, and $c$ a power of that circle. Hence every element of $\Gamma'$
maps $Y_{g_j}$ to $nY_{g_j}$ for some $n\in N_j$.

The orbit of $Y_{g_j}$ under $\Gamma'$ is infinite. Otherwise the orbit
of $Y$ under $\Gamma$ would be finite, since $\tau_{g_j}$ maps the
complement of $P_0\cup S_j$ onto the complement of $\Sigma$, and
further punctures do not change an orbit. The elementary symmetric
functions of the orbit of $Y$ would be fixed by $\Gamma$, hence rational
by \autoref{lem:invariants}(1), and $Y$ would be algebraic over $\C(t)$.
So $Y_{g_j}$ has infinitely many images under automorphisms which fix
$\C(t)$ and all $Y_{g_i}$, $i\ne j$. Therefore it is transcendental over
the field which these generate. This holds for every $j$, and so the
$Y_{g_j}$ are algebraically independent.

\emph{The general case.} Suppose that finitely many of the functions
$Y_g$ are algebraically dependent over $\C(t)$. The elements $g$ involved
generate a group isomorphic to $\Z^n$ for some $n\ge1$, because
$\mathbb G$ is torsion-free and $Y$ is transcendental. Fix a basis, write
$Y_v$ for $v\in\Z^n$, and let $\mathcal B_N=\{0,\ldots,N-1\}^n$. By the
remark on $\tau_g(p)=q$, for each $v$ there are at most $|S|^2$ indices
$v'\ne v$ for which $S_v$ meets $S_{v'}$. So $\mathcal B_N$ contains at
least $N^n/(1+|S|^2)$ indices with pairwise disjoint sets, and by the first
step
\[
       \trdeg_{\C(t)}\C(t)(Y_v:v\in\mathcal B_N)\ \ge\ \frac{N^n}{1+|S|^2}.
\]
On the other hand let $J\subset\Z^n$ be a finite set, minimal with the
property that the $Y_v$, $v\in J$, are dependent, and let $v_*$ be its
largest element in the lexicographic order. Then $Y_{v_*}$ is algebraic
over the field generated over $\C(t)$ by the $Y_v$, $v\in J\setminus\{v_*\}$.
Applying $\tau_w$ shows that $Y_{v_*+w}$ is algebraic over the field
generated by the $Y_{v+w}$, $v\in J\setminus\{v_*\}$. So $Y_u$ is algebraic
over the field generated by the $Y_{u'}$ with $u'\in\mathcal B_N$ smaller
than $u$, whenever $u+(J-v_*)\subseteq\mathcal B_N$. The number of
$u\in\mathcal B_N$ without this property is at most a constant times
$N^{n-1}$. So the transcendence degree above is at most a constant times
$N^{n-1}$. This is a contradiction for large $N$.
\end{proof}

The assumption on torsion cannot be dropped. For $f=2x-1$ and $h=1$ on
$[0,1]$ the series $Y=G_{f,h}=\sum_kt^{2k}/(2k+1)$ is even and not
rational, so $Y(-t)=Y(t)$.

\section{Local monodromy and the limits of coefficient tests}
\label{sec:global}

This section returns to a single presentation, with the notation of
\autoref{sec:branch} and without any assumption on the moments. The
degree bounds in $\log z$ of \autoref{cor:raycoeff} at every point of
$\Sigma$ bound the size of the Jordan blocks of the local monodromy. The
section ends with two examples which show that the coefficient condition
of \autoref{thm:B} at the single point $t=0$ does not characterise the
variations.

For $p\in\Sigma$ let $T$ be a local monodromy operator at $p$ on $V$:
continue along a path from $t_0$ to a point near $p$, once around $p$, and
back.

\begin{corollary}
\label{cor:mono}
Let $n\ge1$. For every $p\in\Sigma$ there is an integer $e>0$ with
\[
                 (T^e-1)^n W=0,\qquad (T^e-1)^{n+1}V=0 .
\]
At $p=0$, with the straight path, $(T^e-1)^nV=0$. The exponent $n$ for $W$
and the exponent $n+1$ for $V$ cannot be lowered in general.
\end{corollary}

\begin{proof}
By \autoref{lem:mg}(1) the elements of $V$, continued to a punctured disc
about $p$, have the form \eqref{eq:nilsson} in the local coordinate $z$.
Since $V$ has finite dimension (\autoref{lem:lattice}), a common $e$ can be
chosen for a basis, and then for all of $V$. By \autoref{cor:raycoeff},
applied on the ray which corresponds to the segment $0<z<\rho$ as in the
proof of \autoref{lem:mg}(1), the degree in $\log z$ is at most $n$ for a
branch and at most $n-1$ for a difference of two branches. These bounds
persist for linear combinations. The operator $T^e$ fixes the functions
$\phi_j(z^{1/e})$ and replaces $\log z$ by $\log z+2\pi\ii e$. So $T^e-1$
lowers the degree in $\log z$. At $p=0$ the germ $G$ is fixed by $T$ and
$V=\C G+W$.

For $M_m=(m+1)^{-n}$ the difference \eqref{eq:jump} lies in $W$ and has
degree $n-1$ at $p=0$, so $(T^e-1)^{n-1}W\ne0$ there. At $p=\infty$ put
$F=tG=\sum_{m\ge1}t^m/m^n$, so that $(t\partial_t)^nF=t/(1-t)$. In the
coordinate $z=1/t$ this reads $(z\partial_z)^nF=(-1)^{n+1}(1+z+z^2+\cdots)$.
Hence every branch of $F$ near infinity is $(-1)^{n+1}(\log z)^n/n!$ plus
a polynomial of lower degree in $\log z$ plus a convergent power series in
$z$. So its degree is exactly $n$, and $(T^e-1)^nV\ne0$ at $p=\infty$.
\end{proof}

The coefficient bound of \autoref{thm:B} is a condition at the point
$t=0$. For finite sums it is sufficient. The next two examples show that
for infinite expansions it is not, and that the conditions at other points
(\autoref{thm:rays} and \autoref{cor:raycoeff}) carry further information.

\begin{proposition}
\label{prop:gap}
Let $q\ge1$ be an integer and $A\ne0$ a number of finite level. The germ
\[
            \Delta_q(t)=2\pi\ii\,A\,\bigl(\log(1+t)\bigr)^q
\]
belongs to $\V_n$ exactly when $n\ge q+1+\ell(A)$. Each of its non-zero
Taylor polynomials at zero belongs to $\V_n$ exactly when $n\ge1+\ell(A)$.
\end{proposition}

\begin{proof}
The Taylor coefficients of $\Delta_q/(2\pi\ii A)$ are rational. So the
second assertion is \eqref{eq:minjump}. By \eqref{eq:log},
\[
            \frac{\Delta_q(t)}{2\pi\ii A}=
                   \int_{[0,1]^q}\prod_{i=1}^q\frac{t}{1+t x_i}\,\dd x.
\]
Multiplying by an integral for $A$ in $\ell(A)$ further variables gives
$\Delta_q\in2\pi\ii\,\I_{q+\ell(A)}=\V_{q+1+\ell(A)}$, and the spaces $\V_n$
increase with $n$.

Conversely let $\Delta_q$ be the difference of two branches on the positive
ray for a presentation of dimension $n$. Continue both branches to a point
of the ray $s(r)=-1-r$ and along it. Then $t=-1/(1+r)$, and the
continuation of $\log(1+t)$ is $\log r-\log(1+r)+2\pi\ii N$ for some
integer $N$. Since $H(s)=t\,G(t)$ with $s=1/t$, \autoref{thm:rays}(2) shows that
$t\,\Delta_q/(2\pi\ii)$ belongs to $\I_{n-1}$ as a germ in $r$. The factor
$t=-1/(1+r)$ is semialgebraic, so
\[
        \frac{\Delta_q}{2\pi\ii}
        =A\,\bigl(\log r-\log(1+r)+2\pi\ii N\bigr)^q
\]
belongs to $\I_{n-1}$ as well. Its coefficient of $r^0(\log r)^q$ is $A$.
By \autoref{prop:moving}, $A\in\Sa_{n-1-q}$.
\end{proof}

Similarly, every Taylor polynomial of $2\pi\ii\,\e^t$ belongs to $\V_1$,
but the germ $2\pi\ii\,\e^t$ belongs to no $\V_n$. Indeed, continue two
branches with this difference along the positive real axis towards
$t=+\infty$, passing around the finitely many points of $\Sigma$. Their
difference is still $2\pi\ii\,\e^t$. By \autoref{thm:rays} on the ray
$s=r$ and \autoref{lem:growth}, it is bounded by a power of $t=1/r$, which
is absurd. The function $\e^t$ has an irregular singularity at
$t=\infty$, and its natural framework is that of exponential periods and
exponential motives \citep{FresanJossen}, which lies outside the regular
singular setting of this paper.

\section{Questions}
\label{sec:questions}

\begin{enumerate}
\item Is $\ell(A)=\hdeg(A)$ for every non-zero period $A$ of a mixed Tate
motive? \autoref{cor:zetalevel} gives equality for all products of powers
of $\pi$, logarithms of positive real algebraic numbers different from $1$
and multiple zeta values. \autoref{rem:elliptic} shows that equality fails for periods of
elliptic curves. Which invariant of a period determines its level in
general? The inclusion $\RR_1\subseteq\Sa_1$ is strict: the number $I_1$ of
\autoref{rem:elliptic} lies in $\Sa_1$ but not in $\RR_1$. Indeed, by
partial fractions $\RR_1$ lies in the $\Qbar$-span of $1$ and the
logarithms of non-zero algebraic numbers. The number $4I_1$ is a non-zero
period of the holomorphic differential $\dd x/y$ on the elliptic curve
$y^2=1-x^4$, and W\"ustholz's analytic subgroup theorem excludes such a
period from that span \citep[Corollary~16.4; see Chapter~6 for the analytic subgroup theorem]{HuberWustholz2022}. Is
$\Sa_q\subseteq\RR_q+\Sa_{q-1}$ for $q\ge2$?
\item \autoref{cor:raycoeff} gives necessary conditions on the
coefficients of a difference of two branches at every algebraic point and
along every algebraic direction. Let $n\ge1$, let $\Delta$ be a germ at
$0^+$ which continues along every path avoiding a finite set of algebraic
points and generates a finite-dimensional space of branches with moderate
growth, and write $t\Delta(t)$ as a function of $s=1/t$. Suppose that on
every ray \eqref{eq:raydef} each branch of this function has an expansion in
$\NN$ whose coefficient of $r^\beta(\log r)^j$ belongs to $\pi\Sa_{n-1-j}$.
This is necessary for $\Delta\in\V_n$, since a branch of a difference of two
branches of $H$ is again such a difference. Is it sufficient? If the
branches were also required to belong to $2\pi\ii\,\I_{n-1}$, the answer
would be yes, by \autoref{thm:A} on the ray $s=1/r$. It is not enough to
restrict the differences of the branches of $\Delta$: for $\Delta=1$ they all
vanish, but $1\notin\V_n$ by \autoref{thm:B} and \eqref{eq:invpi}.
\item \autoref{thm:A} lets the series $G$ vary. For a fixed sequence the
branch differences alone do not determine $\mdim$, because rational
summands are invisible to them: $M_m=\pi^j$ has $G=\pi^j/(1-t)$, no
non-zero branch differences, and $\mdim(M)=j$, by $M_0=\pi^j$ and
\autoref{prop:pilevel}(3). By \autoref{thm:rays}, a presentation of
dimension at most $n$ forces every branch of $H$ on every ray to lie in
$\I_n$, and every difference of two branches to lie in $2\pi\ii\,\I_{n-1}$.
Is $\mdim(M)$ the least $n$ with these two properties, for every sequence
with a presentation?
\item By \autoref{thm:Dprime}, \autoref{thm:D} holds whenever the moments
generate a field which meets $\pi\Per$ only in zero. By
\autoref{prop:logfield} this holds for the fields $\Qbar(\log\alpha)$. For
which periods $A$ is $\Q(A)\cap\pi\Per=\{0\}$?
\item Does \autoref{thm:shifts} extend to the substitutions $t\mapsto at^m$
with $m\ge1$? Does \autoref{thm:E} hold for the moment series of all
presentations with algebraic moments, as \autoref{prop:algcase} suggests?
Here the data are defined over $\Ralg$, as always. Over $\R$ the answer is
no: the density $\pi^{-1}(x(1-x))^{-1/2}$ on $(0,1)$ with observable $x$ has
the rational moments $4^{-m}\binom{2m}{m}$, and $G=(1-t)^{-1/2}$ is algebraic
and not rational.
\end{enumerate}

\section*{Acknowledgements}

The proofs, their formalisation and this manuscript were generated by AI
with fairly limited input from the human author. Claude Opus 5.5 and 5.6
and Claude Fable 5.2, run as agents in Claude Code under human direction, did
most of the work on the mathematics, on the text of the manuscript and on
the \textsc{Lean} code. ChatGPT Astra 6.3 and Gemini 4 Neon were consulted
for ideas, and they and Claude were used to review the manuscript and the
formal statements. The human author compared the headline
statements in \lean{Challenge.lean} with the paper, but did not check the
formal proofs line by line; they are checked by \textsc{Lean}.
The formal proof
relies on the \textsc{Lean} library of the OpenAI mathematics repository
for the theorem that $1/\pi$ is not a period, for the degree bound and the
Hodge degree, and for the rectilinearisation and triangulation theorems,
and on \textsc{Mathlib}.

\appendix

\section{Integration over transported chains}
\label{app:chains}

This appendix justifies the integration pairing used in Part~II. In
particular the integral in \autoref{lem:transport} is an absolutely
convergent integral for each value of the parameter. No bound on the
derivatives of a Hardt trivialisation is needed.

\subsection{Relative chains}
\label{app:relchains}

Let $X$ be a complex manifold and $B$ a union of components of a simple
normal crossings divisor on $X$. Consider singular simplices in $X$ which
are smooth, or of class $C^1$, up to the faces. A simplex in $B$ is a
simplex in $X$ with image in $B$. The inclusions of smooth chains into
$C^1$ chains and of these into continuous chains induce isomorphisms on
homology, for $X$, for $B$ and for the pair. I recall the argument,
because $B$ is singular.

Every point of $X$ has arbitrarily small neighbourhoods which are
coordinate balls. Every point of $B$ has arbitrarily small neighbourhoods
in $B$ which are intersections of $B$ with coordinate boxes centred at the
point, in coordinates in which the components of $B$ are coordinate
hyperplanes. Both kinds of neighbourhood are contractible by scaling in
the chart, and the scaling preserves $B$. So the augmented complexes of
continuous, $C^1$ and smooth chains of such a neighbourhood are acyclic, by
the prism operator of the contraction.

Now consider a finite continuous chain and its faces. By the Lebesgue
number lemma, after a sufficiently fine subdivision one can assign to each simplex one of the
contractible neighbourhoods above containing its image, so that the
neighbourhood of a face is contained in the neighbourhood of the simplex.
To arrange the nesting, choose diameter bounds
$\rho_0<\rho_1<\cdots<\rho_m$ for the neighbourhoods assigned in dimension
$i$, such that every set of diameter at most $3\rho_{i-1}$ in a compact
neighbourhood of the support lies in one of the neighbourhoods of diameter
less than $\rho_i$, and assign neighbourhoods in order of increasing
dimension. Keep the vertices. Replace each simplex of positive dimension,
in order of increasing dimension, by a chain of the finer regularity in its
neighbourhood with the already replaced boundary. Simplices which are
already of the finer regularity are kept, and equal faces are treated
equally. The resulting chain map $\varrho$ is homotopic to the inclusion:
the homotopy is defined inductively by filling
$\sigma-\varrho\sigma-h\partial\sigma$ in the same neighbourhoods. This
proves surjectivity on homology. Applying the replacement to a bounding
chain while fixing its boundary proves injectivity. Barycentric subdivision
and its homotopy preserve the regularity. Apply the argument to $X$ and to
$B$ and use the long exact sequences and the five lemma for the pair.

Stokes' theorem holds for $C^1$ simplices. Let $\rho$ be a smooth form on
$X$ which restricts to zero on each component of $B$. At an interior point
of a $C^1$ simplex in $B$, the image of the derivative lies in the union of
the tangent spaces of the components of $B$ through the point. A real
vector space contained in a finite union of subspaces is contained in one
of them. So the pull-back of $\rho$ vanishes, and $\rho$ integrates to zero
over $C^1$ chains in $B$. Hence a closed form $\rho$ of this kind defines a
pairing with $H_*(X,B)$, which can be computed on smooth or $C^1$
representatives.

\subsection{Continuous semialgebraic maps}

Fix $r$ and write $\Phi=\Phi_r:P\to X_r$ for the map in the proof of
\autoref{lem:transport}. It is continuous and semialgebraic over $\R$; it
is guaranteed to be semialgebraic over $\Ralg$ only when $r$ is algebraic, and nothing in
this subsection uses the field of definition. In this subsection
``semialgebraic'' means semialgebraic over $\R$, in departure from the
convention of \autoref{sec:statements}; the algebraic coefficients of the
kernels $k_\varsigma$ come from the whole family in $r$, as in the proof of
\autoref{lem:transport}. A smoothing
simplex by simplex could destroy the chain relations. Instead use the
following theorem of \citet[Theorem~3.1]{OhmotoShiota2017}, over $\R$:
\emph{if $X$ is a locally closed semialgebraic set with a semialgebraic
triangulation $f:|K|\to X$, and $\varphi:X\to Y$ is a continuous
semialgebraic map, then there is a semialgebraic homeomorphism $\chi$ of
$|K|$ which preserves every simplex of $K$ and such that
$\varphi\circ f\circ\chi$ is of class $C^1$.} Here a map on $|K|$ is of
class $C^1$ if it is the restriction of a $C^1$ map on an open neighbourhood
of $|K|$ \citep[Introduction]{OhmotoShiota2017}; in particular its
restriction to each closed simplex $\sigma$ is the restriction of a $C^1$
map on a neighbourhood of $\sigma$ in its affine span
\citep[Section~1.1]{OhmotoShiota2017}; so derivatives exist and are
continuous up to the faces, which is what Stokes' theorem and the chain
relations need. Apply it with $X=|K|=P$, $f$ the identity and
$\varphi=\Phi$. This gives a semialgebraic homeomorphism $\chi$ of $P$
which preserves each simplex and such that $\Phi\circ\chi$ is of class
$C^1$ in this sense. The straight-line homotopy from the
identity to $\chi$ stays in each simplex. So $\chi$ preserves the relative
subcomplex, it has degree one on every oriented simplex relative to its
boundary, and $\chi_*c$ is homologous to $c$ for every simplicial relative
cycle $c$. By \autoref{app:relchains} the pairing of $\rho_r$ with the
class of $\Phi_*c$ is the integral of $(\Phi\circ\chi)^*\rho_r$ over $c$.

In the interior of each $q$-simplex, $\chi$ and $\chi^{-1}$ are of class
$C^1$ off semialgebraic sets of lower dimension, and so is $\Phi$. The
images and preimages of these sets under the semialgebraic homeomorphism
$\chi$ have lower dimension and hence measure zero. On the remaining open
set $\chi$ is a local $C^1$ diffeomorphism with positive Jacobian
determinant, by the degree computation. The change of variables formula
identifies the integral of the absolute value of the density of
$\Phi^*\rho_r$ with that of $(\Phi\circ\chi)^*\rho_r$, which is finite on
the compact simplex. The oriented integrals agree as well. Therefore
\[
     \int_{[\Phi_*c]}\rho_r=\sum_\varsigma m_\varsigma\int_\varsigma k_\varsigma(r,x)\,\dd x
     \qquad\text{for } c=\sum_\varsigma m_\varsigma\,\varsigma ,
\]
with absolutely convergent integrals. The homeomorphism $\chi$ depends on
$r$, but it does not appear in the integrand $k_\varsigma$.

\subsection{The tube sequence in product coordinates}
\label{app:tube}

This subsection verifies the exactness of \eqref{eq:leray} at the middle
term and the formula \eqref{eq:tube}. Fix $s\notin E_0$ and write $F=F_s$.
If $F$ is empty the first map in \eqref{eq:leray} is zero and the second is
the identity. Let $F$ be non-empty. Let $\mathbb D$ be a small open disc
centred at $0$ in the coordinate $w=U-s$. By \eqref{eq:translation} the map
$(w,y)\mapsto\Psi_w(y)$ is a diffeomorphism
\[
 (\mathbb D\times F,\,\mathbb D\times(F\cap D))\ \longrightarrow\ (N,\,N\cap D),\qquad
 N=U^{-1}(s+\mathbb D),
\]
which commutes with the projections to $\mathbb D$ and is the identity on
$\{0\}\times F$.

Let $C_*$ denote singular chains. The inclusion of relative chain
complexes $C_*(Y\setminus F,D\setminus F)\to C_*(Y,D)$ is injective with
cokernel
\[
        \mathcal C_*=C_*(Y)\big/\bigl(C_*(Y\setminus F)+C_*(D)\bigr).
\]
So the kernel of $H_p(Y\setminus F,D\setminus F)\to H_p(Y,D)$ is the image
of the connecting map from $H_{p+1}(\mathcal C_*)$. The inclusion of
$C_*(N)/\bigl(C_*(N\setminus F)+C_*(N\cap D)\bigr)$ into $\mathcal C_*$ is
a quasi-isomorphism. To see this, use chains which are small for the open
cover $\{N,Y\setminus F\}$ of $Y$ and for the induced cover of $D$. The
inclusions of small chains are quasi-isomorphisms for $Y$ and for $D$.
The complex $C_*(Y\setminus F)+C_*(D)$ is an extension of
$C_*(D)/C_*(D\setminus F)$ by $C_*(Y\setminus F)$, and similarly for small
chains, so the five lemma applies to the sum and then to the quotient.
A simplex of a small chain which is not in $Y\setminus F$ lies in $N$. By the
Eilenberg--Zilber theorem, whose maps and homotopies are natural and
therefore respect the two product subspaces, the complex for $N$ is chain
homotopy equivalent to
\[
             C_*(\mathbb D,\mathbb D\setminus\{0\})\otimes C_*(F,F\cap D).
\]
The homology of the first factor is $\Z$ in degree two, generated by a
small positively oriented closed disc. So
$H_{p+1}(\mathcal C_*)\cong H_{p-1}(F,F\cap D)$, and the connecting map
sends a relative cycle $\eta$ to the product of the boundary circle with
$\eta$, since the remaining part of the boundary of the product lies in
$D$. This is $\delta_s\eta$, with the circle as first factor in the product
orientation.

For the integral, let $\alpha$ be the form of the proof of
\autoref{thm:rays}. Near $F$, $\omega/(s-U)=-(\dd w/w)\wedge\alpha$. On the
circle $w=\varrho\,\e^{\ii\theta}$ the first factor is $-\ii\,\dd\theta$.
The integral over $\delta_s\eta$ does not depend on the radius $\varrho$,
by Stokes' theorem. Fix a compact piecewise smooth representative of $\eta$
and let $\varrho\to0$. Since $\alpha$ is smooth on a compact neighbourhood
of the representative,
\[
   \int_{\delta_s\eta}\frac{\omega}{s-U}
               =-2\pi\ii\int_{\eta}\alpha|_F
               =2\pi\ii\int_\eta\res_F\frac{\omega}{s-U} .
\]
Only the restriction of $\alpha$ to $F$ enters the result.

\section{The formalisation}
\label{app:lean}

The results have been checked in the \textsc{Lean}~4 proof assistant
(version \lean{v4.35.0-rc2}, \textsc{Mathlib} commit \lean{0653561}), using the \textsc{Mathlib} library. The formalisation,
with instructions for checking it, is at
\begin{center}
\url{https://github.com/johnrudge/variation_moments}.
\end{center}
The proofs depend on no axioms other than the three standard ones of
\textsc{Lean}'s logic (propositional extensionality, the axiom of choice and
quotient soundness), and they contain no \lean{sorry}. In the formal
development \eqref{eq:invpi}, \eqref{eq:level} and (H1)--(H3) are theorems
and not hypotheses; they are taken from the \textsc{Lean} library of the
OpenAI mathematics repository \citep{OAIrepo}, as in the formalisations
which accompany \citet{Rudge2026} and \citet{Rudge2026mass}, or derived
from it in this project (\autoref{app:inputs}).

\paragraph{The headline theorems.}
The file \lean{Challenge.lean} states the headline theorems. It imports
only \textsc{Mathlib}, and it contains all the definitions which are
needed: presentations and their generating functions, the spaces $\Sa_q$
and $\I_q$, branches and variations, diagonals and the fields $\Fmom$ and
$\Fdiag$. So the meaning of these statements does not depend on any
definition of the library of \citet{OAIrepo} or of this project; for
instance, the statement $\ell(\zeta(3))=3$ concerns \textsc{Mathlib}'s
$\zeta(3)$ and the plain definition of $\Sa_q$ by integrals of
semialgebraic functions. The file \lean{Solution.lean} proves the same
sixteen statements; all names are in the namespace
\lean{VariationMoments}. Some statements are restated in a form which needs
fewer definitions: \autoref{thm:A} without its last sentence, which is
\lean{thm\_A\_realise} in \lean{SemialgMoments/Paper.lean}; \autoref{thm:B} by the existence of one expansion with
the coefficient bounds and by \eqref{eq:minjump}; \autoref{thm:C} for
measures $(f_0)_*(g\mu)$, as in the table below; \autoref{cor:zetalevel}
for the products $\pi^j\zeta(3)^k$; and \autoref{prop:continuation} in the
form that the continuation data in \autoref{thm:D} always exist.
{\renewcommand{\arraystretch}{1.1}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}@{}}
\hline
\textsc{Lean} & Paper\\
\hline
\endhead
\lean{variation\_eq} & \autoref{thm:A}\\
\lean{variation\_coefficients}, \lean{variation\_finite\_iff} & \autoref{thm:B}\\
\lean{mellin\_principal\_parts} & \autoref{thm:C}, for $\nu=(f_0)_*(g\mu)$\\
\lean{mdim\_reciprocal}, \lean{mdim\_pi\_pow\_reciprocal} & \autoref{cor:recip} and \eqref{eq:exactrecip}\\
\lean{level\_pi\_pow\_zeta\_three\_pow}, \lean{mdim\_pi\_pow\_zeta\_three\_pow\_reciprocal} & \autoref{cor:zetalevel} and \eqref{eq:exactzeta}, for $\pi^j\zeta(3)^k$\\
\lean{mdim\_binomial} & \autoref{cor:binom}\\
\lean{exists\_continuation\_set} & \autoref{prop:continuation}, in the form above\\
\lean{branch\_representation}, \lean{rational\_of\_reducible} & \autoref{thm:D}, \autoref{cor:reducible}\\
\lean{branch\_representation\_gen}, \lean{rational\_of\_reducible\_gen} & \autoref{thm:Dprime}\\
\lean{separation\_from\_diagonals}, \lean{transcendence\_over\_diagonals} & \autoref{thm:E}, \autoref{cor:transc}\\
\hline
\end{longtable}}
\noindent
The section \emph{Comparison} of \lean{Solution.lean} proves that the
definitions of \lean{Challenge.lean} agree with those of the formal
development, by explicit equivalences, or, for the fields $\Fmom$, $\Fdiag$
and $\Fdiagbar$, by definitional unfolding checked by \textsc{Lean}.

\paragraph{Conventions and status.}
Three conventions are used throughout the formal development.
(a) Integrals are taken over $\R^p$ in place of $[0,1]^p$, and $\Sa_q$ is
the $\Qbar$-span of absolutely convergent integrals of real semialgebraic
functions of at most $q$ variables; this gives the same presentations,
spaces and levels, by the change of variables of \autoref{sec:statements},
and this equivalence is not stated as a formal declaration.
(b) Singular homology is modelled by normalised continuous cubical
singular homology.
(c) Branches are obtained by continuation from an arbitrary point of the
disc of convergence, not from $0$; this gives the same branches.

Each numbered result has one of four statuses. \emph{Exact}: the formal
statement is the statement of the paper, up to notation and the
conventions above. \emph{Equivalent}: the formal statement is an
equivalent formulation. \emph{Stronger}: the formal statement implies the
statement of the paper. \emph{Substitute}: the formal development proves,
in a different form, what the argument of the paper needs. The file
\lean{SemialgMoments/Paper.lean} indexes the formal results by the
numbering of this paper (for example \lean{lem\_8\_2}, \lean{thm\_10\_7},
\lean{cor\_2\_6\_iii}; the names are in the namespace
\lean{SemialgMoments.Paper}). Every result not listed in the table below is
exact and has its counterpart there, with these exceptions in naming:
(H1) and (H2) are the library's \lean{KZ.Degree.Exhibits.unique} and
\lean{KZ.Degree.Exhibits.mul} (\autoref{app:inputs}), and (H3) is
\lean{hodge\_bound\_R}. Among the exact results, \autoref{thm:B} is
split into several declarations (existence of the expansion, uniqueness,
differential operators, converse, circuit, \eqref{eq:minjump}), and in
Theorems~\ref{thm:A} and~\ref{thm:B} and \autoref{lem:cauchy} the single
term lives on $\R^n$ with density supported in a slab. In the table, names
marked~${}^*$ are relative to \lean{SemialgMoments} and are not indexed in
\lean{Paper.lean}.
{\renewcommand{\arraystretch}{1.1}\small\setlength{\emergencystretch}{2em}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.16\textwidth}>{\raggedright\arraybackslash}p{0.1\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}@{}}
\hline
Result & Status & Difference & \textsc{Lean}\\
\hline
\endhead
\autoref{thm:C}, \autoref{lem:stieltjes} & equivalent & measures $(f_0)_*(g\mu)$; the reduction from a finite complex Borel measure (polar decomposition) is not formalised & \lean{thm\_C\_atom}, \lean{thm\_C}, \lean{lem\_6\_2}\\
\autoref{thm:E}, \autoref{cor:transc} & stronger & fields inside any field $\Omega$ of characteristic $0$ containing $\C[[t]]$ & \lean{thm\_E}, \lean{cor\_2\_6\_*}\\
\autoref{thm:level} & equivalent & $\RR_q$ with real algebraic data; the identification in step~(3) of \autoref{sec:levelproof} is not formalised & \lean{thm\_3\_2}\\
\autoref{thm:rect} & substitute & units continuous and without zero on the closed cube and analytic on the open cube; analyticity near the closed cube not stated & \lean{K.Rect.complete}${}^*$, \lean{R.Rect.complete}${}^*$\\
Lemmas~\ref{lem:genericfibre}, \ref{lem:growth} & stronger & any set of real parameters; analytic fibre integral; $L\ge0$, real $\epsilon$ & \lean{lem\_4\_2}, \lean{lem\_4\_3\_*}\\
\autoref{lem:mellin}, \autoref{prop:moving} & stronger & continuation meromorphic on $\C$; every asymptotic expansion & \lean{lem\_4\_4}, \lean{prop\_4\_5}\\
\autoref{thm:rays}, \autoref{cor:raycoeff} & equivalent & coordinate $t=1/s$; on rays $s=a+\xi r$ the paths avoid $s=a$, and the detour bringing a general path to this form is not formalised & \lean{thm\_5\_2\_*}, \lean{cor\_5\_3\_*}\\
\autoref{cor:zetalevel} & equivalent & library's convention for multiple zeta values (increasing indices) & \lean{cor\_7\_2\_*}\\
Lemmas~\ref{lem:pairing}, \ref{lem:transport} & stronger & transport by any family of homeomorphisms preserving $D$ and the fibres & \lean{lem\_8\_2}, \lean{lem\_8\_2\_sing}, \lean{lem\_9\_1\_*}\\
\autoref{prop:continuation} & substitute & continuation formula for transport in a weaker sense, and for every transport by homeomorphisms; existence of the transport by vector fields not formalised & \lean{prop\_8\_3\_sing}, \lean{prop\_8\_3}\\
Lemmas~\ref{lem:lattice}, \ref{lem:idempotent}, \ref{lem:mg}, \ref{lem:descent} & stronger & every admissible pair $(\Sigma,t_0)$ & \lean{lem\_10\_1}, \lean{lem\_10\_2}, \lean{lem\_10\_3\_*}, \lean{lem\_10\_5}, with variants \lean{\_any}, \lean{\_full}\\
\autoref{lem:operators} & stronger & any group acting on a differential field & \lean{lem\_10\_4\_*}\\
\autoref{lem:kronecker} & equivalent & rationality stated as $B\cdot f=A$ for the shifted power series & \lean{lem\_10\_6}\\
\autoref{lem:twocoeff} & equivalent & $\BB=\{c:\pi^kc\in\Sa_k$ for some $k\}$; branches via loops at an admissible base point & \lean{lem\_11\_2\_*}\\
\autoref{lem:invariants} & substitute & (3) only from independence to a non-zero determinant; the converse is elementary & \lean{lem\_11\_3}, \lean{ThmE.}\allowbreak\lean{Analytic.fixedN}${}^*$\\
\autoref{prop:algcase} & equivalent & (2) stated through algebraically independent subfamilies & \lean{prop\_11\_4}\\
Lemmas~\ref{lem:closure}, \ref{lem:vanish}, \ref{lem:ranklemma} & stronger & any commutative $\Q$-algebra; tangent vectors as dual-number points; abstract group actions & \lean{lem\_11\_6\_*}, \lean{lem\_11\_8\_*}, \lean{lem\_11\_9}\\
\autoref{lem:complexdata} & equivalent & stated for polynomial families evaluated at a point & \lean{lem\_11\_10}, \lean{lem\_11\_10\_uniform}\\
\autoref{thm:shifts} & equivalent & algebraic closure of $\Fdiag$ in $\C((t))$; passage to an algebraic closure of $\C((t))$ not formalised & \lean{thm\_12\_1\_*}\\
\autoref{cor:mono} & equivalent & every admissible pair; $T^e$ as translation in the logarithmic coordinate & \lean{cor\_13\_1\_*}\\
\hline
\end{longtable}}

\paragraph{What is not formalised.}
Besides the elementary identifications named in the table and in
convention (a), and the converse in \autoref{lem:invariants}(3), the
following are not formalised; each is standard. (i) The existence of the
transport by vector fields of \autoref{sec:trivial}; the formal development
proves instead that a transport exists in a weaker sense, locally
represented by one relative cycle, which suffices for the continuation of
$H$ and for the formula of \autoref{prop:continuation}. (ii) The
analyticity of the units of \autoref{thm:rect} on a neighbourhood of the
closed cube; the formal proofs of the results which use \autoref{thm:rect}
(in particular \autoref{lem:mellin} and \autoref{sec:geometry}) work with
units continuous and without zero on the closed cube and analytic on the
open cube. (iii) The isomorphism between cubical and simplicial singular
homology. Points (i) and (ii) are the two places where the formal proofs
use a different geometric input from the written ones.

\paragraph{Other differences of proof.}
In the following places the formal proof reaches the same conclusion by
another route. In \autoref{prop:pilevel} the levels $\ell(\pi^j)=j$ and
$\ell(\log2)=1$ are obtained from Hodge profiles, as in
\autoref{prop:hodgelevel}, and not from the first assertion of (3) and the
transcendence of $\log 2$. In \autoref{thm:C} an atom of $\nu$ at $0$ is
not cancelled in $H^+-H^-$; the theorem is first proved for measures
without such an atom, and then applied to $u\,\nu$, whose moments are
$M_{m+1}$ and whose Mellin transform is $\Mel_\nu(w+1)$. The lower bound in
\autoref{cor:recip} is not deduced from \autoref{thm:C}; an explicit
variation of the generating function is computed, and its coefficients are
bounded by Theorems~\ref{thm:A} and~\ref{thm:B}.
\autoref{lem:growth}(1) is proved formally without the theorem of
\citet{CluckersMiller2011}: the parameter integral is straightened on
rectilinearised charts by a fibrewise change of variables, and dominated
convergence gives the expansion. In \autoref{lem:lift} the \'etaleness at
real points is proved by a local Artin--Mazur argument, without the
normality of completions. In \autoref{cor:zetalevel} the simplex integral
for $\zeta(u)$ is replaced by the cube integral
\[
  \zeta(u)=\int_{(0,1]^w}\frac{\prod_{i=1}^{r}P_i^{\,r-i}}
     {\prod_{i=1}^{r}(1-Q_i)}\,\dd x ,
\]
where $P_i$ is the product of the $i$-th block of $n_i$ variables and
$Q_i=P_1\cdots P_i$.

\section{The arithmetic inputs in the formal development}
\label{app:inputs}

This appendix gives the library's form of the definitions of
\autoref{sec:profiles}, the sources of the arithmetic inputs, and the proof
of \autoref{thm:level}. Names of library declarations are relative to the
namespace
\lean{OAI.}\allowbreak\lean{NumberTheory.}\allowbreak\lean{Transcendence},
and names of local declarations to \lean{SemialgMoments}; the local results
are in the files \lean{KZDegreeBase.lean}, \lean{PeriodLevel.lean} and
\lean{HodgeLevel.lean} of the folder \lean{SemialgMoments/New}.

\subsection{Systems, profiles and their sources}

A system is \lean{HSys}. The basic systems come from a \emph{cell}
(\lean{Cell}), a finite complex $X$ of schemes of finite type over $\Q$ with
integer degrees on its terms: fix an integer $i$, a $\Q$-basis of the Betti
cohomology of $X$ in degree $i$ and a $\Q$-basis of its algebraic de Rham
cohomology in degree $i$ (\lean{Cell.Frames}). The class of systems of
geometric origin is \lean{MumfordTate.HGeometric}. In it, the dual of
$(c,T)$ is $((c^{\mathsf T})^{-1},(T^{\mathsf T})^{-1})$, and a subquotient
is taken along matrices which are rational on the Betti side, have
algebraic entries on the de Rham side, and commute with $T$. Cells over
subfields of $\Qbar$ give systems of geometric origin, as subquotients of
systems of cells over $\Q$. The comparison theorem is
\lean{MumfordTate.}\allowbreak\lean{HComparisonTheorem.}\allowbreak\lean{assembled},
and its consequence on polynomial relations is
\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{Comparison.eq}. A Hodge
profile is the predicate
\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{Exhibits HGeometric},
with $P(1)=A$ given by \lean{Exhibits.eval\_one}. (H1) and (H2) are
\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{Exhibits.unique} and
\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{Exhibits.mul}; (H3) is
\lean{natDegree\_le\_of\_mem\_kzSpan}; the existence of profiles is
\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{exhibits\_profile}.

\autoref{thm:invpi} is the last part of \lean{KZ.UnitsResult.assembled}.
The formalisation of \citet{Rudge2026} identifies the library's ring of
periods with a self-contained definition (\lean{P26Bridge.periodRing\_eq}),
and \autoref{thm:invpi} is \lean{inv\_pi\_not\_mem}. The library's proof
takes for $d(x)$ the degree of the Hodge profile of $x$, shows
$d(xy)=d(x)+d(y)$ for non-zero periods and $d(\pi)=1$
(\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{piCost}), and concludes
from $d(1)=0$.

In \autoref{ex:profiles}(1), the formal proof \lean{exhibitsPi} reads $\pi$
on the dual system, with
\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{exhibits\_pi}. The Kummer
system of \autoref{ex:profiles}(2) is the system of a cell over $\Qbar$, the
multiplicative group relative to the points $1$ and $z$, with frames taken
from library files restored in \mbox{\lean{SemialgMoments/OAIExt}}
(\lean{OAIExt.exists\_kummerA}, \lean{OAIExt.isKummerShape\_kummerA}); the
profile is \lean{LogLevel.exhibits\_log}. The twisted profiles of
\autoref{prop:logfield} are the predicate \lean{ExhibitsAt} of
\lean{New/OrbitCriterion.lean}, for an arbitrary automorphism $\sigma$ of
$\C$, and the proposition is proved in \lean{New/LogField.lean}. For the MZV profiles the library
shows that the path matrices of $\mathbb P^1\setminus\{0,1,\infty\}$ are
realisations of effective mixed Tate motives in its category of geometric
motives (\lean{MixedTate.MTPaths}), that these realisations are of
geometric origin (\lean{MixedTate.MTGeo}), and that $\zeta(u)$ is, up to
sign, a rational combination of the entries of one row
(\lean{MixedTate.}\allowbreak\lean{Hoffman.}\allowbreak\lean{Realization});
these files are vendored in \lean{vendor/OAIVendor}. The row computation
is \lean{MZV.exhibits\_row} and the profile \lean{MZV.exhibits\_mzv}.

\subsection{Proof of the degree bound}
\label{sec:levelproof}

The proof of \autoref{thm:level} goes through a filtration of $\C$ by
cost. Let $(c,T)$ be a system of geometric origin with Mumford--Tate group
$\MT$, and $p$ a polynomial with algebraic coefficients as in
\autoref{sec:profiles}. Say that $p$ has \emph{cost at most $d$} on $(c,T)$
if for all $g,h\in\MT(\C)$ and every field automorphism $\sigma$ of $\C$ the
function
\[
  t\longmapsto p\bigl(g\mu^\sigma(t)hc^{-1},(g\mu^\sigma(t)hc^{-1})^{-1}\bigr),
  \qquad \mu^\sigma(t)=\sigma\bigl(\mu(\sigma^{-1}(t))\bigr),
\]
is a polynomial of degree at most $d$ in $t$
(\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{Bound}). Let
$\mathcal C_d$ be the set of numbers $p(c^{-1},c)$ for all such $(c,T)$ and
all $p$ of cost at most $d$ on $(c,T)$
(\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{cost}). Each
$\mathcal C_d$ is a $\Qbar$-subspace of $\C$, and
$\Qbar\subseteq\mathcal C_0\subseteq \mathcal C_1\subseteq\cdots$; also
$\mathcal C_d\,\mathcal C_e\subseteq \mathcal C_{d+e}$ (\lean{mul\_cost}).
A cost bound concerns the presentation $(c,T,p)$ as a whole: a single entry
of $c^{-1}$ of cost $1$ has a square of cost $2$.

The proof has five steps. A \emph{cell suitable for $d$} is a cell each of
whose terms is a smooth affine scheme over $\Q$, of pure relative
dimension $k\le d$, placed in degree $-k$ (\lean{KZ.Suitable}).
\begin{enumerate}
\item[(1)] \emph{Capture.} Let $x$ be a real number which is an absolutely
convergent integral, over a semialgebraic set in $\R^d$ defined by
polynomials with real algebraic coefficients, of a rational function with
real algebraic coefficients. Then $x$ lies in the $\Q$-span of the entries
of the matrices $c^{-1}$, where $c$ runs over the comparison matrices of
the cohomology in degree $0$ of the cells suitable for $d$, for all
choices of bases.
\item[(2)] \emph{Entries have cost at most $d$.} For a cell suitable for
$d$, the Hodge filtration on its cohomology in degree $0$ satisfies
$F^0=H^0$ and $F^{d+1}=0$. So $\mu(t)$ acts with exponents $0,\ldots,d$,
and every entry of $c^{-1}$, read as the polynomial $p=X_{ij}$, has cost
at most $d$. By (1), $x\in\mathcal C_d$.
\item[(3)] \emph{Linear span.} Since $\mathcal C_q$ is a $\Qbar$-subspace
containing $\mathcal C_d$ for $d\le q$, the $\Qbar$-span of the integrals
in~(1) with $d\le q$ lies in $\mathcal C_q$. This span is $\RR_q$:
for a rational function $f=a/b$ with complex algebraic coefficients,
$f=a\bar b/(b\bar b)$, where $\bar b$ has the conjugate coefficients, and
$b\bar b=|b|^2$ on $\R^q$; the real and imaginary parts of $a\bar b/|b|^2$
are rational functions with real algebraic coefficients, absolutely
integrable where $f$ is. So $\RR_q\subseteq\mathcal C_q$.
\item[(4)] \emph{Degree bounded by cost.} If $A\in\mathcal C_d$ is
exhibited by $P$, then $\deg P\le d$: the presentation of cost at most
$d$, evaluated with $g=h=1$ and $\sigma=\mathrm{id}$, gives a profile of
$A$ of degree at most $d$, and it equals $P$ by (H1). With (3), this is
(H3).
\item[(5)] \emph{Obstruction.} Let $z=\pi^{q+1}y\in\RR_q$ with $y\in\Per$,
and suppose $z\ne0$. Then $y\ne0$, and $y$ has a profile $Q\ne0$. By
\autoref{ex:profiles}(1) and (H2), $z$ is exhibited by $(\pi t)^{q+1}Q$,
of degree at least $q+1$. This contradicts (4) and (3).
\end{enumerate}
Steps (1)--(3) are proved in the library for an abstract class of systems
satisfying three conditions (closure, comparison, capture), as
\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{result}. For the
systems of geometric origin the library declares these conditions only
locally, in the proof of
\lean{KZ.}\allowbreak\lean{PiCost.}\allowbreak\lean{assemblyStep} (file
\lean{KZ/DegreeProof.lean}), and this project repeats the three
declarations with the same proofs (\lean{instClosedHGeo},
\lean{instComparisonHGeo}, \lean{instCaptureHGeo}). The library's sources
for the steps are: (1) \lean{KZ.CellCapture.assembled}; (2)
\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{entry\_mem\_cost};
(3) \lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{integralSpan\_le},
for real integrals; (4)
\lean{KZ.}\allowbreak\lean{Degree.}\allowbreak\lean{Exhibits.profile\_eq};
(5) \lean{exhibits\_profile}, \lean{exhibits\_pi}, \lean{Exhibits.mul}. The
local declarations are \lean{kzSpan\_eq\_integralSpan} (a self-contained
definition of $\RR_q$ with real algebraic data) for (3), whose passage from
complex to real coefficients is elementary and not formalised;
\lean{natDegree\_profile\_le} and \lean{natDegree\_le\_of\_mem\_kzSpan} for
(4); and \lean{exhibitsPi}, \lean{exhibitsPow}, \lean{period\_level\_cost},
\lean{period\_level} and \lean{period\_level\_kz} for (5). Here
\lean{period\_level\_kz} is \autoref{thm:level} for the self-contained
definitions of $\RR_q$ and of $\Per$. The same argument gives $z=0$
whenever $z^n\in\pi^m\Per$ for some $z\in\RR_q$ and $m>nq$
(\lean{pi\_valuation\_bound}).

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}